\documentclass[11pt,twoside,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=6.5in,textheight=9in,centering,headheight=14pt,headsep=20pt,footskip=29pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{hyperref}
\hypersetup{bookmarksnumbered=true,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,
 pdfauthor={Nick Scott},pdftitle={Signed Frobenius correlations on the prime cylinder},
 pdfsubject={A determinant test for Liu's interval bound, coprime factors in the abc argument, Grama's recurrence and Thorner's short intervals}}
\allowdisplaybreaks[2]
\makeatletter
\renewcommand*\l@section[2]{\par\addvspace{.65pt}\noindent
 \begingroup\bfseries\setlength\@tempdima{1.85em}#1\nobreak\hfill\nobreak\hb@xt@\@pnumwidth{\hss #2}\par\endgroup}
\renewcommand*\l@part[2]{\par\addvspace{5pt}\noindent
 \begingroup\bfseries#1\nobreak\hfill\nobreak\hb@xt@\@pnumwidth{\hss #2}\par\endgroup}
\def\ps@paper{\def\@oddhead{\hfil\small\scshape Signed Frobenius correlations on the prime cylinder\hfil}
 \def\@evenhead{\hfil\small\scshape Nick Scott\hfil}
 \def\@oddfoot{\hfil\thepage\hfil}\let\@evenfoot\@oddfoot}
\makeatother
\newtheoremstyle{liu}{8pt plus 2pt minus 1pt}{8pt plus 2pt minus 1pt}{\normalfont}{}{\bfseries}{.}{.55em}{\thmname{#1}\thmnumber{ #2}\thmnote{ \normalfont(#3)}}
\theoremstyle{liu}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{example}[theorem]{Example}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Cs}{\mathcal C}
\newcommand{\M}{\mathcal M}
\newcommand{\LL}{\mathcal L}
\newcommand{\V}{\mathcal V}
\newcommand{\calK}{\mathcal K}
\newcommand{\calS}{\mathcal S}
\newcommand{\rad}{\operatorname{rad}}

\newcommand{\LP}[2]{\href{https://hexagonmath.org/pdf/#1\#page=#2}{p.~#2}}

\title{\LARGE Signed Frobenius correlations on the prime cylinder\\[7pt]
\large Liu's interval inequality and coprime factorization, Grama's recurrence\\[-1pt]
\large and Thorner's estimates for primes in short intervals}
\author{Nick Scott}
\date{}
\begin{document}
\thispagestyle{plain}
\begingroup\centering
\makeatletter
{\@title\par}
\vspace{11pt}
{\large\@author\par}
\makeatother
\endgroup
\vspace{4pt}
\begin{abstract}
In Liu's factorization for the $abc$ conjecture I minimize the loss at each prime power. In the $s=0$ case of his proof of Lemma~4.3 this saves one variable for each of $a,b,c$ while retaining the margin $1/4$.

I repeat the contour calculation behind Liu's formula (12), retaining the conductor and gamma terms. Under Artin holomorphy and the critical-line hypothesis I recover the coefficient in his Theorem~2.1 for each interval and express the difference between the bound and the correlation as a sum of nonnegative terms.

For the splitting field of $x^3-x-1$ a triangle on the prime cylinder gives the full correlation of two rows of intervals. The orientation of a second triangle, formed from four moments of split primes, gives a criterion for $C(T)=o(T)$ in Liu's Theorem~12.2. A direct proof of the required sign from the primes remains open.
\end{abstract}
\begingroup\fontsize{9.9pt}{11.7pt}\selectfont
\tableofcontents
\endgroup
\clearpage
\phantomsection\label{fig:map}
\addcontentsline{toc}{section}{Theorem map}
\begingroup
\definecolor{mapink}{HTML}{122F42}
\definecolor{mapteal}{HTML}{07685E}
\definecolor{maplight}{HTML}{EBF5F2}
\definecolor{mapslate}{HTML}{476171}
\definecolor{mapblue}{HTML}{164F94}
\definecolor{maprule}{HTML}{B9CAD1}
\hypersetup{linkcolor=mapblue,citecolor=mapblue,urlcolor=mapblue}
\setlength{\parindent}{0pt}
\noindent\begin{tikzpicture}[x=1pt,y=-1pt,inner sep=0pt,outer sep=0pt,
 every node/.style={anchor=north west,text=mapink,align=left,font=\fontsize{9.3}{10.95}\selectfont},
 lead/.style={font=\fontsize{10.5}{13.3}\selectfont,align=left},
 hdr/.style={font=\sffamily\bfseries\fontsize{9}{11}\selectfont,text=mapslate},
 into/.style={draw=mapteal,line width=.85pt,-{Stealth[length=4.4pt,width=4.4pt]}},
 source/.style={text width=128pt}, calc/.style={text width=134pt}, gain/.style={text width=143pt}]
 \path[use as bounding box] (0,0) rectangle (468,638);
\node[font=\bfseries\fontsize{17.2}{20}\selectfont] at (0,1) {Prime powers in Liu's factorization and interval bounds};
 \node[lead,text width=467pt] at (0,29) {The first row concerns the factorization in the $abc$ argument. In the interval estimates, $W$ denotes the splitting field of $x^3-x-1$ and $\alpha=\sup_\rho(\Re\rho-1/2)$ for the nontrivial zeros of $\zeta_W$.};
 \node[hdr] at (0,64) {SOURCE};
 \node[hdr] at (154,64) {METHOD};
 \node[hdr,text=mapteal] at (317,64) {CONCLUSION};
 \draw[maprule,line width=.65pt] (0,78)--(468,78);
 \foreach \yy in {82,162,242,322,402,482}{
   \fill[maplight] (308,\yy) rectangle (468,\yy+75);
   \draw[into] (133,\yy+37)--(148,\yy+37);
   \draw[into] (294,\yy+37)--(311,\yy+37);
 }
 \foreach \yy in {159,239,319,399,479}{
   \draw[maprule,line width=.4pt] (0,\yy)--(288,\yy);
 }
 \node[source] at (0,87) {\textbf{Liu \cite{L3}, \href{https://hexagonmath.org/pdf/2612.03616v1\#page=16}{Lemma 4.2}}\\[2pt]
 In $x=w\prod u_e^e$ the choice of $e$ determines the loss at each prime power $p^v$.};
 \node[calc] at (154,87) {\textbf{Prime exponents}\\Thm.~\ref{th:abc}, Lem.~\ref{le:local}\\[2pt]
 Maximize $(e-1)\lfloor v/e\rfloor$ at each prime before multiplying the factors.};
 \node[gain] at (317,87) {\textbf{Liu's first system}\\Cor.~\ref{cor:margin}\\[2pt]
 The $s=0$ family in the proof of Lemma 4.3 retains its margin $1/4$ with $3r+2$ variables in place of $3r+5$.};
 \node[source] at (0,167) {\textbf{Liu \cite{L8}, \href{https://hexagonmath.org/pdf/2612.02665v2\#page=7}{Theorem 2.1}}\\[2pt]
 The converse on \LP{2612.02665v2}{30} gives an unspecified constant for a fixed width.};
 \node[calc] at (154,167) {\textbf{The local terms}\\Thm.~\ref{th:deficit}, Eq.~\eqref{eq:deficit}\\[2pt]
 Retain the local terms in the proof of \href{https://hexagonmath.org/pdf/2612.02665v2\#page=22}{(12)}. Sum the zero terms as squares.};
 \node[gain] at (317,167) {\textbf{Unequal intervals}\\Cor.~\ref{cor:strict}, Prop.~\ref{pr:height}\\[2pt]
 Artin holomorphy and the line hypothesis give Liu's coefficient for each interval.};
 \node[source] at (0,247) {\textbf{Scott \cite{S1}, \href{https://hexagonmath.org/pdf/2612.02047v1\#page=25}{Lemma 5.5}}\\[2pt]
 A shear preserves the signed area of the closed polygon on the prime cylinder.};
 \node[calc] at (154,247) {\textbf{The planimeter}\\Thm.~\ref{th:fixed}, Prop.~\ref{pr:whole}\\[2pt]
 Two rows of intervals give a triangle of signed double area $R(R-1)\sqrt X\,Q$.};
 \node[gain] at (317,247) {\textbf{One fixed label}\\Lem.~\ref{le:blocks}, Thm.~\ref{th:smaller}, Cor.~\ref{cor:target}\\[2pt]
 Even the smaller mean of the positive and negative parts has Liu's exponent.};
 \node[source] at (0,327) {\textbf{Grama \cite{G}, \href{https://github.com/kgrama/sbp-grh/blob/51eb36ace6507124af550820af100eed71f3371e/papers/ns-erh.tex\#L403-L433}{Thm.~2.5(iii)}}\\[2pt]
 The error of a convergent involves the ratio $r$ of the characteristic roots.};
 \node[calc] at (154,327) {\textbf{The endpoint term}\\Props.~\ref{pr:grama} and \ref{pr:forced}\\[2pt]
 Retain $1+r+\cdots+r^n$ in the denominator and solve the forced recurrence.};
 \node[gain] at (317,327) {\textbf{Two ordinates below $X$}\\Thm.~\ref{th:below}, Eq.~\eqref{eq:lastterm}\\[2pt]
 The last term is negative. The two ordinates retain $\alpha$ at the original cutoff.};
 \node[source] at (0,407) {\textbf{Thorner \cite{Th}, \href{https://arxiv.org/pdf/1405.5486v6\#page=3}{Thm.~1.1}}\\[2pt]
 Use the quadratic subfield for transpositions. At modulus one see \href{https://arxiv.org/pdf/2609.27715v1\#page=34}{Cossaboom \cite{CC}}.};
 \node[calc] at (154,407) {\textbf{The quadratic character}\\Props.~\ref{pr:thorner} and \ref{pr:labels}\\[2pt]
 Liu's lift count gives $F_e+2F_c$ in one list, where $c=(123)$.};
 \node[gain] at (317,407) {\textbf{Interpolation}\\Thm.~\ref{th:twoerrors}, Cor.~\ref{cor:errorarea}, \eqref{eq:errormark}\\[2pt]
 The combination bounds the sum of absolute areas along the path of the two errors.};
 \node[source] at (0,487) {\textbf{Liu \cite{L8}, \href{https://hexagonmath.org/pdf/2612.02665v2\#page=42}{Theorem 12.2}}\\[2pt]
 The exponent of the supremum $C(T)$ is $\alpha$. For $W$, boundedness is equivalent to $\alpha=0$.};
 \node[calc] at (154,487) {\textbf{Four prime moments}\\Thm.~\ref{th:prime3}, Eq.~\eqref{eq:pairtest}\\[2pt]
 Take the determinant after subtracting the pole. A conjugate pair contributes with negative sign.};
 \node[gain] at (317,487) {\textbf{The sign criterion}\\Cor.~\ref{cor:detexp}, Prop.~\ref{pr:weights}\\[2pt]
 Prime squares determine the sign on the line. Off the line the negative areas recover $\alpha$.};
 \draw[mapteal,line width=1.05pt] (0,561)--(468,561);
 \node[lead,text width=466pt] at (0,570) {\textbf{The open arithmetic estimate.}\quad Theorem~\ref{th:prime3}, \eqref{eq:Bmom}--\eqref{eq:prime3}\\[3pt]
 For infinitely many fixed positive integers $n$, prove directly from the split primes that there are arbitrarily large $T$ for that $n$ with $t=T/(128n)$ and\\[4pt]
 \makebox[463pt][c]{$\displaystyle B_1(B_3-4tB_1)\ge(B_2-2tB_0)^2.$}};
\end{tikzpicture}
\endgroup
\clearpage

\section{Introduction}

In \cite[\S1.7, \LP{2612.04369v1}{33}--34]{L2} Liu compares his proof with mine. He asked whether the prime cylinder could give $C(T)=o(T)$ in his Theorem~12.2 \cite[\LP{2612.02665v2}{42}]{L8}, beginning with the splitting field of $x^3-x-1$. I give a sign test for this field using only split primes. The direct arithmetic upper bound remains open.

There are two triangles in the argument. For the first I use the area formula of \cite[\S5.4]{S1} to compute Liu's correlation, including prime powers. Grama's recurrence gives the endpoint correction when I use two earlier ordinates. Liu's lift count selects the combination of labels to which Thorner's theorem applies between samples. For the second triangle I use four moments of split primes. The determinant below is its signed double area.

While reading Liu's other papers I found a choice of exponent at each prime in the factorization of \cite[Lemma~4.2]{L3}. Section~\ref{sec:abc} gives the optimal loss.

\subsection{A determinant of four split-prime moments}\label{ss:triple}

Let $W$ be the splitting field of $x^3-x-1$ over $\Q$, $G=S_3$ its Galois group, $e$ the identity and $K\ge23$ a fixed cutoff. Write $g_p$ for an arithmetic Frobenius representative at $p\ne23$. Set
\[
 \alpha=\sup_{\rho}(\Re\rho-1/2),
\]
where $\rho$ runs over the nontrivial zeros of $\zeta_W$. By reflection $\alpha=0$ means that all these zeros have real part $1/2$. Let $\mathcal P$ be the primes with $g_p=e$. The cubic has three distinct roots modulo each such prime. Section~\ref{sec:real} gives the equivalent representation by $x^2+xy+6y^2$.

Liu's $C(T)$ is the supremum of the positive part of the centered Frobenius correlation divided by $\sum_i n_i^2 e^{-t_i}$ for intervals of heights $n_i$, starts $t_i$ and a common width $0<\beta\le1/10$ in $[0,T]$. Intervals with the same group label have a strictly positive gap. Section~\ref{sec:fit} gives the full definition. I write $C(T;\beta,K)$ when varying the parameters.

For a positive integer $n$ and a large real $T$, let $t=T/(128n)$, $d=T+\log T$ and put
\begin{align}
 \mathcal P_T&=\{p\in\mathcal P:p>K,\ |\log p-T|\le T/2\},\qquad
 r_p=\log p-d-t,\nonumber\\
 w_p&=(\log p)\exp\!\left(-\frac{(\log p-d+t)^2}{4t}\right),\qquad
 B_k=\sum_{p\in\mathcal P_T}w_p r_p^k\quad(0\le k\le3).\label{eq:Bmom}
\end{align}
Count each prime once. The two shifts have opposite signs. The Gaussian is centered at $d-t$, and the moments are about $d+t$.

\begin{theorem}[The split-prime determinant]\label{th:prime3}
The following are equivalent.
\begin{enumerate}
\item For every fixed positive integer $n$ there are arbitrarily large $T$ with
\begin{equation}\label{eq:prime3}
 \Delta_n(T)=B_1(B_3-4tB_1)-(B_2-2tB_0)^2\ \ge\ 0.
\end{equation}
\item $\alpha=0$.
\item For all $0<\beta\le1/10$, $K\ge23$ and $T\ge1$, with $r=e^{-\beta}$,
\begin{equation}\label{eq:diagW}
 C(T;\beta,K)\le B(\beta):=
 \tfrac12\left[\beta r+(1-r)\{\tfrac12\log23-\gamma_{\rm E}-\log(2\pi)-\log(1-r)\}\right]
 <0.117.
\end{equation}
\end{enumerate}
One can restrict $T$ to integers in the first assertion. It even suffices that infinitely many fixed $n$ each admit arbitrarily large $T$ with $\Delta_n(T)\ge0$.
\end{theorem}

The order of the quantifiers matters. I fix $n$ before letting $T$ tend to infinity. Proposition~\ref{pr:disk} proves eventual positivity for a finite initial range of $n$. If $\alpha=0$ this holds for every fixed $n$. If $\alpha>0$ the determinant is eventually negative for every sufficiently large fixed $n$. In Section~\ref{sec:gauss} the shift $\log T$ separates terms of equal exponential rate, and the determinant eliminates the phase of the leading conjugate pair. Proposition~\ref{pr:weights} uses three nonnegative weights on the same primes. For an arbitrary fixed number field Corollary~\ref{cor:fielddet} adds a square to account for real zeros.

The coefficient in \eqref{eq:diagW} is precisely $C_W(\beta)$ in Liu's Theorem~2.1, (1), in \emph{Two alternative proofs of Artin holomorphy and the extended Riemann hypothesis, with applications} \cite[\LP{2612.02665v2}{7}]{L8}. Before Corollary~9.1 on \LP{2612.02665v2}{30}, Liu obtains a constant for each fixed width under Artin holomorphy and the critical-line hypothesis. I return to the contour calculation leading to (12). I integrate the contribution of each interval against itself before estimating the remaining terms. Theorem~\ref{th:deficit} gives the difference for a finite Galois extension of $\Q$, even when widths differ and endpoints touch. This derivation uses neither the inequality in Theorem~2.1 nor an arithmetic height estimate.

\subsection{The sign of the Frobenius correlation}

For the triangle of 24 intervals I prescribe the identity label at every interval. I use Liu's normalization in \cite[\S2, \LP{2612.02665v2}{7}, and Cor.~9.1(2), \LP{2612.02665v2}{30}]{L8}. For intervals carrying only the identity label the signed numerator is
\begin{equation}\label{eq:Q}
 \begin{split}
 Q(f)={}&\sum_{\substack{p>K,\ j\ge1\\g_p^j=e}}\log p
   \int_\R f(u-j\log p)f(u)e^{-u}\,du\\
 &-\frac16\left(\int_\R f(u)e^{-u}\,du\right)
                \left(\int_\R f(u)\,du\right).
 \end{split}
\end{equation}
For $t>0$ and $\beta=(\log 2)/7$ define
\begin{align}
 f_{\ell,t}(u)&=g_{\ell,t}(u)+e^{t/2}g_{\ell,t}(u-t), \nonumber\\
 g_{\ell,t}(u)&=\sum_{i=0}^{\ell-1}\ind_{[d_i,d_i+\beta)}(u),
 \qquad d_i=i(\beta+e^{-2t}). \label{eq:list}
\end{align}
For large $t$ the two groups of $\ell$ intervals satisfy Liu's strict separation condition.

\begin{theorem}[The signs of the 28- and 42-interval correlations]\label{th:sign}
Fix $\ell=14$ or $21$. Then $\alpha=0$ if and only if $Q(f_{\ell,t})<0$ for all sufficiently large real $t$. Equivalently, for some fixed $s>0$ there are arbitrarily large integers $M$ such that
\[
 Q(f_{\ell,s\log m})\le0\quad\text{for every integer}\quad
 M\le m\le N_M:=\lfloor M(\log M)^{4/s}\rfloor.
\]
If $\alpha>0$, both signs occur on every sufficiently late block for each fixed $s>0$.
\end{theorem}

Liu recovers the exponent with two intervals by varying the relative label and the separation \cite[Theorem~12.1 and Corollary~12.4, \LP{2612.02665v2}{41} and \LP{2612.02665v2}{45}]{L8}. I fix the label and prescribe the scales. In Theorem~\ref{th:fixed} I also fix the gaps within each row. The planimeter of \cite[Chapter~5]{S1} then gives the numerator for all 24 intervals from three ordinates (Proposition~\ref{pr:whole}).

To compare directly with Theorem~12.2, divide by Liu's energy and take the largest positive part on one block. Write
\[
 {\cal E}_{\ell,t}=2\sum_{i=0}^{\ell-1}e^{-d_i},\qquad
 R_{\ell,s}^{\pm}(M)=
   \max_{M\le m\le N_M}\frac{(\pm Q(f_{\ell,s\log m}))_+}{{\cal E}_{\ell,s\log m}},
 \quad y_+=\max(y,0).
\]
The two copies contribute equally to the energy. The positive sign gives terms of Liu's supremum, whose full definition is in Section~\ref{sec:fit}.

\begin{corollary}[The exponent on one block]\label{cor:restricted}
For either choice of $\ell$, every fixed $s>0$ and both signs,
\begin{equation}\label{eq:restricted}
 \lim_{M\to\infty}\frac{\log(1+R_{\ell,s}^{\pm}(M))}{s\log M}
  =\alpha=\lim_{T\to\infty}\frac{\log(1+C(T))}{T}.
\end{equation}
\end{corollary}

The first equality uses the prescribed lists. For the second, Theorem~12.2 gives the upper limit and Corollary~12.4 \cite[\LP{2612.02665v2}{45}]{L8} gives the limit. The lower estimate on every sufficiently late block excludes arbitrarily long gaps of the indicated length between large values.

\subsection{First powers of split primes}

For the set $\mathcal P$ of split primes from Section~\ref{ss:triple} and $b>0$ put $r_b=e^{-b}$, $c_b=b(1-r_b)/6$ and define
\begin{align}
 T_r(y)&=\max(0,\min(y-r,1-ry)),\qquad
 U_b(X)=\sum_{\substack{p\in\mathcal P\\p>K}}\log p\,T_{r_b}(X/p),\label{eq:tent}\\
 A_b(t)&=e^{-t/2}\big(U_b(e^t)-c_b e^t\big),\qquad
 H_K(X)=\sum_{\substack{p\in\mathcal P\\ p>K}}\log p\,(1/p-1/X)_+ .\label{eq:center}
\end{align}
The sum in \eqref{eq:tent} counts first powers alone. Its contribution vanishes unless $r_b X<p<X/r_b$.

\begin{theorem}[Split primes]\label{th:first}
Each of the following inequalities, required for every sufficiently large $X$, is equivalent to $\alpha=0$.
\begin{equation}\label{eq:sign}
 A_{\log4}(\log X)<0,\qquad A_{\log8}(\log X)<0,\qquad
 H_K(64X)-H_K(X)<\log 2.
\end{equation}
In each case the weak inequality on arbitrarily late whole blocks $X=m^s$ of Theorem~\ref{th:sign} suffices. Under the line condition the three upper limits, for the first two functions and for $\sqrt X(H_K(64X)-H_K(X)-\log2)$ respectively, are strictly less than $-1/20,-3/10,-3/5$.
\end{theorem}

The planimeter computes signed double area. With first powers its value in Corollary~\ref{cor:triangle} is $56\sqrt X\,A_{\log8}(\log X)$. With all powers Proposition~\ref{pr:whole} uses the same orientation and quaternion coefficient. For example, $37$ contributes nothing to the identity sum whereas $37^2$ changes the slope at the middle vertex (Example~\ref{ex:square}).

\subsection{The loss in the factorization of three coprime integers}

Let $\rad(x)=\prod_{p\mid x}p$ for a positive integer $x$. In \cite[Lemma 4.2, \LP{2612.03616v1}{16}]{L3}, Liu writes
\begin{equation}\label{eq:fac}
 x=w\prod_{e=1}^r u_e^e,\qquad (u_e,u_f)=1\quad(e\ne f)
\end{equation}
with positive integral factors. The quantity needed in his proof is
$F_r=\sum_{e=1}^r(e-1)\log u_e$. Let $\ell_r$ be the least number such that every $x$ has a factorization \eqref{eq:fac} with
\begin{equation}\label{eq:loss}
 F_r\ge (1-\ell_r)\log x-\log\rad(x).
\end{equation}
As in Liu's lemma, no coprimality condition is imposed on $w$.

\begin{theorem}[Coprime factorization]\label{th:abc}
One has $\ell_1=1$, $\ell_2=1/2$, $\ell_3=2/5$. For $r\ge4$,
\begin{equation}\label{eq:bounds}
 \frac{2}{r+3}\le\ell_r\le L_r:=\frac{2(r-2)}{r^2-r-1}
                   <\frac{2}{r+1}<\frac2r.
\end{equation}
For these $r$ the exact value is
\begin{equation}\label{eq:best}
 \ell_r=\max_{1\le v\le\lceil r(r+3)(r-2)/(r-3)\rceil}
 \frac{v-1-\max_{1\le e\le r}(e-1)\lfloor v/e\rfloor}{v}.
\end{equation}
\end{theorem}

Take $x=p^{r+1}$ with $r$ even. Liu puts $p^2$ in $u_{r/2}$ since $\lceil(r+1)/r\rceil=2$ and $\lfloor(r+1)/2\rfloor=r/2$. I put $p$ in $u_r$. Both choices leave $w=p$. All other components equal one.
\[
\begin{array}{c|c|c|c}
 &\text{component}&F_r&\log x-F_r\\ \hline
 \text{Lemma 4.2 of \cite{L3}}&u_{r/2}=p^2&(r-2)\log p&3\log p\\
 \text{second choice}&u_r=p&(r-1)\log p&2\log p
\end{array}
\]
The saving is $\log p$. Subtraction of $\log\rad(x)$ leaves losses $2\log p$ and $\log p$, respectively. To improve the uniform coefficient $2/r$ one must treat every valuation, as in Section~\ref{sec:abc}.

\begin{corollary}[Liu's first system]\label{cor:margin}
With Liu's parameters $r=600j$ and $D$ in \cite[\S4.1]{L3}, the lower bound $1/4$ for the first normalized margin in his proof of Lemma~4.3 can be replaced by
\[
 \frac14+\frac{3D(r-1)}{2r(r^2-r-1)}.
\]
Alternatively the same bound $1/4$ holds using only $r-1$ components for each of $a,b,c$. This reduces the number of variables in the factorization from $3r+5$ to $3r+2$.
\end{corollary}

Section~\ref{sec:margin} carries the saving through both systems. Liu's subsequent degree and height estimates still give the same final constant in $c\le C_\varepsilon\rad(abc)^{1+\varepsilon}$.

\paragraph{Acknowledgments.} I thank Baiying Liu for his detailed comparison of our arguments and for suggesting the splitting field of the cubic. The index on page~\pageref{sec:pages} identifies the passages discussed here.

\section{Outline of the proofs}\label{sec:outline}

\paragraph{Part I. Signs and prime squares.}
For each unramified prime I mark the cylinder by one minus the number of roots of the cubic modulo $p$. This determines the contribution of every power of $p$. In particular the square of a transposition contributes to the identity sum. The constant for two intervals of width $b=\ell\beta$ in \eqref{eq:Q} is $-2c_b$. On retaining only the primes the constant in $A_b$ is $-4(1-\sqrt{r_b})^2/3$.

On the line I bound the sum over the zeros by evaluating the same compact kernel at separation zero. The bound lies strictly below the absolute value of each constant at $b=\log4,\log8$. If a zero lies to the right of the line, I isolate its contribution by dividing a positive kernel's transform by the corresponding linear factor as many times as necessary. The undivided kernel has mean zero against the growing terms. These facts give peaks of both signs. A bound on the variation turns each peak into a run of consecutive samples. For the 24 intervals I can fix the gaps because the geometric factors in the transform have no zeros in the open right half of the strip.

\paragraph{Part II. The prime cylinder and the interval inequality.}
The planimeter computes the signed area of a closed polygon. A change of fitted slope shears the polygon and leaves its area unchanged. I use this invariance to calculate the numerator of the correlation. To measure the positive and negative parts individually I multiply the factors belonging to closed quaternion rectangles. Changing the side lengths gives the least-squares slope and the residual. Prime squares contribute to the leading term even after this minimization.

For Liu's Arithmetic Input~1.1 \cite{L2} the same lower endpoint of the dilation interval serves every class. In Section~\ref{sec:composite} the weight on prime squares determines the drift of the sum over composites. For the signed correlations I solve Grama's recurrence with its endpoint term, which permits the use of powers strictly below $X$. Liu's lift count gives the combination of labels for which Thorner's theorem in the quadratic field bounds the interpolation error.

The proof of Theorem~\ref{th:prime3} uses two signs. In Section~\ref{sec:diagonal} the zero terms on the line are squares in the difference between the diagonal and the correlation. In Section~\ref{sec:gauss} the determinant of the moment matrix has opposite signs for the omitted prime squares and for a leading conjugate pair off the line. I then compare the integral of the positive part with a weighted count at fourth powers.

\paragraph{Part III. The factorization in Liu's $abc$ argument.}
For $p^v$ I maximize $(e-1)\lfloor v/e\rfloor$ over $1\le e\le r$. A bound for large $v$ reduces the computation of the uniform loss to the finite maximum in \eqref{eq:best}. Substitution in Liu's Lemma~4.3 gives Corollary~\ref{cor:margin}.

\paragraph{Part IV. Artin orders and progression estimates.}
I compare the orders recovered from all prime powers with those obtained from first powers, prove a version of the Laplace step with an averaged hypothesis, and determine the constants in the two progression estimates. I then examine the field and moment hypotheses needed to use these conclusions elsewhere. In Appendix~\ref{sec:rot} I sum over the integers $m$ with $0\le\log m\le T$, the same interval that Liu uses to define $C(T)$.

\part{Signs of Frobenius correlations}
\section{Two translates and the contribution of squares}\label{sec:liu}

\subsection{From a Frobenius mark to all prime powers}\label{ss:marks}

In \cite[\S5.1, (5.1)--(5.2), \LP{2612.02047v1}{23}]{S1} I used the scalar mark
\[
 a_p=1-\#\{x\in\mathbb F_p:x^3-x-1=0\},\qquad p\ne23.
\]
My quaternion painting uses the corners $\mathbf i-\mathbf j,\ \mathbf j+\mathbf k,\ -\mathbf k-\mathbf i$ and the normal $\mathbf i+\mathbf j-\mathbf k$. The image of one corner and the sign on the normal specify the permutation. In \eqref{eq:Q} the label is always $e$. The order of the permutation suffices, so the scalar mark already carries all the information required by \eqref{eq:Q}.
\[
\begin{array}{c|r|c|c|c}
 \text{class}&a_p&\text{order}&j\text{ with }g_p^j=e&\text{example}\\ \hline
 \text{identity}&-2&1&\text{all}&59\\
 \text{transposition}&0&2&2\mid j&37\\
 \text{three-cycle}&1&3&3\mid j&31
\end{array}
\]
Indeed the numbers of fixed roots are $3,1,0$. The first two selectors are
\begin{equation}\label{eq:marks}
 \ind_{g_p=e}=\frac{a_p(a_p-1)}6,\qquad
 \ind_{g_p^2=e}=1-\frac{a_p(a_p+2)}3 .
\end{equation}
For example $37$ has the single root $13$, while the roots at $59$ are $4,13,42$. With $K=23$, my original scalar sum gives zero weight to $37$. Applying the selector before summation restores the term at $37^2$ with coefficient $\log37$. The average of the second selector over $S_3$ is $4/6$. This average gives the prime-square correction in Proposition~\ref{pr:constants}.

There is also a one-root test for the first selector when $p>23$. The differences of the roots of the cubic satisfy
\[
 (t^3-3t)^2+23=0.
\]
Indeed, if $t$ is the difference of two roots and $z$ is the third, then $t^2=4-3z^2$ and $z(z^2-1)=1$. Conversely put $d=1-t^2$. The sextic says $27-3d^2-d^3=0$, so $d\ne0$. Taking $z=3/d$ gives $z^3-z=1$ and $t^2=4-3z^2$. The roots are therefore $z$ and $(-z\pm t)/2$ by division by $x-z$. They are distinct since $p\ne23$. Thus one solution of the sextic modulo $p$ recovers the entire split triple. For instance $t=9$ gives $z=42$ and the other two roots $13,4$ modulo $59$.

\subsection{The signed sum for two identity intervals}

I follow the two-interval argument of \cite[\S7 and (22), \LP{2612.02665v2}{45}]{L8}. Formula (22) absorbs a bounded term in the error. To determine the sign when the exponent is zero I evaluate its limit. In this part $b$ denotes a log width and $r=e^{-b}$. Put
\begin{equation}\label{eq:D}
 H_b(v)=e^{-v/2}T_r(e^v),\qquad
 D_b(z)=\int_{\R}H_b(v)e^{-zv}\,dv
 =\frac{(1-e^{-b(1/2-z)})(1-e^{-b(1/2+z)})}{1/4-z^2}.
\end{equation}
The clipped cells of \cite[\S5.2, (5.3)--(5.4), \LP{2612.02047v1}{24}]{S1} give a direct construction of this kernel. Put $g_b(u)=e^{-u/2}\ind_{[0,b)}(u)$. For $0\le v\le b$ the common cell is $[v,b)$, whence
\[
 \int_{\R}g_b(u-v)g_b(u)\,du=e^{v/2}\int_v^b e^{-u}\,du=H_b(v).
\]
Interchanging the cells gives evenness, and disjoint cells give zero. Multiplying the two transforms gives \eqref{eq:D}, including the values by continuity
\[
 D_b(1/2)=b(1-r)=6c_b,\qquad D_b(0)=4(1-\sqrt r)^2 .
\]
There is no zero of $D_b$ for $|\Re z|<1/2$.

For $e^b<K$ and $t>b$, let $E_b(t)$ denote \eqref{eq:Q} on the two intervals $[0,b)$ and $[t,t+b)$ of heights $1,e^{t/2}$. At $b>1/10$ this is an auxiliary integral. I return to admissible intervals in Section~\ref{sec:sign}.

\begin{lemma}\label{le:two}
One has
\begin{equation}\label{eq:allpowers}
 E_b(t)=\sum_{\substack{p>K,\ j\ge1\\g_p^j=e}}
      \frac{\log p}{p^{j/2}} H_b(t-j\log p)
       -c_b(e^{t/2}+2+e^{-t/2}).
\end{equation}
For heights $u,v e^{t/2}$ with $u,v\ge0$, one has $Q(f)=uv E_b(t)-c_b(u-v)^2$.
\end{lemma}
\begin{proof}
The shift $j\log p$ exceeds $b$, so only the overlap from the first interval to the second contributes. For $n=p^j$ the relevant integral is $uv e^{t/2}$ times the integral of $e^{-x}$ over $[t,t+b)\cap[\log n,\log n+b)$. It equals $uv H_b(t-\log n)/\sqrt n$. The subtracted product is $c_b(u+v e^{-t/2})(u+v e^{t/2})$. Expanding proves both formulas.
\end{proof}
In particular the supremum of $Q(f)_+/(u^2+v^2)$ over nonzero pairs is $E_b(t)_+/2$, attained at $u=v$. This also accounts for the factor $1/2$ in Liu's $C_2(T)$.

\subsection{The sextic field and its two quadratic forms}\label{sec:real}

The cubic has no rational root and has discriminant $-23$. It follows that $G=S_3$.
Let $\chi(n)=(n/23)$, the character of discriminant $-23$. Write $r_0(n),r_1(n)$ for the numbers of integral representations, with signs, by
\[
 Q_0(x,y)=x^2+xy+6y^2,\qquad Q_1(x,y)=2x^2+xy+3y^2.
\]
Set $A=(r_0+2r_1)/2$, $C_3=(r_0-r_1)/2$. Their Dirichlet series give
\begin{equation}\label{eq:Fc}
 D_A=\zeta L(\cdot,\chi),\qquad D_3=\sum_{n\ge1}C_3(n)n^{-s},\qquad
 \zeta_W=D_A D_3^2 .
\end{equation}
The Dirichlet series start in $\Re s>1$. The reduced forms of discriminant $-23$ are $(1,1,6)$ and $(2,\pm1,3)$. The quadratic field $F_0=\Q(\sqrt{-23})$ has two units and class number three. Inertia at $23$ is a transposition since it fixes the simple root and acts nontrivially on the other two. Thus $W/F_0$ is unramified and is its Hilbert class field. The three ideal classes give counts $r_0(n)/2,r_1(n)/2,r_1(n)/2$ by the ideal norm forms and conjugation. Summing with a nontrivial class character gives $C_3$. The two conjugate characters have the same series, proving \eqref{eq:Fc} by abelian factorization. At $23$ the prime of $F_0$ is principal since its class has order dividing two.
In particular $W$ has three complex places and absolute discriminant $23^3$. A prime $p\ne23$ splits completely precisely when it is represented by the principal form $Q_0$. This gives a second way to identify $\mathcal P$.

For later use write $\Lambda_F$ for the coefficients of $-\zeta_F'/\zeta_F$ for a number field $F$. The ordinary prime ideal theorem for fixed fields \cite[Thm.~1.1, (1.6)]{HM} gives, for $F=\Q,F_0,W$,
\begin{equation}\label{eq:pit}
 \sum_{n\le y}\Lambda_F(n)=y+O_F\big(y e^{-c\sqrt{\log y}}\big)
\end{equation}
with $c>0$ depending on the field. Any fixed exceptional term can be absorbed in this error. For $p\ne23$ one has $\Lambda_W(p^j)=6\ind_{g_p^j=e}\log p$. Higher powers in \eqref{eq:pit} contribute $O(\sqrt y\log y)$ by Chebyshev.

\subsection{The constants for prime powers and for primes}

\begin{prop}\label{pr:constants}
Write $z_\rho=\rho-1/2$ and count zeros with multiplicity. For fixed $b>0$, as $t\to\infty$,
\begin{align}
 6 E_b(t)&=-\sum_\rho D_b(z_\rho)e^{z_\rho t}-2b(1-r)+o(1)
                           &&(e^b<K),\label{eq:full}\\
 A_b(t)&=-\tfrac16\sum_\rho D_b(z_\rho)e^{z_\rho t}-D_b(0)/3+o(1).
                  \label{eq:exp}
\end{align}
\end{prop}
\begin{proof}
For the sum $\sum_{n\ge1}\Lambda_W(n)H_b(t-\log n)/\sqrt n$ the Mellin inversion formula gives the integral of
$-(\zeta_W'/\zeta_W)(w)D_b(w-1/2)e^{(w-1/2)t}$
on $\Re w=3/2$ with measure $dw/(2\pi i)$. Shift to $\Re w=-1/4$. The pole at one contributes $6c_b e^{t/2}$. The residue at zero is $O(e^{-t/2})$ and the new integral is $O(e^{-3t/4})$.

For this and subsequent shifts, the completed product \cite[\S2]{GM} and Stirling's estimate give $O(\log(2+Y))$ zeros per unit interval at height $Y$. Choose horizontal edges at distance $\gg1/\log(2+Y)$ from the ordinates. The logarithmic derivatives there are $O(\log^2(2+Y))$, and on $\Re w=-1/4$ they are $O(\log(2+|\Im w|))$ by reflection. The kernel $D_b$ decays quadratically on fixed vertical strips. In particular $\sum_\rho |D_b(z_\rho)|(1+|z_\rho|)^{1/2}<\infty$.

Each excluded prime contributes only a bounded number of powers in the support and hence $o(1)$. Inserting the expansion in \eqref{eq:allpowers} cancels $6c_b e^{t/2}$ and leaves $-12c_b$, proving \eqref{eq:full}.

For \eqref{eq:exp} remove the powers $p^j$, $j\ge2$, before subtracting the mean. The terms with $j\ge3$ cost $O((1+t)e^{-t/6})$ by Chebyshev. Exactly four elements of $S_3$ square to $e$. The identity primes have density $1/6$ by \eqref{eq:pit} for $W$. The transpositions are the inert primes in $F_0$ and have density $1/2$. Consequently
\[
 \sum_{p\le y,\,p>K,\,g_p^2=e}\log p=\frac23y+O\big(y e^{-c'\sqrt{\log y}}\big).
\]
By partial summation with $v=t-2\log p$ the squares contribute
\[
 \sum_{p>K,\,g_p^2=e}\frac{\log p}{p}H_b(t-2\log p)
        =\frac23\cdot\frac12\int_{\R}H_b(v)\,dv+o(1)=D_b(0)/3+o(1).
\]
This proves \eqref{eq:exp}.
\end{proof}

\paragraph{Individual Artin orders.}
The square correction also occurs in the comparison of \cite[\S\S4.3, 6.2]{L1} with \cite[p.~28, (13)--(14)]{L8}. For an irreducible character $\psi$ of $G$ the residue of the prime series $\sum_{p\ne23}\psi(g_p)(\log p)p^{-w}$ at $w=1/2+i\gamma$ equals
\[
 -\ord_{1/2+i\gamma}L_\psi
       -\frac{\ind_{\gamma=0}}{12}\sum_{g\in S_3}\psi(g^2).
\]
Indeed subtract the squares from the logarithmic derivative. The mean of $\psi(g^2)$ is one for each of the three characters. Its nonconstant character components give regular terms at $\Re(2w)=1$, and higher powers converge absolutely there. The correction at zero ordinate is $-1/2$ for each character and $-1/3$ for the split indicator. A bound on the regular character alone controls only a weighted sum of the orders.

\section{Both signs on every sufficiently late block}\label{sec:two}

The lower bound in Liu's Corollary~12.4 concerns a supremum over separations up to $T$. I need a lower bound within an interval that starts at a prescribed point. I also need each sign separately, because a fitted linear term can favor either sign.

\begin{lemma}\label{le:blocks}
Suppose $\alpha>0$. Let $F$ be real for $t\ge0$ and suppose
\[
 F(t)=\sum_{\Re z>0} a_z e^{zt}+O(1),\qquad
 \sum_z |a_z|(1+|z|)^{1/2}<\infty ,
\]
where $z$ ranges over the distinct $z_\rho$ of positive real part, $a_{\bar z}=\overline{a_z}$ and $a_z\ne0$. For every fixed $s>0$, both choices of sign and every $0<\eta<\alpha$, one has
\begin{equation}\label{eq:twosigns}
 \sum_{m=M}^{N_M}\frac{(\pm F(s\log m))_+}{m}
       \gg_{\eta,s,F} M^{s\eta}
\end{equation}
for all sufficiently large $M$. No zero is required to attain the supremum $\alpha$.
\end{lemma}

\subsection{A positive kernel for the zeros of \texorpdfstring{$\zeta_W$}{zeta W}}

The three factors of $\zeta_W$ in \eqref{eq:Fc} give a positive convolution kernel. I construct it explicitly, since its decay determines the length of the block.
First put
\begin{align*}
 k_1(v)&=2e^{3v/2}\sum_{n\ge1} n\chi(n)
                      \exp(-\pi n^2 e^{2v}/23),\\
 k_2(v)&=e^{v/2}\sum_{n\ge1} C_3(n)
                      \exp(-2\pi n e^v/\sqrt{23}).
\end{align*}
Both are even. For $k_1$, split the odd theta sum weighted by $n$ into residue classes and apply Poisson summation. In the $e^{-2\pi i x\xi}$ convention the transform of $xe^{-\pi a x^2}$ is $-i\xi a^{-3/2}e^{-\pi\xi^2/a}$. The Gauss sum $i\sqrt{23}$ gives the factor $e^{-3v}$ on the unscaled series under $v\mapsto-v$. For $k_2$ the matrices of $2Q_i/\sqrt{23}$ have determinant one. A quarter turn carries each to its inverse. Poisson summation on both lattices gives the factor $e^{-v}$ and the two origins cancel.

For $v\ge0$ the first four signs in $k_1$ are positive. With $u=\pi e^{2v}/23$ the remaining tail relative to the first term is bounded by
$\int_4^\infty x e^{-u(x^2-1)}\,dx=e^{-15u}/(2u)<1/2$.
In $k_2$ the first coefficient is one, and $|C_3(n)|\le A(n)\le\sum_{d\mid n}1\le n$. With $x=e^{-2\pi e^v/\sqrt{23}}<0.28$ the relative tail is at most $(1-x)^{-2}-1<1$. Their transforms with weight $e^{(s-1/2)v}$ are therefore positive for real $s$. Integration, first for $\Re s>1$, gives
\[
 (23/\pi)^{(s+1)/2}\Gamma((s+1)/2)L(s,\chi),\qquad
 (\sqrt{23}/(2\pi))^s\Gamma(s)D_3(s)
\]
respectively. Double exponential decay at both ends gives continuation. Since $\zeta(s)<0$ for $0<s<1$ by the alternating series, $\zeta_W$ has no real zero there. In particular the center contributes no zero.

For $u_n=\pi n^2 e^{2v}$ put
\[
 k_0(v)=e^{v/2}\sum_{n\ge1}(4u_n^2-6u_n)e^{-u_n},\qquad
 \mathcal K=k_0*k_1*k_2,
\]
with the two kernels just defined. All three factors are strictly positive and even. For $k_0$ apply $\partial_v^2-1/4$ to the Jacobi transformation for $e^{v/2}\sum_{n\ge1}e^{-u_n}$. This kills the defect, which is a linear combination of $e^{v/2}$ and $e^{-v/2}$. For $v\ge0$ each summand of $k_0$ is positive. With the convention
$\mathcal B f(z)=\int_{\R}e^{-zv}f(v)\,dv$,
evenness and integration give
\[
 \mathcal B k_0(s-1/2)
   =\tfrac12s(s-1)\pi^{-s/2}\Gamma(s/2)\zeta(s).
\]
Together with the other two transforms this gives
$\mathcal B\mathcal K(\nu-1/2)=0$ for each nontrivial zero $\nu$ of $\zeta_W$. A single copy of $k_2$ suffices since only vanishing is required.

Each $k_i$ is comparable in its two tails to $\exp(a_i|v|-b_i e^{p_i|v|})$ for some $a_i,b_i>0$ with $(p_0,p_1,p_2)=(2,2,1)$, by its first term. Thus $\mathcal K$ has the effective bound
\begin{equation}\label{eq:tail}
        \mathcal K(v)\ll\exp\!\left(-\frac{2\pi}{\sqrt{23}} e^{|v|/2}\right).
\end{equation}
Indeed $(b_0,b_1,b_2)=(\pi,\pi/23,2\pi/\sqrt{23})$. When $\sum_i v_i=v$, apply the arithmetic-geometric mean inequality to $b_0 e^{2|v_0|}, b_1 e^{2|v_1|}$ and two copies of $b_2e^{|v_2|}/2$. Their sum is at least $(4\pi/\sqrt{23}) e^{|v|/2}$. Reserve half this decay and convolve the remaining bounded integrable factors.

\subsection{The contribution of a selected zero}

\begin{proof}[Proof of Lemma~\ref{le:blocks}]
Write $B_+(t)=\sum_{\Re z>0}a_z e^{zt}$ for all real $t$. It is real by conjugation. By \eqref{eq:tail} and absolute convergence, $\calK*B_+=0$. Put
\[
 L=s\log M,\qquad t_*=L+2\log\log M,\qquad I=[L,L+4\log\log M].
\]
Fix one growing exponent $z_*$. I construct a function $H_*$ with
\[
 |H_*|\le C_*\mathcal K,\qquad
 \mathcal B H_*(z)=\frac{\mathcal B\mathcal K(z)}{(z-z_*)^{m_*}},
            \qquad m_*=\ord_{z_*}\mathcal B\mathcal K .
\]
For each factor $k$ whose transform vanishes at $z_*$, replace it by
\[
 e^{z_*v}\int_{-\infty}^{v} e^{-z_*u}k(u)\,du
          =-e^{z_*v}\int_v^\infty e^{-z_*u}k(u)\,du .
\]
The derivative minus $z_*$ times this function equals $k$, so the transform is divided by $z-z_*$. Repeat through the multiplicity in that factor. At every step the result is bounded in modulus by a constant times the original $k_i$. Indeed on the right the right-hand integral has this bound by the tail comparison above and $e^{p_i y}\ge1+p_i y$ for $y\ge0$. On the left use the left-hand integral. On compact intervals use strict positivity. Convolving the three resulting factors gives $H_*$.

Consequently $H_* * B_+$ consists of exactly one nonzero exponential. Its coefficient is nonzero since $a_{z_*}\ne0$ and the division removed the full order of vanishing. For either sign,
\[
 [\calK*(\pm B_+)_+](t_*)=\tfrac12[\calK*|B_+|](t_*)
                      \gg_* e^{\Re z_*\,t_*}.
\]
The omitted part $|v|>2\log\log M$ costs $O(e^{\alpha t_*}M^{-c_1})$ with $c_1>0$ by \eqref{eq:tail} and $|B_+(u)|\ll e^{\alpha\max(u,0)}$. On each cell $[s\log m,s\log(m+1)]$ intersected with $I$, the oscillation of $B_+$ is $O_s(e^{\alpha t_*}(\log M)^{2\alpha}M^{-1/2})$. This follows from $|e^{zh}-1|\ll |zh|^{1/2}$ for $0\le h\le1$, $0\le\Re z\le1/2$, and the weighted absolute convergence above. Choose $\Re z_*>\eta$ sufficiently close to $\alpha$ that $s(\alpha-\Re z_*)<\min(c_1,1/2)$. Both errors are then $o(e^{\Re z_*t_*})$. The cells have lengths at most $s/m$. The bounded remainder in $F$ costs $O(1)$ against the kernel. Since $\calK$ is bounded, comparison with the left endpoints gives
\[
       \sum_{m=M}^{N_M}\frac{(\pm F(s\log m))_+}{m}
                         \gg_{*,s}e^{\Re z_*\,t_*}.
\]
Since $t_*\ge s\log M$, this proves \eqref{eq:twosigns}.
\end{proof}

\subsection{Consecutive values of one sign}

A maximum alone need not control neighboring samples. In this problem the half moment in Lemma~\ref{le:blocks} controls their variation. I will use the following consequence for the two interval constructions, the first-power sums and the composite sum.

\begin{corollary}\label{cor:signruns}
Assume the hypotheses of Lemma~\ref{le:blocks}. Fix $s>0$, $0<\eta<\alpha$ and $0<\varepsilon<1$. Every sufficiently late block $[M,N_M]$ contains two disjoint runs, each of at least $\lceil M^{1-\varepsilon}\rceil$ consecutive integers. On the first run $F(s\log m)>M^{s\eta}$ and on the other $F(s\log m)<-M^{s\eta}$. The order of the runs is unrestricted.
\end{corollary}
\begin{proof}
Choose $\eta<\eta'<\alpha$ so close to $\alpha$ that $s(\alpha-\eta')<\varepsilon/2$. Fix one sign. By \eqref{eq:twosigns} and the harmonic sum over the block there is an integer $m_0$ there with
\[
         \pm F(s\log m_0)\gg M^{s\eta'}/\log\log M .
\]
For $|m-m_0|\le\lceil M^{1-\varepsilon}\rceil$ inside the block, the arguments differ by $O_s(M^{-\varepsilon})$. The exponential series and its bounded remainder give
\[
 |F(s\log m)-F(s\log m_0)|
 \ll_{F,s} 1+M^{s\alpha}(\log M)^{4\alpha}M^{-\varepsilon/2}
 =o(M^{s\eta'}/\log\log M).
\]
Here I used $|e^{zh}-1|\ll|zh|^{1/2}$ for $|h|\le1$, $0\le\Re z\le1/2$. At least one side of $m_0$ contains the required number of integers, since $N_M/M\to\infty$. Repeat with the other sign. The strict inequalities make the runs disjoint.
\end{proof}

\section{Proof of the sign criteria}\label{sec:sign}

\subsection{The sum of the absolute values on the critical line}

Suppose $\alpha=0$ and write $\rho=1/2+i\gamma$. By \eqref{eq:D} one has
\[
 D_b(i\gamma)=\frac{|1-\sqrt r\,e^{ib\gamma}|^2}{1/4+\gamma^2}\ge0,\qquad
 S_b=\sum_\gamma D_b(i\gamma),\quad r=e^{-b}.
\]
Repeated ordinates are counted with their multiplicities.

\begin{lemma}\label{le:abs}
One has $S_{\log4}<1.67$ and $S_{\log8}<1.48$.
\end{lemma}
\begin{proof}
The completed zeta function of $W$, up to a positive constant, is
$23^{3w/2}(2\pi)^{-3w}\Gamma(w)^3\zeta_W(w)$. Its logarithmic derivative gives
\begin{align}
 S_b={}&(2b+3\log23-6\log(2\pi)-6\gamma_{\rm E})(1-r)\nonumber\\
       &+6\{br-(1-r)\log(1-r)\}
           -2\sum_{n\ge1}\frac{\Lambda_W(n)}{\sqrt n}H_b(\log n).
           \label{eq:abs}
\end{align}
Indeed integrate the logarithmic derivative against $D_b(w-1/2)$ on $\Re w=c>1$, shift to $1-c$ and reflect. The poles at zero and one contribute $2D_b(1/2)$. The Euler series gives the last term. For the gamma factor use
\[
 \frac{\Gamma'}{\Gamma}(w)=-\gamma_{\rm E}+
       \int_0^\infty\frac{e^{-v}-e^{-wv}}{1-e^{-v}}\,dv .
\]
The integral of the absolute value is $O_c(1+\log(2+|w|))$ by splitting at $1/(1+|w|)$ and at one. Quadratic decay of $D_b$ permits interchange. Inversion leaves the integrand
\[
 \frac{(1-r)e^{-v}-e^{-v/2}H_b(v)}{1-e^{-v}}
  =\begin{cases}r,&0<v\le b,\\ (1-r)/(e^v-1),&v>b.\end{cases}
\]
Integration proves \eqref{eq:abs}. Drop the nonpositive prime sum. For the two stated bounds it suffices to use $\gamma_{\rm E}>\sum_{j=1}^{10}1/j-\log10-1/20>0.575$, $\log(2\pi)>1.837$ and the upper bounds $3.136,0.694,0.288,0.134$ for the logarithms of $23,2,4/3,8/7$ respectively.
\end{proof}

\subsection{Passage to strictly separated intervals}

\begin{proof}[Proof of Theorem~\ref{th:sign}]
Let $b=\ell\beta$. If the gaps in \eqref{eq:list} are closed, the two groups become the two intervals defining $E_b(t)$. There is no prime-power interaction within a group since the group length tends to $b\le\log8<\log K$. Each endpoint moves by $O(e^{-2t})$. In the cross term the weight, including the height $e^{t/2}$, is $O(e^{-t/2})$ on the second group. Chebyshev's estimate $\sum_{p^j\le e^{t+b+1}}\log p\ll e^t$ therefore bounds the total change by $O(e^{-3t/2})$. The product of the two integrals in \eqref{eq:Q} changes by the same order. Thus \eqref{eq:full} gives
\begin{equation}\label{eq:fam}
 6Q(f_{\ell,t})=-\sum_\rho D_b(z_\rho)e^{z_\rho t}-2b(1-e^{-b})+o(1).
\end{equation}
On the line the upper limit of the right side is at most $S_b-2b(1-e^{-b})$. For $\ell=14$ this is less than $1.67-3\log2<0$. For $\ell=21$ it is less than $1.48-(21/4)\log2<0$. This proves eventual negativity and hence the assertion on blocks.

If $\alpha>0$, the terms with $\Re z_\rho\le0$ in \eqref{eq:fam} are bounded in sum. After combining repetitions, every growing coefficient is nonzero by \eqref{eq:D}. Lemma~\ref{le:blocks} gives both signs on every sufficiently late block. This contradicts nonpositivity on arbitrarily late whole blocks.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:restricted}]
The energy lies between $2$ and $2\ell$. Equation~\eqref{eq:fam} gives
$R_{\ell,s}^{\pm}(M)\ll N_M^{s\alpha}$, which suffices if $\alpha=0$. Otherwise Lemma~\ref{le:blocks} and $\sum_{M\le m\le N_M}1/m=O_s(\log\log M)$ give
\[
 R_{\ell,s}^{\pm}(M)\gg_{\ell,s,\eta}M^{s\eta}/\log\log M
 \qquad(0<\eta<\alpha)
\]
on every sufficiently late block. Since $\log N_M\sim\log M$, this gives the first limit. For the positive sign all these lists are admitted at $T=s\log N_M+\ell\beta+1$ for large $M$. The second limit is Liu's Corollary~12.4.
\end{proof}

The maximum over a block need not equal the supremum at any finite cutoff. The negative sign in \eqref{eq:restricted} is a further conclusion about the signed numerator. Equation~\eqref{eq:fam} also satisfies the hypotheses of Corollary~\ref{cor:signruns} when $\alpha>0$. Hence each of the two signs persists for at least $\lceil M^{1-\varepsilon}\rceil$ consecutive samples above the stated magnitude on every sufficiently late block.

\subsection{Fixed gaps and consecutive values}\label{ss:fixed}

In \eqref{eq:list} the gaps tend to zero. I now use two copies of one fixed arrangement of twelve intervals. Only their separation and the overall height of the second copy depend on the scale. At square scales a comparison of two integers determines the sign.

Put
\[
 u=\frac{41}{39},\qquad d=2\log u,\qquad R=\frac{221}{200},
 \qquad b=\log R,\qquad r=1/R.
\]
Here $b<1/10$, $d-b=\log(1+59/336141)>0$ and $B=11d+b<\log 8$.
Take $t>B$. For $0\le j\le11$ place intervals of width $b$ at
$jd$ and $t+jd$, of heights $u^j$ and $e^{t/2}u^j$ respectively.
Every label is $e$. Denote the value of \eqref{eq:Q} by $Q_*(t)$.
The energy is exactly $24$ since each interval contributes one. The gap between the two copies is $t-B>0$ and all internal gaps are $d-b>0$.

\begin{theorem}[The 24 intervals with fixed gaps]\label{th:fixed}
The condition $\alpha=0$ is equivalent both to eventual negativity of $Q_*(t)$ and to a uniform upper bound for $Q_*(2\log m)$ over all sufficiently large integers $m$. If $\alpha=0$, then $\limsup_{t\to\infty} Q_*(t)<-0.0049$.
For any fixed $s>0$ and either sign one has
\[
 \lim_{M\to\infty}
 \frac{\log\big(1+\max_{M\le m\le N_M}(\pm Q_*(s\log m))_+/24\big)}
 {s\log M}=\alpha .
\]
If $\alpha>0$, fix $0<\eta<\alpha$ and $0<\varepsilon<1$.
For each sign every sufficiently late block $[M,N_M]$ contains
$\lceil M^{1-\varepsilon}\rceil$ consecutive integers $m$ on which
$\pm Q_*(s\log m)>M^{s\eta}$. The two runs may be in different parts
of the block. The same assertion holds for the signed readings in
Theorem~\ref{th:sign}.
\end{theorem}

\begin{proof}
Write $g(x)=\sum_{j=0}^{11}e^{-(x-jd)/2}\ind_{[jd,jd+b)}(x)$.
After multiplication by $e^{-x/2}$ the whole test is $g(x)+g(x-t)$.
The autocorrelation $h(v)=\int g(x-v)g(x)\,dx$ and its transform are
\begin{align*}
 h(v)&=\sum_{k=-11}^{11}(12-|k|)H_b(v-kd),\\
 D_*(z)&=D_b(z)\bigg(\sum_{j=0}^{11}e^{jdz}\bigg)
                    \bigg(\sum_{j=0}^{11}e^{-jdz}\bigg).
\end{align*}
Each coefficient counts pairs of intervals with a given difference of
starts. The geometric sums can vanish only on $\Re z=0$. Also
$D_*(i\gamma)\ge0$.

Since $B<\log K$, only the forward cross term can contain a prime
power. Its kernel is $h(t-j\log p)$. The mean is
$D_*(1/2)(2+e^{t/2}+e^{-t/2})/6$.
Thus the contour shift of Proposition~\ref{pr:constants}, with
$D_*$ in place of $D_b$, gives
\begin{equation}\label{eq:fixedexp}
 6Q_*(t)=-\sum_\rho D_*(z_\rho)e^{z_\rho t}
            -2D_*(1/2)+O_K(e^{-t/2}).
\end{equation}
The finite products preserve quadratic decay on vertical strips.

Suppose first that $\alpha=0$. As in the proof of Lemma~\ref{le:abs},
drop the nonpositive prime contribution. The gamma integral gives
\[
 \limsup Q_*(t)
 \le C h(0)+\int_0^\infty
       \frac{e^{-v}h(0)-e^{-v/2}h(v)}{1-e^{-v}}\,dv,\qquad
 C=\tfrac12\log23-\log(2\pi)-\gamma_{\rm E}.
\]
The term $k=0$ is the single interval integral already evaluated.
For $v>0$ the terms with $k<0$ vanish, while those with $k>0$
contribute only through $h(v)$. Consequently the upper bound is
\begin{equation}\label{eq:fixedbound}
 (1-r)\left(12A-\sum_{k=1}^{11}(12-k)L(kd)\right),
 \qquad A=C+\frac{br}{1-r}-\log(1-r),
\end{equation}
where $(1-r)L(x)=\int_{-b}^b H_b(v)/(2\sinh((x+v)/2))\,dv$
for $x>b$. With $z=e^{-x}$ substitute $y=e^{-v}$ on either side
of zero. This gives
\[
 \frac{(1-r)L(x)}{\sqrt z}=b(1-r)
  +(z^{-1}-r)\log\frac{1-rz}{1-z}
  -(1-r/z)\log\frac{1-z/r}{1-z}.
\]
I record the rounding in this last comparison.
One has $10^6 A<2457240$, and the following are strict lower
bounds for $10^6 L(kd)$, listed in increasing order of $k$.
\[
\begin{array}{c|rrrrrr}
 k&1&2&3&4&5&6\\ \hline
 &1373841&521296&337862&250509&198890&164645\\[2pt]
 k&7&8&9&10&11&\\ \hline
 &140193&121813&107464&95928&86436&
\end{array}
\]
Indeed $\sqrt z=(39/41)^k$. Use $\pi>3.14159$ and
$\gamma_{\rm E}>\sum_{j=1}^{100}1/j-\log100-1/200>0.5772$.
For each rational logarithm reduce by powers of two to $1\le y\le2$
and put $v=(y-1)/(y+1)$. Then
\[
 0\le \log y-2\sum_{j=0}^{11}\frac{v^{2j+1}}{2j+1}
 \le\frac{2v^{25}}{25(1-v^2)} .
\]
This gives the displayed bounds by substitution, also using $y=2$
for $\log 2$. The harmonic bound follows by summing $\int_j^{j+1}(x-j)x^{-2}\,dx <\tfrac12\int_j^{j+1}x^{-2}\,dx$ for $j\ge100$.

In millionths, I obtain $29\,452\,606$ from the first ten weighted lower bounds, leaving $34\,274$ against the diagonal upper bound $29\,486\,880$. This partial comparison leaves the sign undecided. The single pair at lag eleven adds $86\,436$, bringing the sum to $29\,539\,042$ and putting it $52\,162$ above the diagonal bound. Thus \eqref{eq:fixedbound} is less than
\[
 -\frac{21}{221}\cdot52\,162\cdot10^{-6}
 =-\frac{547701}{110500000}<-0.0049 .
\]
Equation~\eqref{eq:fixedexp} gives bounded absolute values on the line, which proves both limits in this case.

For $\alpha>0$ use \eqref{eq:fixedexp}. All coefficients in the growing
sum are nonzero, even after combining multiplicities. Their absolute
values multiplied by $(1+|z|)^{1/2}$ are summable by the unit interval
zero count. Lemma~\ref{le:blocks} therefore applies. The upper bound
$Q_*(s\log m)=O(m^{s\alpha})$ and the proof of
Corollary~\ref{cor:restricted} give the limit for both signs.

Corollary~\ref{cor:signruns} now supplies both runs. Taking $s=2$ rules out even a one-sided upper bound on the square grid and proves the stated equivalences. Its application to \eqref{eq:fam} covers the two other lists.
\end{proof}

\begin{corollary}[The test at square scales]\label{cor:integer}
The condition $\alpha=0$ is equivalent to the validity of \eqref{eq:integer} below for all sufficiently large integers $m$.
\end{corollary}
\begin{proof}
For $t=2\log m>B$ put $y_j=u^{2j}$. Define
\begin{align*}
 B_N&=\sum_{i,j=0}^{11}m u^{i+j}
 \left(\frac1{\max(Ny_i,m^2y_j)}
     -\frac1{R\min(Ny_i,m^2y_j)}\right)_+ \quad(N\ge1),\\
 B_0&=\frac{(1+m)(1+1/m)(1-r)}6
           \bigg(\sum_{i=0}^{11}u^i\bigg)
           \bigg(\sum_{j=0}^{11}u^{-j}\bigg).
\end{align*}
For a prime power $N$, the intersection before integration has lower endpoint $\log\max(Ny_i,m^2y_j)$ and upper endpoint $\log(R\min(Ny_i,m^2y_j))$ when the former is smaller. Integrating the overlap in \eqref{eq:Q} gives $B_N$ when $N=p^a$.
The subtracted mean is $bB_0$. Choose a common positive integer
denominator $L$ for $B_0$ and the $B_N$ with $N<8m^2$. Since
$e^B<8$, the inequality $Q_*(2\log m)<0$ is equivalent to
\begin{equation}\label{eq:integer}
 200^{LB_0}\prod_{\substack{p>K,\ a\ge1,\ p^a<8m^2\\g_p^a=e}}
 p^{LB_{p^a}} < 221^{LB_0}.
\end{equation}
Equality is excluded by parity. Multiplying all heights by $39^{11}$
makes them integers and leaves the sign unchanged. Apply Theorem~\ref{th:fixed} with $s=2$.
\end{proof}

For $W$ the condition $C(T)=o(T)$ of \cite[Theorem~12.2]{L8} also has a sparse test. Fix $0<\varepsilon<1$, set $s=2$ and take $m=M+j\lfloor M^{1-\varepsilon/2}\rfloor\le N_M$ for integers $j\ge0$. It suffices that \eqref{eq:integer} hold at all these $O(M^{\varepsilon/2}\log^2 M)=O(M^\varepsilon)$ points for arbitrarily large integers $M$. Indeed, if $\alpha>0$, the positive run in Theorem~\ref{th:fixed} with $\varepsilon/2$ meets every sufficiently late grid. The converse follows from Corollary~\ref{cor:integer}. This gives no effective starting point.

\subsection{One triangle for the full correlation}\label{ss:whole}

I use the planimeter of \cite[\S5.4, Lemma~5.5 and (5.8), \LP{2612.02047v1}{25}--26]{S1}. Draw three points in order of increasing abscissa. Close the path by the chord from the third point to the first. The reading $G$ is half the sum of the determinants of successive vertices, including that last edge. The middle point lies above the chord exactly when $G<0$. I include Liu's subtraction in the three heights before taking the area.

Keep the starts of Section~\ref{ss:fixed} and multiply the two heights at positions $id,t+id$ by the same number $v_i\ge0$. Write $\mathbf v=(v_0,\ldots,v_{11})\ne0$ and $Q_{\mathbf v}(t)$ for \eqref{eq:Q} on this list. Define
\[
 w_k=\sum_{\substack{0\le i\le11\\0\le i+k\le11}}v_i v_{i+k},\qquad
 P_{\mathbf v}=\sum_{k=-11}^{11}w_k u^{-k}
  =\bigg(\sum_i v_i u^i\bigg)\bigg(\sum_j v_j u^{-j}\bigg).
\]
Thus $w_{-k}=w_k$ and the energy is $2w_0$. To obtain the heights I first sum the linear functions that start at the powers selected in Section~\ref{ss:marks}. For $Y>0$, $q=\sqrt r$ and $c_b=b(1-r)/6$ put
\begin{align}
 S(Y)&=\sum_{\substack{p>K,\ \ell\ge1\\g_p^\ell=e}}
             \log p\,(Y/p^\ell-1)_+,\nonumber\\
 \Phi_{\mathbf v}(Y)&=\sum_{k=-11}^{11}w_k u^{-k} S(Yu^{2k})
     -\frac{P_{\mathbf v}}6 (Y-1)\log Y
     +\frac{2c_b P_{\mathbf v}}{(1-q)^2}\sqrt Y .\label{eq:profile}
\end{align}
Every sum is finite. The last two terms are independent of the primes.

\begin{prop}[The prime-cylinder planimeter]\label{pr:whole}
For $t=\log X>B$ take the three vertices
\[
 (1,\Phi_{\mathbf v}(X/R)),\qquad (R,\Phi_{\mathbf v}(X)),\qquad
 (R^2,\Phi_{\mathbf v}(RX)).
\]
Then
\begin{equation}\label{eq:fullarea}
 2G=R(R-1)\sqrt X\,Q_{\mathbf v}(t).
\end{equation}
In particular the comparison with the chord gives the sign of the full correlation. Any affine function of the abscissa may be added to all three heights.
\end{prop}

\begin{proof}
Let $N=p^\ell$, $k=j-i$ and $y=Xu^{2k}/N$. As $B<\log K$ and $t>B$, only a translate from the first row into the second can contribute. Before multiplication by $\log p$, its integral is
\[
 \sqrt X\,v_i v_j u^{i+j}
 \left(\frac1{\max(Nu^{2i},Xu^{2j})}
             -\frac r{\min(Nu^{2i},Xu^{2j})}\right)_+
 =\frac{v_i v_j u^{-k}}{\sqrt X}T_r(y).
\]
This follows by distinguishing $y\le1$ and $y\ge1$. The second line of \eqref{eq:Q} subtracts $c_bP_{\mathbf v}(2+\sqrt X+1/\sqrt X)$.

For a function $F$ set $\Delta F=rF(RX)-(1+r)F(X)+F(X/R)$. Expansion of the determinant gives $2G=R(R-1)\Delta\Phi_{\mathbf v}$. The three evaluations needed in \eqref{eq:profile} are
\begin{align*}
 \Delta\big((Y/N-1)_+\big)&=T_r(X/N),\\
 \Delta\big((Y-1)\log Y\big)&=b(1-r)(X+1),\\
 \Delta\big(\sqrt Y\big)&=-(1-q)^2\sqrt X.
\end{align*}
For the first equality split at $X/N=r,1,R$. The next two follow by substitution. The terms in $\log X$ cancel since $\Delta$ kills affine functions. The two corrections therefore subtract $c_bP_{\mathbf v}(X+1+2\sqrt X)$, as required. An affine change of height is a shear and a translation, so the determinant stays the same.
\end{proof}

To determine the sign, subtract the affine function joining the outer two vertices. This is the determinant-one shear and translation of \cite[Lemma~5.5, (5.8)]{S1}. The new middle height is
\[
 d_{\mathbf v}=\Phi_{\mathbf v}(X)-
    \frac{R\Phi_{\mathbf v}(X/R)+\Phi_{\mathbf v}(RX)}{R+1},
 \qquad Q_{\mathbf v}(\log X)=-\frac{R+1}{R\sqrt X}\,d_{\mathbf v}.
\]
\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(405,84)
\small
\put(22,64){\line(1,0){160}}
\put(22,64){\circle*{3.6}}\put(182,64){\circle*{3.6}}
\qbezier(22,64)(60,44)(98,24)\qbezier(98,24)(140,44)(182,64)
\put(98,24){\circle*{4}}
\multiput(98,29)(0,4){8}{\line(0,1){2}}
\put(103,49){\makebox(0,0)[l]{$|d_{\mathbf v}|$}}
\put(22,75){\makebox(0,0){$1$}}\put(98,75){\makebox(0,0){$R$}}\put(182,75){\makebox(0,0){$R^2$}}
\put(102,6){\makebox(0,0){Below the chord, $Q_{\mathbf v}>0$}}
\put(225,24){\line(1,0){160}}
\put(225,24){\circle*{3.6}}\put(385,24){\circle*{3.6}}
\qbezier(225,24)(263,44)(301,64)\qbezier(301,64)(343,44)(385,24)
\put(301,64){\circle*{4}}
\multiput(301,28)(0,4){8}{\line(0,1){2}}
\put(306,38){\makebox(0,0)[l]{$|d_{\mathbf v}|$}}
\put(225,75){\makebox(0,0){$1$}}\put(301,75){\makebox(0,0){$R$}}\put(385,75){\makebox(0,0){$R^2$}}
\put(305,6){\makebox(0,0){Above the chord, $Q_{\mathbf v}<0$}}
\end{picture}
\end{center}
The vertices are traversed from left to right and the final edge closes the triangle. The two drawings show opposite signs at the same absolute area.

\begin{example}[The term at $37^2$]\label{ex:square}
Return to $37$ and take $K=23$, $X=37^2$. Its first power contributes nothing, since a transposition fixes no identity label under left multiplication. Its square has label $e$. At this scale $y=u^{2k}$, so $d>b$ removes every $k\ne0$ and $T_r(1)=1-r$. The contribution to $Q_{\mathbf v}$ is exactly
\[
 \frac{w_0(1-r)}{37}\log37 .
\]
In the first list $w_0=12$. On the graph this contribution comes from a change of slope at the middle point. Counting only split primes would lose it.
\end{example}

\subsection{The sign margin per unit of energy}\label{ss:heights}

For fixed energy the bound in \eqref{eq:fixedbound} favors large ratios $w_k/w_0$ at short separations. I vary the heights subject to the condition that the new weights preserve every growing term in \eqref{eq:fixedexp}.

\begin{prop}[The row beginning with $5,7,8$]\label{pr:heights}
Take
\[
 \mathbf v=(5,7,8,8,9,9,9,9,8,8,7,5).
\]
The equivalences, growth limits and signed runs of Theorem~\ref{th:fixed} hold with $Q_{\mathbf v}$ in place of $Q_*$ and energy $1456$ in place of $24$. If $\alpha=0$, then
\[
 \limsup_{t\to\infty}\frac{Q_{\mathbf v}(t)}{1456}
 <-0.00315 .
\]
\end{prop}
\begin{proof}
With $V(z)=\sum_{j=0}^{11}v_j z^j$, the transform is $D_b(z)V(e^{dz})V(e^{-dz})$. On the imaginary axis the last two factors multiply to an absolute square. To check the other zeros, pair the coefficients in reverse order to obtain
\[
 \sin(\theta/2)e^{-11i\theta/2}V(e^{i\theta})=
 5\sin(6\theta)+\sum_{j=1}^5(v_j-v_{j-1})\sin((6-j)\theta).
\]
At $\theta=(2l+1)\pi/12$ for $0\le l\le5$, the first term alternates between $5$ and $-5$ and the remaining sum has modulus at most $4$. There are five distinct roots on the open upper semicircle, their five conjugates and the root $-1$ by symmetry. These account for the degree. Hence no zero of either factor suppresses a growing term. The proof from \eqref{eq:fixedexp} applies unchanged to the new transform.

For the sign on the line, the coefficients $w_0,\ldots,w_{11}$ are
\[
 (728,697,642,575,504,424,344,266,192,129,70,25).
\]
Let $\ell_k$ denote the eleven integer lower bounds for $10^6 L(kd)$ above. In \eqref{eq:fixedbound} replace $12$ by $w_0$ and $12-k$ by $w_k$. Division by the energy $2w_0$ gives the assertion since
\[
 \frac{21}{442\cdot10^6}
 \left(\frac{\sum_{k=1}^{11}\ell_k w_k}{w_0}-2457240\right)>0.00315 .
\]
\end{proof}

The same weights give an integer test at $X=m^2$. In $B_N$ multiply each summand by $v_i v_j$ and in $B_0$ insert $v_i$ and $v_j$ into the two sums. The parity argument in \eqref{eq:integer} still applies.

\paragraph{Optimization over the interval heights.}
The \href{https://github.com/FNacc/High-ranks/blob/9454daf601e11a296b7fd805cba477d572e804b4/extra/grh_bound/kernel.py\#L75-L103}{High-ranks kernel calculation} suggested choosing the heights by a quadratic form. Let $M$ be the symmetric $12$ by $12$ matrix with diagonal zero and $M_{ij}=\ell_{|i-j|}$ elsewhere. For $\alpha=0$ the preceding bound guarantees a margin per unit energy of
\[
 G(\mathbf v)=\frac{21}{442\cdot10^6}
 \left(\frac{\mathbf v^{\mathsf T}M\mathbf v}
 {2\mathbf v^{\mathsf T}\mathbf v}-2457240\right).
\]
Put $y=M^{30}\mathbf 1$. Rounding $1000y_i/y_0$ gives a row $\mathbf v_*$ beginning with $1000,1314,1513,1650,1738,1782$ and ending with their reverse. The alternating-sign proof applies since $1782-1000<1000$. The three margins, rounded for comparison, are
\[
\begin{array}{c|ccc}
  &\text{equal heights}&\text{Proposition~\ref{pr:heights}}&\mathbf v_*\\ \hline
 G& 0.000207&0.00315&0.00330
\end{array}
\]
The first change multiplies the certified margin by approximately $15.3$. The second adds about $4.82\%$. To bound any further gain, integer multiplication gives $10My<50535166y$ coordinatewise. For an eigenvector $v$, choose $i$ maximizing $|v_i|/y_i$. Its eigenvalue has modulus at most $(My)_i/y_i$. Hence, with the same eleven rounded inputs,
\[
 0\le\sup_{\mathbf v\ne0}G(\mathbf v)-G(\mathbf v_*)
 <\frac{21}{442\cdot10^6}\left(\frac{50535166}{20}-2457240\right)
      -G(\mathbf v_*)<3\cdot10^{-9}.
\]
This compares the bounds obtained from \eqref{eq:fixedbound}. The actual upper limits may differ by other factors.

\subsection{The first difference of the split-prime sum}\label{sec:past}

For $X=e^t$, put $q=e^{-b/2}$ and $\theta_K(y)=\sum_{p\in\mathcal P,\ K<p\le y}\log p$. Partial summation gives
\begin{equation}\label{eq:primitive}
 G_{K,b}(t):=\sqrt X\{H_K(Xe^b)-H_K(X)-b/6\}
 =\sqrt X\int_X^{Xe^b}\frac{\theta_K(y)-y/6}{y^2}\,dy .
\end{equation}

\begin{lemma}\label{le:cap}
For every real $t$ and every $b>0$ one has
\begin{equation}\label{eq:cap}
 A_b(t)=G_{K,b}(t)-qG_{K,b}(t-b).
\end{equation}
For $N\ge1$ with $Xr^{N-1}\le K$, $r=e^{-b}$, one has
\begin{equation}\label{eq:finite}
 G_{K,b}(t)=\sum_{j=0}^{N-1}q^j A_b(t-jb)-b\sqrt X\,r^N/6 .
\end{equation}
\end{lemma}
\begin{proof}
Set $h_r(y)=(y-r)_+-(y-1)_+$. Then
$X(H_K(X/r)-H_K(X))=\sum_{p\in\mathcal P,\ p>K}\log p\,h_r(X/p)$.
The identity $T_r(y)=h_r(y)-h_r(ry)$ gives \eqref{eq:cap}. After $N$ substitutions the boundary term is $q^NG_{K,b}(t-Nb)$. Its two $H_K$ values vanish under the stated restriction. This gives the negative endpoint in \eqref{eq:finite}.
\end{proof}

\begin{example}
Let $K=23$, $r=15/16$ and $X=64$. The only split prime in $(K,X/r)$ is $59=Q_0(5,2)$. Indeed $Q_0(x,y)=(x+y/2)^2+23y^2/4$ forces $|y|\le3$. For odd $y$ the value is even, and for $|y|=2$ it is $23$ plus a square. The tent at 64 misses 59. The two preceding centers $60$ and $225/4$ give weights $11/236$ and $15/944$, adding to $1/16$. All earlier weights vanish. With $N=17$, \eqref{eq:finite} gives $G_{K,b}(\log64)=(\log59)/128-(4/3)\log(16/15)$.
\end{example}

\begin{proof}[Proof of Theorem~\ref{th:first}]
Under $\alpha=0$, \eqref{eq:exp} and Lemma~\ref{le:abs} imply
\[
 6\limsup_{t\to\infty} A_b(t)\le S_b-8(1-\sqrt r)^2 .
\]
For $b=\log4,\log8$ these bounds give the first two margins. If $\alpha>0$ the proof of Theorem~\ref{th:sign} applies with \eqref{eq:exp} in place of \eqref{eq:fam}.

For the third margin take $b=\log8$. On the line $A_b$ is bounded on the positive half-line. The weights in \eqref{eq:finite} are positive, with sum $(1-q^N)/(1-q)$. Taking $N=1+\lfloor t/b\rfloor$ shows $\limsup G_{K,b}\le(\limsup A_b)/(1-q)$, since bounded initial samples have vanishing weight. Subdivision gives
\[
 G_{K,2b}(t)=G_{K,b}(t)+qG_{K,b}(t+b).
\]
Now $(1+q)/(1-q)>2$ and $2b/6=\log2$.

For the converse apply \eqref{eq:finite} at any fixed width $b$ with $N=2+\lfloor t/b\rfloor$. Equation \eqref{eq:exp} gives
\begin{align}
 G_{K,b}(t)&=-\tfrac16\sum_\rho D^{(1)}_b(z_\rho)e^{z_\rho t}
                  -D^{(1)}_b(0)/3+o(1),\label{eq:G}\\
 D^{(1)}_b(z)&=\frac{D_b(z)}{1-qe^{-bz}}
           =\frac{1-e^{-b(1/2-z)}}{1/4-z^2}.\nonumber
\end{align}
The finite geometric sum leaves a boundary series at $t-Nb\in[-2b,0]$ multiplied by $q^N$. Before multiplication its absolute sum is bounded by quadratic decay at large height. The $o(1)$ remainder stays $o(1)$ by geometric domination. The multiplier in \eqref{eq:G} has no zero in the open centered strip. If $\alpha>0$, apply Lemma~\ref{le:blocks} at width $\log64$ to exclude the proposed weak inequality even along an unbounded sequence of whole blocks.
\end{proof}

\section{A signed area from split primes}\label{sec:triangle}

Put $X=e^t$ and $E(t)=\sqrt X(H_K(X)-t/6-a)$ for an arbitrary real $a$. The constant cancels in
\[
 G_{K,b}(t)=qE(t+b)-E(t),\qquad
 A_b(t)=q\{E(t+b)+E(t-b)\}-(1+r)E(t),\qquad q=\sqrt r=e^{-b/2}.
\]
These identities explain the choice of the three abscissae below.

\begin{corollary}\label{cor:triangle}
For $k=1,8,64$ let $Y=kX/8$ and $f(k)=Y(H_K(Y)-(\log Y)/6-a)$. The triangle with successive vertices $(k,f(k))$ in this order has negative signed area for all sufficiently large $X$ if and only if $\alpha=0$.
\end{corollary}
\begin{proof}
The determinant of its first two edges is
\begin{equation}
 7(f(64)-f(8))-56(f(8)-f(1))
 =56\sqrt X\, A_{\log8}(t),\label{eq:area}
\end{equation}
since $f(k)=\sqrt Y E(\log Y)$. The determinant is twice the signed area. The claim follows from Theorem~\ref{th:first}.
\end{proof}

Changing $a$ by $\Delta a$ acts on this triangle by the shear $(k,y)\mapsto(k,y-kX\Delta a/8)$. Its determinant is one. This is precisely the invariance of my closed polygon area in \cite[\S5.4, (5.8), \LP{2612.02047v1}{25}--26]{S1}. Equation~\eqref{eq:area} identifies the prime sum that this particular polygon measures.

To express this calculation by quaternion integration, let $\epsilon$ commute with the quaternions and satisfy $\epsilon^3=0$. For an edge $(x,y)$ form $1+\epsilon(x\mathbf j+y\mathbf k)$ and multiply the three factors along the oriented boundary. The order-one term vanishes by closure. If $v_1,v_2$ are the first two imaginary increments, the third is $-v_1-v_2$. The imaginary part at order two is therefore the imaginary part of $v_1v_2$. Its $\mathbf i$ coordinate is \eqref{eq:area} by $\mathbf j\mathbf k=\mathbf i$. In particular the choice of traversal matters. The identical multiplication for the three points of Proposition~\ref{pr:whole} gives \eqref{eq:fullarea} in the $\mathbf i$ coordinate. Thus the quaternion reading can retain every prime power, or just the first powers, according to the choice of heights.

\subsection{Decomposition into narrow intervals}

A single interval of width $\log8$ exceeds Liu's upper bound on the width. The following identity gives the same triangle from the narrow prime sums. For $h\ge1$ integral,
\begin{equation}\label{eq:wide}
 A_{hb}(t)=\sum_{0\le i,j<h}q^{i+j} A_b(t+(i-j)b)
   =\sum_{|k|<h}q^{|k|}\frac{1-r^{h-|k|}}{1-r} A_b(t+kb).
\end{equation}
Indeed subdivide the integral in \eqref{eq:primitive} to obtain
$G_{K,hb}(t)=\sum_{i=0}^{h-1}q^iG_{K,b}(t+ib)$. Substitute \eqref{eq:cap} at width $hb$ and telescope in $j$. The last sum collects $i-j=k$. The coefficients are positive and sum to $(1-q^h)^2/(1-q)^2$.

Taking $b=(\log2)/7$ and $h=21$ gives 41 distinct translates. If the triangle is centered at $t-21b$, the last narrow center is $t-b$, so all contributing primes are strictly below $e^t$. The 42 intervals in Theorem~\ref{th:sign} instead enter the original correlation with prime powers. The two constants in Proposition~\ref{pr:constants} distinguish these tests.

\subsection{Grama's recurrence and the endpoint of a finite sum}\label{ss:grama}

In \S2.3 of \emph{Parabolic Criticality, Nonlinear Enstrophy Phase Transitions, and the Unforced Navier--Stokes Embodiment of the Extended Riemann Hypothesis}, Grama \cite[Theorem~2.5(iii) and NS workbook, Problem~2.1]{G} gives both an exact expression for the error of a convergent and a geometric upper bound. I retain a sum in the denominator of that expression. This gives a bound valid up to the double root. The same error will be the coefficient of the endpoint difference in a finite sum of Liu's correlations.

Write $\lambda_-\le\lambda_+$ for the two nonnegative characteristic roots, with $\lambda_+>0$, and put $\tau=\lambda_-/\lambda_+$. In Grama's notation the coefficient of the middle term is $\lambda_-+\lambda_+$ and $\rho=\tau/(1+\tau)^2$. To distinguish the denominators from Liu's $Q$ I write
\[
 \mathsf D_0=1,\quad \mathsf D_1=\lambda_-+\lambda_+,\quad
 \mathsf D_{j+2}=(\lambda_-+\lambda_+)\mathsf D_{j+1}-\lambda_-\lambda_+\mathsf D_j .
\]
Set $\mathsf P_n=-\lambda_-\lambda_+\mathsf D_{n-1}$ for $n\ge1$ and $S_n(\tau)=\sum_{k=0}^n\tau^k$.

\begin{prop}[The error of Grama's convergent]\label{pr:grama}
For $n\ge1$ and $0\le\tau\le1$ one has
\begin{equation}\label{eq:grama}
 0\le\frac{\mathsf P_n}{\mathsf D_n}+\lambda_-
 =\frac{\lambda_-\tau^n}{S_n(\tau)}
 \le\frac{\lambda_-\tau^n}{1+n\tau^{(n+1)/2}}
 \le\frac{\lambda_-}{n+1}.
\end{equation}
The middle bound is strictly smaller than Grama's geometric bound $\lambda_-\tau^n$ for $0<\tau<1$. At $\tau=1$ the last two bounds give the exact error.
\end{prop}
\begin{proof}
The recurrence gives $\mathsf D_n=\lambda_+^n S_n(\tau)$ and $\mathsf D_n-\lambda_+\mathsf D_{n-1}=\lambda_-^n$. Substitution gives Grama's equality, also at the double root. The arithmetic mean of $\tau,\ldots,\tau^n$ is at least their geometric mean $\tau^{(n+1)/2}$. This is at least $\tau^n$, which gives the last inequality since $\tau^n\le1$.
\end{proof}

In the cylinder put $r=e^{-b}=q^2$. The three successive values of $E$ at distance $b$ in Section~\ref{sec:triangle} satisfy
\[
 E(t+b)=(q+q^{-1})E(t)-E(t-b)+A_b(t)/q .
\]
The two roots of the homogeneous equation are $q$ and $q^{-1}$. Here $\tau=r$ and $\rho=r/(1+r)^2$. For example, at $r=15/16$ we have $\rho=240/961$, below $1/4$ by $1/3844$. In the Navier--Stokes workbook Grama uses the two roots to solve the homogeneous recurrence and finite differences to sum over shells \cite[Problems~2.1 and 3.1]{G}. I now keep the term supplied by the primes.

Let $D$ be any real function on positive arguments. For $Y_j=Yr^j$ write
\[
 d_j=D(Y_j)-D(Y_{j+1}),\qquad
 L_j=\sqrt{Y_j}(d_{j-1}-r d_j)\quad (j\ge1).
\]
For $D(Y)=H_K(Y)-(\log Y)/6$, the reading $L_j$ equals $A_b(\log Y_j)$. For $D(Y)=\Phi_{\mathbf v}(Y)/Y$ and $b=\log R$, Proposition~\ref{pr:whole} gives $L_j=Q_{\mathbf v}(\log Y_j)$ whenever $\log Y_j>B$.

\begin{prop}[Reconstruction from earlier intervals]\label{pr:forced}
Write $S_k=S_k(r)$. For every $n\ge1$,
\begin{align}
 \sqrt{rY}\,d_0
 &=\sum_{j=1}^{n}\omega_{n,j} L_j+
   \varepsilon_n\sqrt Y\big(D(Y)-D(Y_{n+1})\big),\label{eq:forced}\\
 \omega_{n,j}&=q^{j-1}\frac{S_{n-j}}{S_n},\qquad
 \varepsilon_n=\frac{qr^n}{S_n}=\frac{\mathsf P_n}{\mathsf D_n}+q .\nonumber
\end{align}
All the weights are positive and
\[
 \sum_{j=1}^n\omega_{n,j}=\frac{1-q^n}{(1-q)(1+q^{n+1})}.
\]
\end{prop}
\begin{proof}
Divide the sum in \eqref{eq:forced} by $\sqrt{rY}$ and multiply by $S_n$. The result is
\[
 \sum_{j=1}^n r^{j-1}S_{n-j}(d_{j-1}-r d_j)
 =S_n d_0-r^n\sum_{j=0}^n d_j .
\]
Indeed $S_{n-1}=S_n-r^n$ and the coefficient of every $d_j$ for $1\le j\le n$ is $-r^n$. The last sum telescopes. Summing $q^{j-1}(1-r^{n-j+1})/(1-r^{n+1})$ gives the stated total.
\end{proof}

This identifies the error in \eqref{eq:grama} with an actual boundary coefficient. If the difference $D(Y)-D(Y_{n+1})$ is known to within $h$, the resulting error in \eqref{eq:forced} is at most
\[
 \frac{q r^n}{1+n r^{(n+1)/2}}\sqrt Y\,h .
\]
For the 24 intervals take $r=200/221$ and $n=11$. Since $11r^6>6$, the allowance is less than one seventh of that given by the geometric bound. This comparison concerns the propagation of a boundary error. Grama's exact expression already determines the coefficient.

There is also a geometric interpretation. Put $P(Y)=YD(Y)$ and join
\[
   (r^{n+1},P(Y_{n+1})),\qquad (r,P(Y_1)),\qquad (1,P(Y))
\]
in this order and close the triangle. By expansion of the determinant its signed double area is
\begin{equation}\label{eq:longtriangle}
    2G_n=\sqrt{rY}(1-r^{n+1})\sum_{j=1}^n\omega_{n,j}L_j .
\end{equation}
Moving the left vertex back $n$ steps and fixing the other vertices therefore gives a positive linear combination of the original correlations.

\subsection{The additive constant in the inverse formula}

Choose $a=a_K=\lim_{X\to\infty}(H_K(X)-(\log X)/6)$, which exists by integrating the error in \eqref{eq:pit}. Then
\[
 E(t)=-\sum_{j\ge0}q^jG_{K,b}(t+jb)
     =-\frac1{1-r}\sum_{k\in\Z}q^{|k|} A_b(t+kb).
\]
Telescope using $q^n E(t+nb)\to0$, insert \eqref{eq:finite} with its endpoint tending to zero, and sum the diagonals. Absolute convergence follows from the weighted error $O_t(e^{-c\sqrt j})$ at the right end and vanishing prime terms at the left. A different center leaves $\sqrt X(a_K-a)$ at the right boundary.

Equation \eqref{eq:G} now gives
\[
 E(t)=\frac43+\frac16\sum_\rho\frac{e^{z_\rho t}}{1/4-z_\rho^2}+o(1).
\]
Summing $n$ forward terms replaces $D_b^{(1)}(z)$ by $(1-e^{-nb(1/2-z)})/(1/4-z^2)$, bounded by $2/|1/4-z^2|$ at the zeros. Use absolute summability at fixed $t$ and geometric domination of the remainder. The prime squares thus contribute $4/3$ to $E$ and $-D_b(0)/3$ to $A_b$.

\clearpage
\part{Prime sums and the interval inequality}
\section{The growth rate and the fitted mean square}\label{sec:fit}

\subsection{Comparison with Liu's optimal constant}

Take $0<\beta\le1/10$ and $K\ge23$. For the rest of this section abbreviate $U=U_\beta$, $r=e^{-\beta}$, $c=c_\beta$ and $D=D_\beta$. Liu~\cite[Cor.~9.1(2), p.~30, and \LP{2612.02665v2}{41}]{L8} takes all lists $(\tau_i,t_i,n_i)$ with $\tau_i\in G$, $n_i\ge0$, $[t_i,t_i+\beta)\subset[0,T]$ and $|t_i-t_j|>\beta$ for distinct indices of the same label. Put $f_\tau=\sum_{\tau_i=\tau}n_i\ind_{[t_i,t_i+\beta)}$. If $s_p$ is the uniform probability on the conjugacy class of $g_p$, the general form of \eqref{eq:Q} is
\begin{align*}
 P(f)&=\sum_{p>K,\ j\ge1}\log p\sum_{g,\tau\in G}s_p(g)
    \int_\R f_\tau(u-j\log p)f_{g^j\tau}(u)e^{-u}\,du,\\
 I_a&=\sum_{\tau}\int_\R f_\tau(u)e^{-au}\,du,\qquad
 Q(f)=P(f)-I_1 I_0/6,\qquad
 C(T)=\sup_f\frac{Q(f)_+}{\sum_i n_i^2e^{-t_i}} .
\end{align*}
The denominator must be positive. For the two intervals of \cite[Thm.~12.1]{L8} the energy is two. Thus Liu writes $C_2(T)=\tfrac12\sup_{c\in G,\,\beta<x\le T-\beta}(E_c(x))_+$, with $E_c$ his signed numerator at relative label $c$. Here $E_e$ in his notation is $E_\beta$ of \eqref{eq:allpowers}. Theorem~12.2 gives the limsup for $C$, and Corollary~12.4 \cite[pp.~42--45]{L8} gives
\[
 \lim_{T\to\infty}\frac{\log(1+C_2(T))}{T}=\lim_{T\to\infty}\frac{\log(1+C(T))}{T}=\alpha .
\]
At $\alpha=0$ Theorem~12.2 distinguishes bounded $C(T)$ under Artin holomorphy from $C(T)\asymp T$ in the presence of a pole. For $W$, $C(T)=o(T)$, $C(T)=O(1)$ and $\alpha=0$ are equivalent. Indeed both nontrivial irreducible Artin factors are entire, by the quadratic Dirichlet character and the class character in \eqref{eq:Fc}.

Theorem~12.3 \cite[\LP{2612.02665v2}{43}]{L8} uses two scales, a fourth-power grid and an irrational weight on the identity class. It gives a limsup for that sum. I use only the split primes and allow the slope to depend on the block. For fixed $s>0$ put
\begin{equation}\label{eq:row}
 N_M=\lfloor M(\log M)^{4/s}\rfloor,\qquad
 \V_M=\min_{u\in\R}\sum_{m=M}^{N_M}
       \frac{(U(m^s)-u m^s)^2}{m^{s+1}} .
\end{equation}
The minimization only uses the prime readings in this block. In my earlier \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/462cc31bc5982aa4e82b736a7f5d07982bf65b10/verification/liu-cylinder/research/hankel/CylinderPair.md\#L12-L41}{two-interval calculation} I obtained the growth rate. Here I also compute how much error survives the best fit when the growth exponent is zero.

\begin{theorem}[The error after fitting a slope]\label{th:fit}
For every fixed $s>0$,
\begin{equation}\label{eq:rate}
 \lim_{M\to\infty}\frac{\log(1+\V_M)}{2s\log M}
       =\alpha=\lim_{T\to\infty}\frac{\log(1+C(T))}{T}.
\end{equation}
If $\alpha=0$, let $m_\gamma$ be the multiplicity of $1/2+i\gamma$ in $\zeta_W$. Then
\begin{equation}\label{eq:limit}
 \lim_{M\to\infty}\frac{\V_M}{\log\log M}
   =\frac4s\left(\frac{D(0)^2}{9}
       +\frac1{36}\sum_{\gamma\ne0}m_\gamma^2|D(i\gamma)|^2\right).
\end{equation}
The sum is over distinct signed ordinates. If $\alpha>0$, the quotient on the left of \eqref{eq:limit} tends to infinity.
\end{theorem}

\begin{proof}
Write $A_m=A_\beta(s\log m)$. My smaller-volume comparison \cite[Definition~5.1, \LP{2612.02047v1}{23}]{S1} applies to the two signs of this particular reading. Put
\[
 B_M=\min\bigg\{\sum_{m=M}^{N_M}\frac{(A_m)_+}m,\ 
                    \sum_{m=M}^{N_M}\frac{(-A_m)_+}m\bigg\}.
\]
The normalized residual for any slope $u$ is $A_m+(c-u)m^{s/2}$. If $u\le c$, each positive value stays at least as large. If $u>c$, each negative value stays at least as large in modulus. In either case Cauchy--Schwarz gives
\begin{equation}\label{eq:smallerfit}
 B_M^2\le \V_M\sum_{m=M}^{N_M}\frac1m .
\end{equation}
For $\alpha>0$ apply Lemma~\ref{le:blocks} to \eqref{eq:exp}. For $0<\eta<\alpha$ this gives
\[
 \frac{M^{2s\eta}}{\sum_{m=M}^{N_M}1/m}
 \ll_{\eta,s}\V_M\ll_s N_M^{2s\alpha}\sum_{m=M}^{N_M}1/m .
\]
The upper bound uses $u=c$. This proves the first limit and divergence of $\V_M/\log\log M$ without assuming that a rightmost zero exists.

Assume $\alpha=0$. By \eqref{eq:exp}, $A_\beta(t)=F_*(t)+o(1)$ with
\[
 F_*(t)=-D(0)/3-\tfrac16\sum_{\gamma\ne0}m_\gamma D(i\gamma)e^{i\gamma t}.
\]
This series converges absolutely and uniformly. Completing the square gives the exact saving
\[
 \sum_{m=M}^{N_M}\frac{A_\beta(s\log m)^2}{m}-\V_M
     =\frac{\big(\sum_{m=M}^{N_M}m^{s/2-1}A_\beta(s\log m)\big)^2}
                  {\sum_{m=M}^{N_M}m^{s-1}}=O_s(1)
\]
since the numerator is $O_s(N_M^s)$ and the denominator is $\asymp_s N_M^s$. For each fixed nonzero $\omega$, $\sum_{m=M}^{N_M}m^{-1+is\omega}=O_{s,\omega}(1)$ by integral comparison. The zero frequency has weight $(4/s)\log\log M+o(1)$. Average $|F_*|^2$ first for a finite truncation and then pass to its uniform limit. Only equal frequencies remain. This proves \eqref{eq:limit} and hence \eqref{eq:rate} when $\alpha=0$.
\end{proof}

In particular, without assuming the line condition one has
\[
 \liminf_{M\to\infty}\frac{\V_M}{\log\log M}\ge \frac{4D(0)^2}{9s}>0.
\]
The term on the right is the square of the omitted prime-square contribution multiplied by the length factor $4/s$. The freedom to refit the slope removes at most a bounded amount on the line.

\subsection{The quaternion coefficients of the fitted slope}

Equation~\eqref{eq:marks} selects the split primes from the mark at each prime. There is a second use of the quaternion construction after the primes have been summed. In \cite[\S4.2, Definition~4.2 and Lemma~4.3, \LP{2612.02047v1}{19}--20]{S1} I recovered two complex coordinates by ordered multiplication. Here each path closes, so its first coefficient vanishes. I use the second coefficient to perform the quadratic fit.

For the fit use the same algebra as in Section~\ref{sec:triangle}. For each index take the ordered factors $1+\epsilon u,1+\epsilon v,1-\epsilon u,1-\epsilon v$, where $u=x\mathbf i$ and $v=(\sqrt3\,y\mathbf j+|y|\mathbf k)/2$. Their product equals
\[
 1+\epsilon^2(x^2+y^2-x|y|\mathbf j+\sqrt3\,xy\mathbf k).
\]
Thus the second coefficients add. Use $x=m^{s/2}/\sqrt m$ and $y=U(m^s)/(m^{s/2}\sqrt m)$ in each rectangle. If $Q_2$ is the resulting second coefficient, $D_M=\sum x^2$ and $H_M=(Q_2)_{\mathbf k}/\sqrt3$, then
\[
 u_*=\frac{H_M}{D_M},\qquad \V_M=\Re Q_2-D_M-\frac{H_M^2}{D_M}.
\]
For the finite coordinate identities see also \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/462cc31bc5982aa4e82b736a7f5d07982bf65b10/verification/liu-cylinder/research/hankel/QuaternionFit.lean\#L24-L56}{the rectangle calculation}. In Section~\ref{sec:volume} I change the two side lengths and use the same product to separate the positive and negative contributions to a block.

\subsection{The fitted mean square from earlier prime sums}

The tent at $X=m^s$ uses primes as far as $X/r$. Formula \eqref{eq:finite} gives a variant that uses the known density $1/6$ and only primes below $X$. Put $q=\sqrt r$.

\begin{corollary}\label{cor:past}
For large integers $m$ put $t=s\log m$, $J_m=\lceil t/(2\beta)\rceil$ and, for $1\le j\le J_m$,
\[
 n_j=\lfloor m r^{j/s}\rfloor,\qquad
 \widetilde G_m=\sum_{j=1}^{J_m}q^{j-1}A_\beta(s\log n_j).
\]
Then $n_{J_m}\asymp_{s,\beta}\sqrt m$, $n_1<m$, and for either sign,
\begin{equation}\label{eq:prev}
 \lim_{M\to\infty}
 \frac{\log(1+\max_{M\le m\le N_M}(\pm\widetilde G_m)_+)}{s\log M}=\alpha .
\end{equation}
On the line $\widetilde G_m=G_{K,\beta}(s\log m-\beta)+o(1)=O(1)$.
\end{corollary}
\begin{proof}
First replace $\widetilde G_m$ in \eqref{eq:prev} by $G_{K,\beta}(s\log m-\beta)$. By \eqref{eq:G} the coefficients acquire the nonzero multiplier $e^{-\beta z_\rho}$. Lemma~\ref{le:blocks} gives a lower bound $M^{s\eta}/O_s(\log\log M)$ for the maximum of either sign whenever $0<\eta<\alpha$. The upper bound is $M^{s\alpha+o(1)}$. For $\alpha=0$ the series is uniformly bounded.

Now stop the recurrence for $G_{K,\beta}(t-\beta)$ after $J_m$ terms. Chebyshev gives $G_{K,\beta}(u)\ll\beta e^{u/2}$, so the remaining $q^{J_m}G_{K,\beta}(t-(J_m+1)\beta)$ is $O(\beta)$. It is $o(1)$ by $\theta_K(y)=y/6+o(y)$ from the ordinary prime ideal theorem. Rounding $m r^{j/s}$ down changes the log argument by $O_s((m r^{j/s})^{-1})$. The half moment used in Section~\ref{sec:two} bounds the total rounding error by
\[
 o(1)+O_{s,\beta}\!\left(\sum_{j=1}^{J_m}q^{j-1}(m r^{j/s})^{s\alpha-1/2}\right)
   =o(1)+O_{s,\beta}\big(m^{s\alpha-1/4}\big).
\]
Indeed $m r^{j/s}\gg_{s,\beta}\sqrt m$ throughout. For $\alpha>0$ choose $\eta$ with $s\eta>s\alpha-1/4$. For $\alpha=0$ the error tends to zero. This preserves both limits. Finally every prime used satisfies $p<n_j^s/r\le m^s$.
\end{proof}

\section{A scalar estimate for the simultaneous dilations}\label{sec:input}

For the Dedekind paper I start with Liu's Arithmetic Input~1.1 \cite[(2), \LP{2612.04369v1}{17}]{L2}. Liu chooses a single $v$ that must work for all $c\in G$. I show that, for $W$, one upper estimate for one scalar sum at each late square suffices to recover the simultaneous estimates. This reduction uses the absence of real zeros proved in Section~\ref{sec:two}.

Let $\delta\in(0,1)$ be the Dottie number, defined by $\cos\delta=\delta$. Put
\[
 F(y)=\begin{cases}
 3y-\frac43 y^2+\frac14 y^3,&0<y\le1,\\
 4-(\log y+25/12)/y,&y\ge1,
 \end{cases}\qquad
 Y_{a,v}(X)=\sum_p\frac{a(p)\log p}{p}
              \{F(vX/p)-F(X/p)\}.
\]
At an unramified prime put $a_c(p)=s_p(c)$, $a(p)=1-\delta\ind_{g_p=e}$, and at $23$ put all weights zero. Write $\mu=1-\delta/6$.

\subsection{The common choice of dilation}

In Liu's notation $K_X(p)=(4-F(X/p))/p$. His input for $W$ says that there exist integers $A,N\ge1$ such that, for every integer $B\ge A$, every sufficiently large integer $m$ and every completely split prime $q$ with $m^{2A-1}\le q\le m^{2B}$, there is one
$v\in[q(1-6/m),q(1-4/m)]$ for which
\begin{equation}\label{eq:input}
 \sum_{p\le(qm^2)^2}a_c(p)\log p\{K_{m^2}(p)-K_{vm^2}(p)\}
      \le \tfrac46\log q+O_B((\log m)^N/m)
\end{equation}
simultaneously for every $c\in G$. The threshold in $m$ may depend on $B$.

\begin{theorem}\label{th:liu}
For $W$ each of the following assertions is equivalent to $\alpha=0$.
\begin{enumerate}
\item For some fixed $\eta>0$, $N\ge0$ and all sufficiently large integers $m$, there exists $v_m\ge1+\eta$ with
\[
 Y_{a,v_m}(m^2)\le4\mu\log v_m+O((1+\log m)^N/m).
\]
The implied constant is independent of $m$. The sum may be stopped at $(v_m m^2)^2$.
\item Uniformly for every $X\ge1$, $v\ge1$ and $c\in S_3$,
\[
                  |Y_{a_c,v}(X)-(4/6)\log v|\ll X^{-1/2}.
\]
\item The simultaneous estimate \eqref{eq:input} holds with the quantifiers above.
\end{enumerate}
\end{theorem}

\subsection{Proof of Theorem \ref{th:liu}}

At a nontrivial zero $\rho$ of $\zeta_W$ put
\begin{equation}\label{eq:orders}
 d_\rho=\tfrac\delta6\ord_\rho\zeta_W-\ord_\rho\zeta,\qquad
 \LL(w)=-\frac{\zeta'}{\zeta}(w)+\frac{\delta}{6}\frac{\zeta_W'}{\zeta_W}(w).
\end{equation}
The residue $d_\rho$ of $\LL$ is nonzero. In fact $\delta$ is transcendental, since otherwise $e^{i\delta}$ would satisfy $x^2-2\delta x+1=0$, contrary to Lindemann's theorem. Thus even a zero common to both zeta functions contributes. This is the role of the Dottie number here. The two orders are integers, so any irrational weight in $(0,1)$ would also keep the residue nonzero.

\begin{proof}
For each irreducible character $\psi$ of $S_3$ use $L_\psi=\zeta,L(\cdot,\chi),D_3$ respectively. The series
$-\frac16\sum_\psi\overline{\psi(c)}L'_\psi/L_\psi$
has coefficient $a_c(p)\log p$ at $p\ne23$ by column orthogonality. Its residue at one is $1/6$. The factors are holomorphic in the strip and their zeros belong to $\zeta_W$.

For $g_v(y)=y(F(vy)-F(y))$ and $0<\Re w<2$, direct integration of the two branches gives
\[
 \int_0^\infty g_v(y)y^{-w}\frac{dy}{y}
  =(v^{w-1}-1)\frac{M(w-1)}{w-1},\qquad
 M(z)=\frac{24}{(1+z)^2(1-z)(2-z)(3-z)} .
\]
The value at one is $4\log v$. Invert against the preceding series with factor $X^{w-1}$. Shift from $3/2$ to $-1/4$ for fixed $v$. At the zeros and on the new line $|v^{w-1}-1|\le2$. The pole at zero costs $O(X^{-1}(1+\log X)^2)$ uniformly since $v^{-1}(\log v)^j$ is bounded for fixed $j$. Removing higher powers and the ramified prime costs $O(X^{-1/2})$ by Chebyshev on dyadic intervals, using $0\le g_v(y)\le4y$ for $y\le1$ and $g_v(y)\le\log y+25/12$ for $y\ge1$. Thus
\[
 \sup_{c,v}\big|Y_{a_c,v}(X)-(4/6)\log v\big|
 \ll X^{-1/2}+\sum_\rho X^{\Re\rho-1}(1+|\Im\rho|)^{-6}.
\]
This tends to zero by domination. Under the line condition it proves the second assertion.

Suppose assertion (2) holds. For every $v$ in the prescribed interval the sum on the left of \eqref{eq:input} is at most $Y_{a_c,v}(m^2)$ by positivity. Since $\log v\le\log q$, (3) follows with error $O(1/m)$ for every label at once.

Given (3), take $B=A$. Equation \eqref{eq:pit} supplies an eligible split prime for each sufficiently large $m$. Sum the simultaneous inequalities with weight $1-\delta$ at the identity and one at each other label. Changing $\log q$ to $\log v$ costs $O(1/m)$. Chebyshev and $F(y)\ll y$ near zero bound the omitted tail beyond $(vm^2)^2$ by $O(1/(vm^2))$. This proves (1). The step uses the same dilation for every label.

It remains to deduce $\alpha=0$ from (1). Put $Z(X)=\sum_p a(p)(\log p)F(X/p)/p$ and $R(X)=Z(X)-4\mu\log X$. The unconditional $o(1)$ just proved is uniform in $v\ge1$, so $R(X)$ has a finite limit $C_*$. Its derivative in $\log X$ is bounded by Chebyshev and the two branches. In the first assertion round $m\sqrt{v_m}$ to the nearest integer $m'$. The cost is $O(1/m)$ and $m'\ge(1+\eta')m$ for some $\eta'>0$ eventually. Iterating the upper estimate and summing the resulting geometrically decreasing majorants gives
\[
       (C_*-R(X))_+\ll X^{-1/2}(1+\log X)^N
\]
as a one-sided upper estimate, first at squares and then everywhere by the derivative bound.

For $w=1/2+z$ the Laplace transform on $t\ge0$ of $e^{t/2}(C_*-R(e^t))$ has, in $1/2<\Re w<1$, the same poles as
\[
       -\frac{M(w-1)}{w-1}\LL(w).
\]
Indeed the prime-only series differs from $\LL$ by an absolutely convergent higher-power series and the ramified factor there. Start with $1<\Re w<2$ and subtract the negative half-line, holomorphic for $\Re w<2$ because $Z(e^t)=O(e^t)$ at $-\infty$. At one, $M(0)=4$ cancels the double pole against the centering term. The limit of $R$ removes the simple pole by multiplying the transform by $w-1$ and approaching from the right.

There is no real pole for $z>0$ by Section~\ref{sec:two}. The positive part has a holomorphic transform for $\Re z>0$ by the upper bound. If the negative part had positive abscissa of convergence, its transform would be singular at that real point. Indeed a Taylor expansion from just to its right across the abscissa would imply convergence to its left by monotone convergence of the exponential series. This contradicts the meromorphic formula. Both transforms therefore converge for $\Re z>0$. The displayed multiplier has no zero in the strip, and $d_\rho\ne0$ by \eqref{eq:orders}. Thus $\alpha=0$.
\end{proof}

\subsection{The comparison with the subgroup sum}\label{sec:orders}

I return to \cite[\S1.7, \LP{2612.04369v1}{33}--34]{L2}. Three operations there bear on the last proof. The normalization of the order, the comparison of the two finite inequalities, and the choice of the dilation have different hypotheses.

\paragraph{The subgroup residue on page 33.}
Use Liu's notation $L/\Q$, $G=\operatorname{Gal}(L/\Q)$, $H=\operatorname{Gal}(L/K')$ and let $t=|H|>1$, $d=|G|$, $n=d/t$. For $S\subset G$ put
\[
 P_S(w)=\sum_p\sum_{g\in S}a_g(p)(p-1)p^{-1-w}\log p ,
\]
omitting ramified primes. The number of fixed cosets of a Frobenius element on $G/H$ is $n\sum_{g\in H}a_g(p)$. Indeed each fixed coset has $t$ representatives $x$ with $x^{-1}g_px\in H$. Counting these representatives by their conjugate gives the formula. It counts the degree-one primes of $K'$ over $p$. The extra $p^{-1}$ in the difference from $p^{-w}$ and all higher powers give holomorphic errors in $\Re w>1/2$. Thus $nP_H$ has the polar part of $-\zeta_{K'}'/\zeta_{K'}$ there. Applying this twice gives, at an interior point $\rho$ of that half-strip,
\begin{equation}\label{eq:subgroup}
 \operatorname*{Res}_{w=\rho}\frac{P_H(w)-P_{\{e\}}(w)}{t-1}
   =\frac1{t-1}\left(\frac{\ord_\rho\zeta_L}{d}
                      -\frac{\ord_\rho\zeta_{K'}}{n}\right).
\end{equation}
This verifies the sign. In \emph{Super Zeta}, (1.4) and (3.2) \cite[PDF \LP{2612.02047v1}{7} and \LP{2612.02047v1}{12}]{S1} give $A_{\rm ref}(u)=2\pi^{-2u}(2^{2u}-1)$. Its powers cancel in the relative quotient because $d=nt$ \cite[\S7.2, Lemma~7.1, (7.3)--(7.4), PDF \LP{2612.02047v1}{35}]{S1}. The substitution $w=2u$ preserves the order, since $2u-\rho=2(u-\rho/2)$.

For $L=W$, $K'=\Q$ denote the right side of \eqref{eq:subgroup} by $r_\rho$. The new coefficient in \eqref{eq:orders} is
\[
               d_\rho=5\delta r_\rho-(1-\delta)\ord_\rho\zeta .
\]
If the relative order vanishes at a shared zero, the second summand still detects it. The fixed point of cosine supplies an explicit irrational number. Any irrational number strictly between zero and one works in this calculation.

\paragraph{The subgroup inequality on pages 33--34.}
For dual vectors and functionals with $\lambda_b(v_a)=\ind_{a=b}$ set $E_{ab}=v_a\lambda_b$. Then $\operatorname{tr}(E_{ab}E_{dc})=\ind_{a=c}\ind_{b=d}$. Reversing the last two indices is necessary. In the comparison of \cite[\S7.4, (7.7)--(7.9), PDF \LP{2612.02047v1}{37}]{S1} with \cite[Input~32.1, (182), \LP{2612.04369v1}{197}]{L2}, zero extension of both length-$v$ indices to length $w-u$ preserves the contraction when $u+v\le w$. Put $A=1106$, $B=(2A+9)w$. Dividing the proposed fit by $2^{Aw}$ leaves error $2^{-2Aw}$ modulo one. The binary expansion of each integer coefficient of magnitude at most $2^B$ has at most $B+1$ places, including the place $B$. A bit in place $k$ has weight $2^{-(B-k)}$, and its sign can be put in one factor. Thus the number of terms is at most
\[
 (B+1)2^{\lfloor w/3\rfloor}\le2^{2w/5}
\]
eventually, since $\log_2(B+1)=o(w)$. This verifies the conversion conditional on the strict lower bound $2^{-2212w}$ of \cite[Thm.~91.2, \LP{2612.04369v1}{709}]{L2}. None of the prime estimates above uses that lower bound.

\paragraph{The quantifiers in the subgroup estimate on page 34.}
Under the analytic hypotheses of \cite[Definition~7.2 and Lemma~7.3, PDF \LP{2612.02047v1}{36}]{S1}, every sufficiently large power admits a scale and direction with excess for all permitted dilations. The arithmetic estimate \cite[\S7.5, Theorem~7.7, PDF \LP{2612.02047v1}{41}]{S1} supplies arbitrarily large powers at which every scale and direction admits a defeating dilation. Choose one such power beyond the first threshold and apply the estimate to the asserted scale and direction. This is the contradiction in \cite[\S7.6, Lemma~7.8 and Proposition~7.10, PDF \LP{2612.02047v1}{41}--\LP{2612.02047v1}{42}]{S1}. The dilation may depend on the direction. In passing from \eqref{eq:input} to Theorem~\ref{th:liu}(1), every term must use the same $v$.

For the particular inequality \eqref{eq:input} there is also a direct way to make separate choices common. In fact one may prescribe
\[
                         v=q(1-6/m).
\]
The cutoff and the right side are independent of $v$, and each coefficient is nonnegative. On $(0,1]$, $F'(y)=3-8y/3+3y^2/4>0$, and on $[1,\infty)$ it is $(\log y+13/12)/y^2>0$. Hence moving each successful $v$ to the left endpoint can only decrease its sum. Take the largest of the finitely many implied constants. This argument depends on the fixed cutoff and the $\log q$ on the right. It does not transfer to an arbitrary translated set of primes as in the earlier comparison. In Liu's iteration, Proposition~115.2 and Lemma~116.1 \cite[pp.~1224, 1226]{L2} precede addition over the subgroup and its complement in (1199) and the comparison with the rational remainder in (1200) \cite[pp.~1227--1228]{L2}. Prescribing the endpoint leaves the hypotheses for those steps intact.

\section{Prime squares in a sum over composite integers}\label{sec:composite}

I subtract from $\LL$ a Dirichlet series with the same coefficient at each prime. Differentiating the series for the quadratic forms multiplies the coefficient at $p^2$ by $-2\log p$. By comparison the von Mangoldt function contributes $\log p$. The resulting weight on the squares is forced.

With $\delta$ as in Section~\ref{sec:input}, define
\[
 b(n)=1-\delta r_0(n)/4,\qquad
 w(n)=\begin{cases}1/2,& n=p^2\text{ for a prime }p,\\1,&\text{otherwise}.\end{cases}
\]
For this test fix $u_0=\log(16/15)$, $R_0=e^{8u_0}<2$ and the multiset $E=(-1,-1,0,1,2,3)$. With convolution on $\R$, set
\begin{align*}
 b_a(v)&=e^{a(u_0-v)}\ind_{[0,u_0]}(v),\qquad
 B=24\mathop{*}_{a\in E}b_a,\qquad J(v)=B(v-2u_0)-2B(v-u_0)+B(v),\\
 H_J(w)&=\int_\R e^{(w-1)v}J(v)\,dv,\qquad
 \Gamma_J=H_J(1/2)>0,\qquad
 \Phi(v)=\Gamma_J^{-1}\int_v^\infty e^{-u/2}J(u)\,du .
\end{align*}
Then $\Phi=1$ through $v=0$ and $\Phi=0$ from $8u_0$ onwards. Form the single finite sum
\begin{equation}\label{eq:target}
 \Cs(X)=-\!\!\sum_{\substack{n<R_0X\\ n\ {\rm composite}}}
 w(n)b(n)\frac{\log n}{\sqrt n}\Phi(\log(n/X)).
\end{equation}
Every prime factor is at most $n/2<X$. The transition above $X$ matters. Its negative part is necessary because $\int e^{v/2}\Phi(v)\,dv=0$.

\begin{theorem}\label{th:composite}
For $W$ the following four conditions are equivalent.
\[
 C(T)=o(T),\quad \V_M\le M^{o(1)}\ \text{along some }M\to\infty,\quad
 \sup_{N\in\Z_{\ge1}}\Cs(N)<\infty,\quad \sup_{X\ge1}|\Cs(X)|<\infty .
\]
\end{theorem}
\begin{proof}
For $z=w-1$ direct integration gives
\begin{align}
 H_J(w)&=24(e^{u_0z}-1)^2
       \prod_{a\in E}\frac{e^{u_0z}-e^{u_0a}}{z-a},\nonumber\\
 \M(w)&=\int_{\R}e^{(w-1/2)v}\Phi(v)\,dv
      =\frac{H_J(w)}{(w-1/2)\Gamma_J}\qquad(\Re w>1/2).\label{eq:M}
\end{align}
Each apparent singularity at $z=a$ is removable. The double zero at one cancels a differentiated volume term. The product for $H_J$ has no zero in $1/2\le\Re w<1$. The continuation of $\M$ has residue one at $1/2$ and decays as $O(|\Im w|^{-7})$ at large height in any fixed vertical strip.

Let $\Lambda$ be the rational von Mangoldt function. Put
\[
 \lambda=\Lambda-\tfrac{\delta}{6}\Lambda_W,\qquad D_{\rm ar}=\zeta-\tfrac{\delta}{6}(D_A+2D_3).
\]
The series $\LL$ and $D_{\rm ar}$ have coefficients $\lambda(n)$ and $b(n)$. Also $0\le\lambda\le\Lambda$ by the local degrees. For every prime,
\begin{equation}\label{eq:square}
 b(p)\log p=\lambda(p),\qquad
 b(p^2)\log p=\lambda(p^2)-\tfrac{\delta}{2}\chi(p)\log p .
\end{equation}
Indeed the unramified inverse Euler polynomials of $D_A,D_3$ are $1-hZ+\chi(p)Z^2$ with $h=1+\chi(p)$ and the standard trace, respectively. The second coefficient of the reciprocal is $h^2-\chi(p)$, whereas the trace of the square is $h^2-2\chi(p)$. Equation \eqref{eq:Fc} gives \eqref{eq:square}. At $23$ both local series are $(1-Z)^{-1}$. The same correction can be read from the cylinder. For $p\ne23$, \eqref{eq:marks} gives
\[
 \frac{\lambda(p^2)}{\log p}
  =1-\delta\left(1-\frac{a_p(a_p+2)}3\right).
\]
In particular the contribution at $37^2$ is present even though $a_{37}=0$.

Write $\Phi_n=\Phi(\log(n/X))$ and $P_*(X)=\sum_n\lambda(n)\Phi_n/\sqrt n$. Subtract the all-integer sum $A_*(X)=\sum_n b(n)(\log n)\Phi_n/\sqrt n$. The primes cancel exactly and \eqref{eq:square} gives
\begin{equation}\label{eq:subtract}
 \Cs(X)=P_*(X)-A_*(X)
     -\tfrac{\delta}{2}\sum_p\frac{\chi(p)\log p}{p}\Phi_{p^2}
     -\sum_{p,\,j\ge3}\frac{\lambda(p^j)}{p^{j/2}}\Phi_{p^j}.
\end{equation}
Indeed $\log(p^2)=2\log p$, so the half weight leaves $-b(p^2)\log p$ before the factor $\Phi_{p^2}/p$.

Subtracting the rational estimate in \eqref{eq:pit} from that for $F_0$ shows that $\sum_p\chi(p)\log p/p$ converges. The moving transition in \eqref{eq:subtract} costs $O(e^{-c_2\sqrt{\log X}})$ relative to this limit by bounded variation. The last sum converges absolutely, with tail $O(X^{-1/12})$ by summing $\log p/p^{5j/12}$.

For $A_*$ shift the integral of $-D_{\rm ar}'(w)\M(w)X^{w-1/2}$ from $3/2$ to $-1/4$. The double zero at one leaves only the residue $-D_{\rm ar}'(1/2)$. The fixed degree-one and degree-two functional equations, convexity and Cauchy's estimate give $D_{\rm ar}'(w)\ll(1+|\Im w|)^2$ at large height in the strip. The error is $O(X^{-3/4})$. For $P_*$ make the same shift with $\LL(w)$ in place of $-D_{\rm ar}'(w)$. Section~\ref{sec:two} excludes a central zero. The pole at zero contributes $O(X^{-1/2})$. Thus, with distinct nontrivial zeros of $\zeta_W$,
\begin{align}
 \Cs(e^t)&=c_W+\sum_\rho d_\rho\M(\rho)e^{z_\rho t}
                          +O(e^{-c_3\sqrt t}),\qquad t\ge1,\label{eq:Cseries}\\
 c_W&=\LL(1/2)+D_{\rm ar}'(1/2)-\tfrac\delta2\sum_p\frac{\chi(p)\log p}{p}
                 -\sum_{p,j\ge3}\frac{\lambda(p^j)}{p^{j/2}}.\nonumber
\end{align}
Here $d_\rho$ is given by \eqref{eq:orders}. If $\alpha=0$ the series is uniformly bounded. Otherwise apply Lemma~\ref{le:blocks} with $s=1$. The coefficients are nonzero by \eqref{eq:M} and \eqref{eq:orders}, and the seventh-order decay gives the required summability. In fact, by Corollary~\ref{cor:signruns}, for every $0<\eta<\alpha$ and $0<\varepsilon<1$, the block contains at least $\lceil M^{1-\varepsilon}\rceil$ consecutive values above $M^\eta$ and a separate run below $-M^\eta$. This excludes a uniform upper bound even on the integers. Theorem~\ref{th:fit} and Liu's Theorem~12.2 give the remaining equivalences.
\end{proof}

\begin{corollary}[Uniqueness of the half weight]\label{cor:half}
Replace $1/2$ by $\tau$ at prime squares and denote the result by $\Cs_\tau$. Then
\[
 \Cs_\tau(X)-\Cs(X)=
   -(\tau-1/2)(1-2\delta/3)\log X+O(1).
\]
\end{corollary}
\begin{proof}
For $p\ne23$ one has $\lambda(p^2)/\log p=1-\delta\ind_{g_p^2=e}$, and the split and transposition densities used in \eqref{eq:exp} have fixed-field prime ideal errors as above. Apply partial summation up to $\sqrt X$ in \eqref{eq:square}. The transition up to $\sqrt{R_0X}$ costs $O(1)$. A weight above $1/2$ therefore gives negative drift even on the line. Only $1/2$ removes it.
\end{proof}

\subsection{The quantifier in the uniform estimate}

\begin{theorem}[Consecutive values close to the constant term]\label{th:runs}
For some $a>0$, every sufficiently large $[X,X(\log X)^4]$ contains at least
$\lfloor\sqrt X\exp(a\sqrt{\log X})\rfloor$ consecutive integers $N$ satisfying
\[
                         |\Cs(N)-c_W|\ll\exp(-a\sqrt{\log X}).
\]
\end{theorem}
\begin{proof}
Set $L=\log X$, $t_*=L+2\log L$. Average \eqref{eq:Cseries} over $[L,L+4\log L]$ with weight $\calK(t_*-t)$ normalized to integral one. Over the whole real line each zero term integrates to zero. The discarded tails of the series cost
\[
 \ll e^{t_*/2}\int_{|v|>2\log L} e^{|v|/2}\calK(v)\,dv
 \ll e^{t_*/2-(2\pi/\sqrt{23})L}
\]
by \eqref{eq:tail}. Thus continuity and positivity give a point $\xi$ of the original interval where $\Cs(\xi)=c_W+O(e^{-c_4\sqrt L})$.

Differentiate $P_*(x)$ in $x$ and apply the fixed-field prime ideal estimate to $\lambda$ on $x<n<R_0x$. The volume term vanishes because $\int e^{v/2}\Phi'(v)\,dv=-\int J/\Gamma_J=0$. The remaining derivative is $O(x^{-1/2}e^{-c_5\sqrt{\log x}})$ by partial summation. All the corrections in \eqref{eq:subtract} differ from their limits by $O(e^{-c_6\sqrt{\log x}})$. On one side of $\xi$ there is room for a segment of length $2\sqrt X\exp(a\sqrt L)$ with $0<2a<\min(c_4,c_5,c_6)$. The bounds hold throughout it, giving the stated count.
\end{proof}

The averaging kernel annihilates every growing term. Thus for $\alpha>0$ the same block contains a run near $c_W$ and separate runs of large positive and large negative values by Corollary~\ref{cor:signruns}. The near-constant run alone gives no control of the maximum.

\section{Signed volumes and interpolation of Liu's correlations}\label{sec:volume}

Theorem~\ref{th:runs} supplies consecutive integers on which the sum is close to $c_W$. It gives no upper bound outside those runs. I divide a block into consecutive groups and take one integer from each group. As in \cite[Definition~5.1, \LP{2612.02047v1}{23}]{S1}, I add the positive and negative parts of Liu's correlations over the selected integers and take the smaller total.

\subsection{Quaternion formulas for the positive and negative parts}

Given real readings $F_m$ at finitely many indices, let $\mu_m>0$ be their weights. Set
\[
 P=\sum_m\mu_m(F_m)_+,\qquad N=\sum_m\mu_m(-F_m)_+ .
\]
The weighted sum $\sum_m\mu_mF_m=P-N$ can vanish even when both $P$ and $N$ are large. To recover them separately, form the quaternion product of Section~\ref{sec:fit} for each rectangle with $x=\sqrt{\mu_m}$ and $y=xF_m$. Multiply these products over $m$. If $J$ and $K'$ are the $\mathbf j$ and $\mathbf k$ coordinates of the second coefficient, the rectangle formula gives
\begin{equation}\label{eq:paintvol}
 -J=P+N,\qquad K'/\sqrt3=P-N,\qquad
 \min(P,N)=\frac{-J-|K'|/\sqrt3}{2}.
\end{equation}
For example, with weights one and readings $3,-2,-1$ the signed sum vanishes. The product gives $J=-6$, $K'=0$ and recovers the volume $3$ on each side. With weights $1/m$ and readings $A_m$ it gives the quantity $B_M$ in \eqref{eq:smallerfit}.

\subsection{Uniformity in the sample points and interval heights}

Fix $s>0$, $0<\lambda<1$. Partition the integers in $[M,N_M]$ into consecutive groups of length $\lfloor M^{1-\lambda}\rfloor$, with a possibly shorter final group. Mark any one integer in each group and denote the resulting set by $\mathcal G$. It has $O_s(M^\lambda(\log M)^{4/s})$ elements.

Use the heights of Proposition~\ref{pr:whole}. Since division by the energy removes a common factor, take
\[
 \mathcal H=\{\mathbf v:v_i=v_{11-i},\quad
              1=v_0\le v_1\le\cdots\le v_5\le 9/5\}.
\]
This includes the original row and the row of Proposition~\ref{pr:heights} divided by five. In particular all these rows have strictly positive heights. For one row put
\[
 F_{\mathbf v}(t)=\frac{Q_{\mathbf v}(t)}{2w_0},\qquad
 B(\mathcal G,\mathbf v)=
 \min_{\sigma\in\{-1,1\}}\frac{1}{|\mathcal G|}
        \sum_{m\in\mathcal G}(\sigma F_{\mathbf v}(s\log m))_+ .
\]
In taking the minimum I allow the sample points, the heights and the sign to depend on all the values in the block. The heights and the sign must be the same at every marked integer in that block.

\begin{theorem}[The smaller of the two signed means]\label{th:smaller}
For every fixed $s$ and $\lambda$ as above one has
\begin{equation}\label{eq:smaller}
 \lim_{M\to\infty}\frac{\log(1+\min_{\mathcal G}\min_{\mathbf v\in\mathcal H}
       B(\mathcal G,\mathbf v))}{s\log M}=\alpha ,
\end{equation}
where the minimum ranges over the marked sets and the allowed rows. In fact the limit is the same for any choices of the sets and the rows.
\end{theorem}

\begin{proof}
The minimum exists by compactness and continuity. I first check that a change in the heights cannot make the coefficient used in the proof of Lemma~\ref{le:blocks} arbitrarily small. Put $V_{\mathbf v}(Z)=\sum v_j Z^j$. In the sine identity of Proposition~\ref{pr:heights} the leading coefficient is now one. The remaining coefficients have sum at most $4/5$. The same alternation proves that all eleven roots lie on the unit circle. At each fixed $z_*$ with $\Re z_*>0$, the reverse triangle inequality, applied to the eleven linear factors of the monic polynomial, gives
\[
 |V_{\mathbf v}(e^{dz_*})V_{\mathbf v}(e^{-dz_*})|
 \ \ge\ \big[(e^{d\Re z_*}-1)(1-e^{-d\Re z_*})\big]^{11}>0.
\]
The energies are bounded above and below uniformly. On $|\Re z|\le1/2$ the products in this display are also uniformly bounded above when $z_*$ is replaced by $z$.

The expansion \eqref{eq:fixedexp} holds with the new transform. Its error is uniform because the kernel is a sum of the same 23 translates with bounded coefficients. In particular $|F_{\mathbf v}(s\log m)|\ll_s N_M^{s\alpha}$ throughout the block. This proves the upper bound and settles $\alpha=0$.

Suppose $\alpha>0$. Corollary~\ref{cor:signruns} explains why one mark per group works. Any run of length at least $\lceil M^{1-\nu}\rceil$ with $0<\nu<\lambda$ contains entire groups and therefore their marks. For a quantitative bound I compare the whole group directly with its mark.

Use $B_+,I,t_*$ from Lemma~\ref{le:blocks} for the normalized reading $F_{\mathbf v}$. For $0<\eta<\alpha$ fix a growing exponent $z_*$ with $\xi=\Re z_*>\eta$ so close to $\alpha$ that
\[
 s(\alpha-\xi)<\min(c_1,\lambda/2).
\]
The isolating kernel in that proof depends only on $z_*$ and the field. By the product bound above, for each sign $\sigma$ the integral of $(\sigma B_+)_+$ against $\mathcal K(t_*-t)\,dt$ on $I$ is $\gg_{*,s} e^{\xi t_*}$, uniformly in the row. The omitted tails cost $O(e^{\alpha t_*}M^{-c_1})$ as before.

Join the log cells $[s\log m,s\log(m+1)]$ in each group and intersect the resulting interval with $I$. Its length is at most $sM^{-\lambda}$, and it contains the marked point $s\log m'$ of that group. By the half moment in Lemma~\ref{le:blocks}, throughout this interval
\[
 |B_+(t)-B_+(s\log m')|
      \ll_s e^{\alpha t_*}(\log M)^{2\alpha} M^{-\lambda/2}.
\]
The positive part is $1$-Lipschitz. Replacing the integrand by $(\sigma F_{\mathbf v}(s\log m'))_+$ costs $o(e^{\xi t_*})$ in total, since the displayed error and the bounded remainder are integrated against a kernel of fixed mass. Each group has kernel mass at most $s\|\mathcal K\|_\infty M^{-\lambda}$. Hence, for both signs,
\[
 \sum_{m\in\mathcal G}(\sigma F_{\mathbf v}(s\log m))_+
     \gg_{*,s} M^\lambda e^{\xi t_*},\qquad
 B(\mathcal G,\mathbf v)\gg_{*,s}
      \frac{M^{s\xi}(\log M)^{2\xi}}{(\log M)^{4/s}}.
\]
In particular $B(\mathcal G,\mathbf v)>M^{s\eta}$ for every sufficiently large $M$, with a threshold independent of the row and the marking. Letting $\eta$ tend to $\alpha$ proves \eqref{eq:smaller}.
\end{proof}

\begin{corollary}[The chord inequalities on marked samples]\label{cor:target}
Fix $s>0$ and $0<\lambda<1$. For $W$ the following statements are equivalent.
\begin{enumerate}
\item $C(T)=o(T)$ in Theorem~12.2 of \cite{L8}.
\item For every $\varepsilon>0$ there are arbitrarily large integers $M$ for which one can choose a marking and an allowed row with $B(\mathcal G,\mathbf v)\le M^\varepsilon$.
\item For arbitrarily large $M$ one can choose a marking and an allowed row such that all marked middle points in Proposition~\ref{pr:whole} lie on the same side of their respective chords, allowing equality.
\end{enumerate}
\end{corollary}

\begin{proof}
By Section~\ref{sec:fit}, (1) is equivalent to $\alpha=0$. In this case the original row has negative correlation eventually by Theorem~\ref{th:fixed}. This gives (3), which makes one volume zero and gives (2). If $\alpha>0$, \eqref{eq:smaller} rules out (2) by taking $0<\varepsilon<s\alpha$.
\end{proof}

For $s=2$ I can evaluate (2) by the finite sums of Corollary~\ref{cor:integer}, inserting the chosen height factors before summing over the two rows. For rational heights the individual signs admit the integer comparison there by clearing denominators. For arbitrary real heights the comparison is over the reals. By \eqref{eq:paintvol} the required inequality is $-J\le |K'|/\sqrt3+2M^\varepsilon$ with $\mu_m=1/|\mathcal G|$. The formulas give both sides directly from the primes. Proving this inequality on arbitrarily late blocks, without assuming the conclusion about zeros, is the remaining arithmetic question.

\subsection{Interpolation between consecutive fourth powers}\label{ss:chord}

Fix the interval heights. Given the two correlations at $m^4$ and $(m+1)^4$, I estimate the correlation at each point between them by linear interpolation after multiplication by the square root of the argument. The error tends to zero without any hypothesis on the zeros of $\zeta_W$.

For $0\le\theta\le1$ write
\[
 [f]_{X,H}(\theta)=(1-\theta)f(X)+\theta f(X+H)-f(X+\theta H).
\]
For the original sum $S$ in \eqref{eq:profile}, the only primes or prime powers that matter are those inside the short interval. A term starting below $X$ is affine throughout it. A term starting above $X+H$ vanishes throughout it.

\begin{prop}[Local curvature of the prime sum]\label{pr:chord}
Fix $0<\varepsilon<2/5$. Uniformly in $\theta$, for $X^{3/5+\varepsilon}\le H=o(X)$,
\begin{equation}\label{eq:chord}
 [S]_{X,H}(\theta)=\frac{H^2}{12X}\theta(1-\theta)+o(H^2/X).
\end{equation}
Put $L(X)=(\log X/\log\log X)^{1/3}$. For $X^{3/4}\le H\le X^{4/5}$ the error is $O((H^2/X)e^{-cL(X)})$ for some $c>0$. Both estimates hold after any fixed common rescaling of $X,H$, with the main term rescaled accordingly.
\end{prop}

\begin{proof}
Let $d\Psi_e$ assign mass $\log p$ to $n=p^\ell$ with $p>K$ and $g_p^\ell=e$. In the first range I use the short-interval result of Cossaboom \cite[Corollary~10.1, (57), p.~34]{CC}. Its application here is unconditional because $S_3=C_3\rtimes C_2$ with inversion action. The identity class has density $1/6$. Multiplying prime counts by $\log X$ changes the weighted estimate by $o(H)$, since $\log p=\log X+O(1)$ on the interval. Higher powers contribute $O(\sqrt X\log^2 X)=o(H)$. Thus
\begin{equation}\label{eq:localmass}
 \sup_{0\le y\le H}\big|\Psi_e(X+y)-\Psi_e(X)-y/6\big|=o(H).
\end{equation}
Indeed use the result with $\varepsilon/2$ for $y\ge X^{3/5+\varepsilon/2}$ and monotonicity below that length. This also absorbs fixed changes of scale.

For the second range I obtain an error term by counting fixed embeddings for each of the three marks. Let $F=\Q(\sqrt{-23})$ and let $E$ be the field generated by one root of the cubic. The numbers of fixed embeddings for $\Q,F,E$ at the three classes are, respectively,
\[
 \begin{array}{c|ccc}
 &e&(12)&(123)\\ \hline
 \Q&1&1&1\\ F&2&0&2\\ E&3&1&0
 \end{array}
\]
The row for $E$ at $p$ is $1-a_p$. The same table at $g_p^\ell$ gives the coefficient of $\log p$ in $\Lambda_D(p^\ell)$ for $D=\Q,F,E$, by the cycle lengths of Frobenius on the embeddings. Consequently, with $p\le K$ omitted in every term,
\begin{equation}\label{eq:localfields}
 6\,d\Psi_e=2\,d\Psi_E+d\Psi_F-2\,d\Psi_{\Q},
 \qquad \Psi_D(x)=\sum_{n\le x}\Lambda_D(n).
\end{equation}

Apply Balog and Ono \cite[(1.4), (3.2)--(3.4), Lemmas~3.2--3.3]{BO} to the trivial extension $D/D$ in each case. The density coefficients are at most $3$. For clarity, take $T=X^{7/24}$ and $T\le y\le H$. The truncation error is $O(X^{17/24}\log^2 X)$. For zeros with real part below $1/2$ the relative error is $O(X^{-1/2}T\log T)$. For the others the relative error is bounded by a power of $\log X$ times
\[
  \max_{1/2\le\sigma\le 1-b_0(\log X)^{-2/3}(\log\log X)^{-1/3}}
                  (T^{3+1/8}/X)^{1-\sigma}
       \ll e^{-c_0 L(X)}
\]
for fixed $b_0,c_0>0$. Here $T^{3+1/8}/X=X^{-17/192}$. The finitely many low zeros stay a fixed distance from $1$ in these three fields. Omitting finitely many rational primes costs $O_K(\log X)$. For $y<T$ use monotonicity at $T$, retaining the additive truncation error $O(X^{17/24}\log^2 X)=o(He^{-c_0L(X)})$. Inserting the three main terms into \eqref{eq:localfields} gives \eqref{eq:localmass} with error $O(He^{-cL(X)})$, decreasing $c$ if necessary.

Finally put $k_\theta(v)=\min(\theta,v)-\theta v$ on $[0,1]$. The exact contribution of the change of slope at $n$ gives
\[
 [S]_{X,H}(\theta)=
 H\int_{(X,X+H]} k_\theta\left(\frac{y-X}{H}\right)\frac{d\Psi_e(y)}{y}.
\]
The kernel vanishes at both ends, has uniformly bounded variation and has integral $\theta(1-\theta)/2$. Partial summation with \eqref{eq:localmass} and $1/y=1/X+O(H/X^2)$ proves both estimates.
\end{proof}

\begin{corollary}[Interpolation of the signed reading]\label{cor:chord}
For $\mathbf v\in\mathcal H$ put $Z_{\mathbf v}(X)=\sqrt X\,F_{\mathbf v}(\log X)$. In the first range of Proposition~\ref{pr:chord},
\[
 [\Phi_{\mathbf v}]_{X,H}(\theta)=o(H^2/X),\qquad
 [Z_{\mathbf v}]_{X,H}(\theta)=o(H^2/X)
\]
uniformly in the allowed rows and in $\theta$. In particular, using the same row at consecutive fourth powers $X=m^4$, $X+H=(m+1)^4$, the values
\[
 \frac{(1-\theta)Z_{\mathbf v}(X)+\theta Z_{\mathbf v}(X+H)}
      {\sqrt{X+\theta H}}
\]
recover $F_{\mathbf v}(\log(X+\theta H))$ with uniform error $o(1)$. The same holds for every $X^{3/4}\le H\le X^{3/4}e^{aL(X)}$ with a sufficiently small fixed $a>0$.
\end{corollary}

\begin{proof}
In the sum in \eqref{eq:profile}, the main term of \eqref{eq:chord} is multiplied by $\sum w_k u^k=P_{\mathbf v}$. The second derivative of $(Y-1)\log Y$ is $1/Y+1/Y^2$. Its contribution cancels exactly the leading term. The remaining errors from the smooth terms are $O(H^3/X^2+H^2/X^{3/2})$ by Taylor's formula. The coefficients are bounded uniformly in $\mathbf v$. By \eqref{eq:fullarea}, $2w_0 Z_{\mathbf v}$ is the three-term difference of $\Phi_{\mathbf v}$ at the fixed dilations $r,1,R$, so the estimate holds for both functions. In the second range the error after division by $\sqrt{X+\theta H}$ is $O(H^2 X^{-3/2}e^{-cL(X)})$. Taking $2a<c$ completes the proof.
\end{proof}

At the midpoint the uncentered sum lies below its chord by $(1+o(1))H^2/(48X)$. It is the subtraction in my planimeter that removes this bend. The conclusion concerns the error in passing between two known readings. The arithmetic size of those readings remains to be controlled.

\subsection{Two ordinates below Liu's cutoff}\label{ss:below}

To apply Proposition~\ref{pr:forced} at Liu's cutoff $\log X$, I shift both ordinates until the first earlier list ends at $\log X$. The prime powers in the two sums are then strictly below $X$.

Keep $u,b,r,q,B=22\log u+b$ of Sections~\ref{ss:fixed} and \ref{ss:whole}. Take the same width $b$ in Liu's $C$. For $\mathbf v\in\mathcal H$ put
\begin{align}
 \sigma_0&=u^{-22},\quad Y=\sigma_0 X,\quad Y_j=r^jY,\quad
 D(Y)=\Phi_{\mathbf v}(Y)/Y,\nonumber\\
 V(Y)&=\frac{\sqrt{rY}}{2w_0}\big(D(Y)-D(rY)\big),\qquad
 \widehat F_{\mathbf v}(\log X)=(1-q)V(Y).\label{eq:twoheight}
\end{align}
The sign is the sign of $r\Phi_{\mathbf v}(Y)-\Phi_{\mathbf v}(rY)$. In \eqref{eq:profile} the largest argument of $S$ is $Yu^{22}=X$, and the summand at equality is zero.

\begin{theorem}[Comparison at the same cutoff]\label{th:below}
For sufficiently large $X$ let $n_X$ be the largest integer $j$ with $\log Y_j>B$. Then
\begin{equation}\label{eq:below}
 \big(\widehat F_{\mathbf v}(\log X)\big)_+
       \le (1-q^{n_X})C(\log X).
\end{equation}
The limit in \eqref{eq:smaller} remains $\alpha$ on replacing $F_{\mathbf v}$ by $\widehat F_{\mathbf v}$. It also remains $\alpha$ for the signed area
\begin{equation}\label{eq:movingvertex}
 F^{[n]}_{\mathbf v}(\log X)=
 \frac{(1-q)\,2G_n}{2w_0\sqrt{rY}(1-r^{n+1})}
\end{equation}
of \eqref{eq:longtriangle} with $P=\Phi_{\mathbf v}$. Here one may choose any one integer $1\le n\le n_{M^s}$ for the entire block, along with the row and the marks.
\end{theorem}

\begin{proof}
The first list starts its second row at $\log Y-b=\log X-B$ and ends at $\log X$. Each of the next lists ends earlier, and $\log Y_j>B$ keeps the two rows apart. Thus
$F_{\mathbf v}(\log Y_j)\le C(\log X)$ for $1\le j\le n_X$.
By \eqref{eq:longtriangle}, $F^{[n]}_{\mathbf v}$ is their sum through $n$ with weights $(1-q)\omega_{n,j}$. Their total is $(1-q^n)/(1+q^{n+1})$. In particular the positive part of this area reading is bounded by this fraction of $C(\log X)$.

For these two ordinates the endpoint term has a definite sign. The formula for $L_j$ preceding Proposition~\ref{pr:forced} gives
$F_{\mathbf v}(\log Y_j)=V(Y_{j-1})-qV(Y_j)$. With $n=n_X$ this gives
\begin{equation}\label{eq:lastterm}
 \widehat F_{\mathbf v}(\log X)
 =(1-q)\sum_{j=1}^{n}q^{j-1}F_{\mathbf v}(\log Y_j)
    +(1-q)q^n V(Y_n).
\end{equation}
Here $e^B<Y_n\le e^{B+b}$. For $rY_n\le z\le Y_n$ we have
\[
 z>u^{22}>1,\qquad
 zu^{22}\le e^{2B}=(41/39)^{44}(221/200)^2<12<23\le K.
\]
Consequently every prime sum in $D(z)$ vanishes, and
\[
 D(z)=P_{\mathbf v}\left(-\frac{(1-1/z)\log z}{6}
                     +\frac{2c_b}{(1-q)^2\sqrt z}\right).
\]
Both terms decrease strictly. Hence $V(Y_n)<0$, which proves \eqref{eq:below} without an error term.

I next check the coefficients of the growing terms in \eqref{eq:fixedexp}. For an exponential $e^{zt}$ with $\Re z>0$ the factors in \eqref{eq:lastterm} and \eqref{eq:movingvertex}, respectively, are
\begin{equation}\label{eq:twofactors}
 (1-q)e^{-Bz}\frac{1}{1-qe^{-bz}},\qquad
 (1-q)e^{-Bz}\sum_{j=1}^n\omega_{n,j}e^{-(j-1)bz}.
\end{equation}
In the first formula I have extended the geometric sum to infinity. Since $Y_{n_X+1}\le e^B$, the tail after multiplication by $e^{zt}$ costs $O(q^{n_X})$ uniformly for $0<\Re z\le1/2$. The terminal term has the same bound. Both factors have modulus at most one. The bounded part of the expansion stays bounded, uniformly in the row and in the permitted $n$.

For fixed $z$ with $\Re z>0$ the first factor is nonzero. For the second put $w=e^{-bz}$. The coefficients $\omega_{n,j}$ decrease in $j$ and $\omega_{n,1}\ge1/2$. Multiplying the polynomial by $1-w$ and summing the absolute values of the successive differences gives
\[
 \left|\sum_{j=1}^n\omega_{n,j}w^{j-1}\right|
 \ge\omega_{n,1}\frac{1-|w|}{1+|w|}.
\]
This lower bound is independent of the depth. Thus the half moment used in Theorem~\ref{th:smaller} stays bounded and the selected growing coefficient stays bounded away from zero. The same proof, with these factors inserted, proves both limits.
\end{proof}

For the original equal row multipliers, $\alpha=0$ gives an eventual strictly negative upper bound for $F_{\mathbf v}$ by Theorem~\ref{th:fixed}. In \eqref{eq:lastterm} the terms for $\log Y_j$ in any fixed bounded interval have total weight $O(X^{-1/2})$. The same estimate holds in \eqref{eq:movingvertex} since $\omega_{n,j}\le q^{j-1}$, and the first weight is at least $(1-q)/2$. Both new readings are therefore eventually negative on the line. In particular, in part (3) of Corollary~\ref{cor:target} one may ask instead that
\[
             r\Phi_{\mathbf v}(Y)\le\Phi_{\mathbf v}(rY),
             \qquad Y=u^{-22}m^s,
\]
at every mark of arbitrarily late blocks. If $\alpha>0$, the smaller volume for these same two ordinates excludes such a choice. The sign of the last term in \eqref{eq:lastterm} is unconditional. The sign of the sum on arbitrarily late blocks is the arithmetic question.

\subsection{Thorner's progression estimate in the quadratic subfield}\label{ss:thorner}

The previous calculation used the identity label. To estimate the change of the two ordinates over a short interval I also use a three-cycle. The distinction between the two labels is exactly the mark of \cite[\S5.1, (5.1)--(5.2)]{S1} evaluated at each power of Frobenius.

Fix a modulus $\ell$ prime to $23$ and a reduced residue $a$ modulo $\ell$. On $I=(t,t+y]$ give $m=p^j\in I$, $p>K$, $m\equiv a\bmod\ell$ mass $\log p$. Write $E,Z,P$ for the masses for which $g_p^j$ is respectively the identity, a three-cycle or a transposition. In this subsection set
\[
 C_{\rm ev}=E+Z,\qquad U=Z-2E .
\]
Thus $U$ assigns the weights $-2,0,1$ in the order identity, transposition, three-cycle. I use the same letters for the measures, their values on intervals and their cumulative sums from $0$. In $I/2^j$ I impose the congruence on the integer in that interval. I keep the same residue $a$ at every step.

For $x^{1-\delta}\le h\le x$ write
\[
 {\cal M}(f)=\sum_{\substack{\ell\le x^\vartheta\\(\ell,23)=1}}\ 
 \max_{(a,\ell)=1}\ \sup_{\substack{x/2\le t\le x\\0\le y\le h}}
             |f_{\ell,a}(t,y)| .
\]
The functions below depend on the progression even when I suppress its indices. Thorner \cite[Theorem~1.1, pp.~2--3]{Th} gives the range $\delta+3\vartheta<2/(5[D:\Q])$, where $D$ is the fixed field of a largest abelian subgroup meeting the prescribed class. In $S_3$ these degrees are $3$ for transpositions and $2$ for the identity. The direct ranges are therefore $2/15$ and $1/5$, respectively.

\begin{prop}[Transpositions and the signed mark]\label{pr:thorner}
Let $\delta,\vartheta\ge0$ and $\delta+3\vartheta<2/5$. For each $A>0$,
\begin{equation}\label{eq:projmod}
 {\cal M}(2P(I)-y/\varphi(\ell))+
 {\cal M}(2C_{\rm ev}(I)-y/\varphi(\ell))
       \ll_A h/(\log x)^A.
\end{equation}
Put $W_U(v)=U(v)-U(v/2)$ and $N=\lceil(A+2)\log_2\log x\rceil$. The same bound holds for
\begin{align}
 &{\cal M}\big(6E(I)+2T_N(I)-y/\varphi(\ell)\big),\label{eq:marked}\\
 &T_N(I)=\sum_{j=0}^{N-1}
 \bigg(W_U\bigg(\frac{t+y}{2^j}\bigg)-W_U\bigg(\frac{t}{2^j}\bigg)\bigg).\nonumber
\end{align}
\end{prop}
\begin{proof}
The sign of $g_p^j$ is the image of this power in $\operatorname{Gal}(\Q(\sqrt{-23})/\Q)$. In $S_3$ the odd elements form precisely the transposition class. The even ones give $C_{\rm ev}$. Thus Thorner's two sums in the quadratic field are exactly the two sums required, with $[D:\Q]=1$. This includes powers of inert primes with even exponent. The excluded modulus factor is the same, and discarding $p\le K$ costs $O_K(\log x)$ per modulus. This proves \eqref{eq:projmod}.

For the second assertion sum the differences before taking absolute values. The exact identities are
\[
 T_N(I)=U(I)-U(I/2^N),\qquad
 6E(I)+2T_N(I)=2C_{\rm ev}(I)-2U(I/2^N).
\]
Counting the integers in a progression gives
\[
 {\cal M}(U(I/2^N))\ll\log(2x)
        \sum_{\ell\le x^\vartheta}\left(\frac{h}{2^N\ell}+1\right)
 \ll_A h/(\log x)^A ,
\]
since $1-\delta>\vartheta$. This proves \eqref{eq:marked}.
\end{proof}

At modulus one the first comparison shortens the interval for transpositions from $x^{13/15+\varepsilon}$ in the direct application to $x^{3/5+\varepsilon}$. Cossaboom \cite[Corollary~10.1, (57)]{CC} already gives $x^{3/5+\varepsilon}$ for all three classes and $x^{17/30+\varepsilon}$ in the quadratic field. The point of the projection here is to retain Thorner's sum over moduli and his maxima over starting points, lengths and residues. For the identity alone the term $2T_N$ in \eqref{eq:marked} still has to be estimated.

\subsection{The identity and a three-cycle in Liu's list}\label{ss:twoerrors}

Keep the first row labelled $e$. In the second row put either $e$ throughout or $c=(123)$ throughout. Since $B<\log K$, a prime power can contribute only from the first row to the second. Liu's factor $\sum_{g^j=c}s_p(g)$ is $1/2$ when $g_p^j$ is a three-cycle and zero otherwise. Indeed the two inverse three-cycles have the same mass and their $j$th powers are then distinct. Consequently the two measures to insert in \eqref{eq:profile} are
\[
 d\nu_e=dE,\qquad d\nu_c=\tfrac12\,dZ.
\]
The energy and the centering term are unchanged. Denote the two normalized correlations by $F_e,F_c$ and the corresponding readings in \eqref{eq:twoheight} by $\widehat F_e,\widehat F_c$. The row $\mathbf v$ is common to the two labels.

The following observation is a finite-list consequence of Liu's lift count in \cite[\S4, (6) and the calculation following it, \LP{2612.02665v2}{15}--16]{L8}. The same count appears in \cite[\S7.1, (5), \LP{2612.02752v1}{13}--14]{L7}. Liu obtains $sP(f)$ after counting $s$ lifts of each label. I apply the same count to the energy and then take the supremum in his Theorem~12.2. Only the definition of the correlation is needed here.

\begin{prop}[One list for the even classes]\label{pr:labels}
Let $L/\Q$ be finite Galois with group $G_0$, let $H_0$ be a normal subgroup and take the same $K,b,T$ for $L$ and its fixed field $L^{H_0}$, with $K$ at least every ramified prime of $L$. A list constant on the fibres repeats the same intervals and heights for each label over a given quotient label. Then
\begin{equation}\label{eq:lift}
 C_{L^{H_0}}(T)=\sup_{\text{lists constant on the fibres in }G_0}
       \frac{Q_L(f)_+}{\sum_i n_i^2 e^{-t_i}}\le C_L(T).
\end{equation}
For $W$, $F_e+2F_c$ is exactly the normalized identity reading for $\Q(\sqrt{-23})$. For all sufficiently large $X$, at modulus one,
\begin{align}
 \big(\widehat F_e(\log X)+2\widehat F_c(\log X)\big)_+
      &\le(1-q^{n_X})C(\log X),\label{eq:evenlist}\\
 \big(\widehat F_c(\log X)\big)_+
      &\le\tfrac34(1-q^{n_X})C(\log X).\nonumber
\end{align}
\end{prop}
\begin{proof}
Write $h=|H_0|$. For each interval in the quotient repeat its start and width at each of the $h$ lifts of its label, dividing its height by $h$. At each $p>K$ the uniform measure on the conjugacy class projects to the uniform class measure, by conjugation invariance. Projection commutes with taking powers. For each initial lift and fixed $g^j$ the second lift is forced. Thus the prime sum is multiplied by $h/h^2=1/h$. The integrals $I_0,I_1$ stay fixed, and the group order is multiplied by $h$. Consequently the centered numerator and the energy are both divided by $h$. Conversely a list repeated identically on each fibre descends by adding those equal heights. The separation condition is preserved in both directions. This proves \eqref{eq:lift}.

Take $H_0=A_3$. Liu requires strict separation for intervals with the same label \cite[Corollary~9.1(2), \LP{2612.02665v2}{30}]{L8}. Split each height of each row into three equal heights at the same position with labels $e,c,c^{-1}$. This gives an admissible list. The nine ordered pairs of labels give three identity ratios and six three-cycle ratios. Both integrals in the centering term are unchanged. Thus the numerator is $(Q_e+2Q_c)/3$, while the energy falls from $2w_0$ to $2w_0/3$. The normalized reading is $F_e+2F_c$, as asserted. This is the same even-class measure $dC_{\rm ev}$ used in \eqref{eq:projmod}.

For the second assertion keep the first row unchanged and divide the second equally between $c,c^{-1}$. The numerator stays $Q_c$ and the energy becomes $3w_0/2$. Apply both comparisons to the earlier lists in \eqref{eq:lastterm}. For each label the terminal prime sums vanish and the remaining term is strictly negative, as in Theorem~\ref{th:below}. This proves the bounds.
\end{proof}

For a progression replace $S(Y)$ in \eqref{eq:profile} by
$\int (Y/v-1)_+\,d\nu_i(v)$ and divide both terms independent of the primes by $\varphi(\ell)$. Denote the resulting function by $\Phi_i$, suppressing $\ell,a,\mathbf v$. The functions whose interpolation errors I compare are
\begin{equation}\label{eq:twolabel}
 Z_i(X)=\frac{(1-q)q}{2w_0\sqrt{\sigma_0}}
  \left(\Phi_i(\sigma_0 X)-r^{-1}\Phi_i(r\sigma_0 X)\right)
 \quad (i=e,c).
\end{equation}
At modulus one $Z_i(X)=\sqrt X\,\widehat F_i(\log X)$. For other moduli these are auxiliary arithmetic sums. Write $J_i=[Z_i]_{X,H}(\theta)$ for the difference from the chord as in Section~\ref{ss:chord}.

\begin{theorem}[The two interpolation errors]\label{th:twoerrors}
Let $\delta,\vartheta\ge0$, $\delta+3\vartheta<2/5$ and $X^{1-\delta}\le H\le X$. For every fixed $A>0$,
\begin{equation}\label{eq:twoerrors}
 \sum_{\substack{\ell\le X^\vartheta\\(\ell,23)=1}}
 \max_{(a,\ell)=1}\ \sup_{\mathbf v\in\mathcal H,\,0\le\theta\le1}
       |J_e+2J_c|\ll_A\frac{H^2}{X(\log X)^A}.
\end{equation}
The same row and the same point of the chord are used for both labels.
\end{theorem}

\begin{proof}
For a measure $d\nu$ and a fixed dilation $\lambda>0$, the chord formula of Proposition~\ref{pr:chord} is
\[
 \mathcal L_{\lambda}(d\nu)=\lambda H
      \int_{\lambda X}^{\lambda(X+H)}
      k_\theta\left(\frac{v-\lambda X}{\lambda H}\right)\frac{d\nu(v)}v .
\]
Let $\mathcal P(d\nu)$ be the linear combination of these integrals in \eqref{eq:twolabel}, namely
\[
 \mathcal P(d\nu)=\frac{(1-q)q}{2w_0\sqrt{\sigma_0}}
 \sum_{k=-11}^{11}w_k u^{-k}
 \left(\mathcal L_{\sigma_0u^{2k}}(d\nu)
                -r^{-1}\mathcal L_{r\sigma_0u^{2k}}(d\nu)\right).
\]
Every coefficient is bounded uniformly in the row. The function against which we integrate in $\mathcal L_\lambda$ vanishes at both ends and has total variation $O(H/X)$. Partial summation and \eqref{eq:projmod} therefore give \eqref{eq:twoerrors} with
$\mathcal P(dC_{\rm ev}-dv/(2\varphi(\ell)))$ in place of $J_e+2J_c$. There are just $46$ fixed dilations. Increasing $\delta,\vartheta$ slightly within the strict range absorbs their constant factors.

To see the cancellation of the main term, observe that $\mathcal L_\lambda(dv)$ is exactly the chord difference of $v\log v$ on $[\lambda X,\lambda(X+H)]$, since the second derivative is $1/v$. It is $\lambda$ times the difference on $[X,X+H]$. In \eqref{eq:profile} the coefficient of this difference is $\sum w_k u^k=P_{\mathbf v}$. Thus the density $1/(6\varphi(\ell))$ for either label cancels the $Y\log Y$ term exactly. The remaining $\log Y$ and $\sqrt Y$ terms cost
$O(H^2/(X^{3/2}\varphi(\ell)))$ by their second derivatives. Their sum over moduli is admissible since $\sum_{\ell\le X}1/\varphi(\ell)\ll\log(2X)$. Finally $d\nu_e+2d\nu_c=dC_{\rm ev}$, which proves \eqref{eq:twoerrors}.
\end{proof}

One can also identify the signed sum which each error retains. Take $x=X$ in the choice of $N$ in Proposition~\ref{pr:thorner}, and write $dT_N$ for the measure with the increments in \eqref{eq:marked}. Then
\begin{equation}\label{eq:errormark}
 J_e=-\tfrac13\mathcal P(dT_N)+R_e,\qquad
 J_c=\tfrac16\mathcal P(dT_N)+R_c .
\end{equation}
The left side of \eqref{eq:twoerrors} with $|R_e|+|R_c|$ in the supremum satisfies the same bound. Indeed $3E=C_{\rm ev}-U$ and $3Z=2C_{\rm ev}+U$. Replacing $U$ by $T_N$ costs only the last interval in the proof of \eqref{eq:marked} at each dilation. This calculation explains the factor $2$ for the two labels.

For $X=m^4$, $H=(m+1)^4-m^4$, take $\delta=1/4$ and any $0\le\vartheta<1/20$. Divide $J_e+2J_c$ by $\sqrt{X+\theta H}$ inside the supremum in \eqref{eq:twoerrors}. The sum is then $O_A((\log X)^{-A})$. In particular, at modulus one we can interpolate the very combination in \eqref{eq:evenlist} from consecutive fourth powers. To estimate the errors separately by this method, one still needs a bound for the signed sum in \eqref{eq:errormark}. Neither interpolation supplies the values at the endpoints.

\paragraph{Progressions as labelled intervals.}
For $\ell>1$ the two measures in \eqref{eq:twolabel} also have a direct interpretation in Liu's notation, in a larger field. Take $W_\ell=W\Q(\zeta_\ell)$ with $\zeta_\ell$ a primitive $\ell$th root of unity. For $(\ell,23)=1$ the intersection is $\Q$. Indeed the only possible nontrivial abelian subextension of $W$ is $\Q(\sqrt{-23})$, ramified at $23$. Hence the group is $S_3\times(\Z/\ell\Z)^\times$. Append the residue $1$ to every first-row label and $a$ to every second-row label. At $p^j$ the added coordinate is $p^j\bmod\ell$, and the mean is divided by $\varphi(\ell)$.

With the cutoff $K_\ell=\max(K,\ell)$ the bounds in \eqref{eq:evenlist} therefore hold with the constant for $W_\ell,K_\ell$. Restoring the original cutoff in the sums changes each $Z_i$ by $O(\ell\log X)$ for $\ell\le X$. Indeed
\[
 0\le(z-1)_+-r^{-1}(rz-1)_+\le r^{-1}-1\qquad(z\ge0),
\]
and each prime contributes $O(\log X)$ over all its powers. The correction after division by $\sqrt X$ is $O(\ell\log X/\sqrt X)$. The constants for these larger fields need not be uniform in $\ell$. Theorem~\ref{th:twoerrors} obtains uniformity in the chord calculation directly from \eqref{eq:projmod}.

\subsection{Area swept out by the two interpolation errors}\label{ss:errorarea}

On the horizontal axis I put the interpolation error for the identity. On the vertical axis I put the error for the three-cycle. As $\theta$ runs from $0$ to $1$ the point $p(\theta)=(J_e(\theta),J_c(\theta))$ starts and ends at the origin. Equation~\eqref{eq:twoerrors} bounds its displacement across the line $J_e+2J_c=0$. It is possible for a curve to wind many times in a thin strip. I therefore estimate the area with absolute values taken before adding the triangles.

For any partition $a_0=t_0<t_1<\cdots<t_l=a_1$ of any subinterval of $[0,1]$, put $p_j=p(t_j)-p(t_0)$. Define
\[
 \mathcal A(p)=\sup_{0\le a_0<a_1\le1}\ 
       \sup_{\{t_j\}}\frac{\sum_{j=0}^{l-1}|\det(p_j,p_{j+1})|}
                                      {(a_1-a_0)^2}.
\]
The numerator adds the unsigned double areas with common vertex $p(t_0)$. The interval length in the denominator is a fraction of the original chord. The outer prime interval of length $H$ is fixed.

\begin{corollary}[Uniform area bound]\label{cor:errorarea}
Under the hypotheses of Theorem~\ref{th:twoerrors}, for every $A>0$,
\begin{equation}\label{eq:errorarea}
 \sum_{\substack{\ell\le X^\vartheta\\(\ell,23)=1}}\ell
 \max_{(a,\ell)=1}\ \sup_{\mathbf v\in\mathcal H}\mathcal A(p)
 \ll_A\frac{H^4}{X^2(\log X)^A}.
\end{equation}
At modulus one, uniformly for $X^{17/30+\varepsilon}\le H\le X$ and fixed $\varepsilon>0$, one has $\sup_{\mathbf v\in\mathcal H}\mathcal A(p)=o(H^4/X^2)$.
\end{corollary}
\begin{proof}
Write $P_0=J_e+2J_c$ and $W_0=H^2/X$. The bound in \eqref{eq:twoerrors} holds with $\operatorname{Lip}(P_0)$ in place of $\sup_\theta|P_0|$. Indeed the derivative of $k_\theta(v)$ in $\theta$ is $\ind_{v>\theta}-v$ away from its corner. As a function of $v$ it has variation at most two. Partial summation thus uses the same maximum over prefixes as before. The exact main terms cancel as functions of $\theta$. The derivative of the chord difference for a smooth function $f$ is bounded by $H^2\sup|f''|$. These derivative estimates give the Lipschitz bounds since the functions are continuous and piecewise smooth.

For the other coordinate, counting integers in each progression gives
\[
 \ell\operatorname{Lip}(J_c)
 \ll \ell\frac{H}X(H/\ell+1)\log X
         +\frac{\ell}{\varphi(\ell)}W_0
 \ll W_0\log X.
\]
Here $\ell\le H$ and $\ell/\varphi(\ell)\ll\log(2\ell)$. In each determinant replace the first coordinate by $P_0$. The determinant is unchanged. Subtract the first vector from the second and apply the two Lipschitz bounds. Summing $(t_j-t_0)(t_{j+1}-t_j)$ gives at most $(a_1-a_0)^2/2$. Hence
\[
       \mathcal A(p)\le\operatorname{Lip}(P_0)\operatorname{Lip}(J_c).
\]
Use the preceding summed estimate with $A+1$ to obtain \eqref{eq:errorarea}.

At modulus one Cossaboom's Corollary~10.1 for $\Q(\sqrt{-23})$ gives a uniform $o(H)$ error for even mass on all prefixes in the stated range, by the argument of \eqref{eq:localmass}. Thus $\operatorname{Lip}(P_0)=o(W_0)$. The same estimate gives total even mass $O(H)$ at each dilation. Since $0\le d\nu_c\le dC_{\rm ev}/2$, it gives $\operatorname{Lip}(J_c)=O(W_0)$. This proves the last assertion.
\end{proof}

To compute this area by quaternion integration, close the polygon by putting $p_{l+1}=0$. Write $\Delta p_j=(x_j,y_j)=p_{j+1}-p_j$ and multiply in order, with a central variable $\epsilon$ satisfying $\epsilon^3=0$. The $\mathbf i$ coordinate of the coefficient of $\epsilon^2$ in
\[
        \prod_{j=0}^{l}\big(1+\epsilon(x_j\mathbf j+y_j\mathbf k)\big)
\]
is $\sum_{i<j}(x_i y_j-y_i x_j)=\sum_j\det(p_j,p_{j+1})$. The equality follows by summing the increments preceding step $j$. Thus \eqref{eq:errorarea} controls this coefficient even if the signs of the individual triangles are discarded before summation. At consecutive fourth powers, scaling both axes by $1/\sqrt X$ divides the area by $X$ and makes the bound tend to zero.

Take $K=23$, $X=8^4$, $X+H=9^4$ and $v_i=1$. At the midpoint $(J_e,J_c)\simeq(0.0255,0.00813)$. Both errors are positive there and at the two quarter points. Joining these points and the endpoints in order gives unsigned double area about $3.23\cdot10^{-4}$. The projection estimate \eqref{eq:twoerrors} controls motion across the line $J_e+2J_c=0$. Motion along that line leaves the projection unchanged.
\section{The difference between Liu's diagonal and the signed correlation}\label{sec:diagonal}

Just before Corollary~9.1 of \cite[\LP{2612.02665v2}{30}]{L8}, Liu observes that his converse gives a bound for each fixed width but leaves the coefficient $C_L(b)$ undetermined. In (12), \LP{2612.02665v2}{22}, he includes the conductor and archimedean terms in the error. I repeat his contour calculation, keeping these terms and the Euler factors at $p\le K$. Pairing each interval with itself gives exactly the coefficient of Theorem~2.1 \cite[(1), \LP{2612.02665v2}{7}]{L8}. The other pairings account for the difference in \eqref{eq:deficit}.

\subsection{Unequal widths and touching endpoints}

Let $L/\Q$ be finite Galois and put $G=\operatorname{Gal}(L/\Q)$, $m=|G|$. Choose $K\ge1$ at least as large as every ramified prime. For a finite list of starts $t_i\ge0$, widths $b_i>0$, heights $n_i\ge0$ and labels $\tau_i\in G$, let
\[
 I_i=[t_i,t_i+b_i),\qquad
 f_\tau=\sum_{\tau_i=\tau} n_i\ind_{I_i},\qquad
 g_i(u)=n_i e^{-u/2}\ind_{I_i}(u).
\]
Intervals of the same label must be disjoint. In particular an interval may start at the right endpoint of the preceding one. Put
\[
 h_{ij}=\tau_j\tau_i^{-1},\qquad
 W_{ij}(v)=\int_{\R}g_i(u)g_j(u+v)\,du,\qquad w_i=n_i^2 e^{-t_i}.
\]
The overlaps $W_{ij}$ are nonnegative, Lipschitz and compactly supported, with $W_{ij}(-v)=W_{ji}(v)$.

Let $I_p$ denote inertia at a chosen prime above $p$ and let $c_p$ lift arithmetic Frobenius there. Write $\mu_{p,l}$ for the law of a uniform conjugate of $c_p^l x$, with $x$ uniform in $I_p$. The inertia average comes \emph{after} the power. For $p>K$ this is the law of the $l$th power of a uniform Frobenius representative. Put
\[
 P_K=\sum_{p>K,\ l\ge1}\frac{\log p}{p^{l/2}}\sum_{i,j}
                 \mu_{p,l}(h_{ij})W_{ij}(l\log p),\qquad
 M=\frac1m\left(\sum_\tau\int f_\tau(u)e^{-u}\,du\right)
             \left(\sum_\tau\int f_\tau(u)\,du\right).
\]
Indeed $e^{-v/2}W_{ij}(v)=n_i n_j\int\ind_{I_i}(u-v)\ind_{I_j}(u)e^{-u}\,du$. Thus $P_K$ is Liu's prime sum. Write $P_{\le K}$ for the same sum over the omitted primes, including the inertia average just defined at ramified primes.

For $D_L=m^{-1}\log|\operatorname{disc} L|$, Liu's coefficient is
\begin{equation}\label{eq:CL}
 C_L(b)=\tfrac12\{(1-e^{-b})(D_L-\gamma_{\rm E}-\log(2\pi)-\log(1-e^{-b}))+be^{-b}\}.
\end{equation}
I distinguish $C_L(b)$ from the supremum $C(T)$ in Section~\ref{sec:fit}. For $W$, $D_W=\frac12\log23$ and $C_W(b)=B(b)$.

For a subgroup $H$ of $G$ let $\mu_H$ be the law of a uniform conjugate of a uniform member of $H$. Denote the lower ramification groups by $I_{p,j}$, starting with $I_{p,0}=I_p$. For $h\ne e$ define
\[
 A(h)=\sum_{p\ {\rm ramified}}\log p
        \sum_{j\ge0:\,I_{p,j}\ne1}\frac{|I_{p,j}|}{|I_p|}\mu_{I_{p,j}}(h).
\]
Write $\nu$ for the uniform distribution on the conjugacy class of complex conjugation. For an irreducible character $\chi$ put
\begin{equation}\label{eq:PhiL}
 \Phi_\chi(s)=\frac1m\sum_{i,j}\overline{\chi(h_{ij})}
               \int_{\R} W_{ij}(v)e^{(s-1/2)v}\,dv,\qquad
 \mathcal Z=\sum_\chi\sum_{\rho_\chi}\Phi_\chi(\rho_\chi).
\end{equation}
Count each nontrivial zero of the individual Artin function $L(s,\chi)$ with its multiplicity, including the trivial character in the sum over $\chi$.

\begin{theorem}[The exact difference for a finite list]\label{th:deficit}
Assume all nontrivial irreducible Artin functions of $L/\Q$ are entire. Then
\begin{equation}\label{eq:deficit}
\begin{aligned}
 \sum_i w_i C_L(b_i)-(P_K-M)
  ={}&P_{\le K}+\tfrac12\mathcal Z
     +\tfrac12\sum_{h_{ij}\ne e} A(h_{ij})W_{ij}(0)\\
    &+\tfrac12\sum_{\substack{i\ne j\\ h_{ij}=e}}
          \int_0^\infty\frac{W_{ij}(v)}{2\sinh(v/2)}\,dv\\
    &+\tfrac12\sum_{i,j}\nu(h_{ij})
          \int_0^\infty\frac{W_{ij}(v)}{2\cosh(v/2)}\,dv .
\end{aligned}
\end{equation}
The pair sums are ordered. If all nontrivial zeros of $\zeta_L$ lie on the line, every term on the right is nonnegative.
\end{theorem}

\begin{proof}
For a unitary representation $\pi_\chi$ affording $\chi$, multiplication of the matrix entries gives
\begin{equation}\label{eq:hs}
 m\Phi_\chi(1/2+i\gamma)=
 \left\|\sum_i\overline{\pi_\chi(\tau_i)}
           \int_{\R} g_i(u)e^{i\gamma u}\,du\right\|_{\rm HS}^{\,2}.
\end{equation}
Here the squared norm is the sum of the squared moduli of all entries. The conjugated character in \eqref{eq:PhiL} pairs with arithmetic Frobenius in the Euler factors. Each overlap transform factors into two interval integrals and decays quadratically on fixed vertical strips. Also $\Phi_\chi(1-s)=\Phi_{\bar\chi}(s)$.

\paragraph{The Euler factors and the poles.}
Let $A_\chi(s)$ be the logarithmic derivative of the conductor and gamma factors of the completed Artin function. Integrate the completed logarithmic derivative times $\Phi_\chi$ on $\Re s=2$ and shift to $-1$. The functional equation and the change $\chi\leftrightarrow\bar\chi$ give twice the sum of the right-edge integrals. On a sequence of horizontal edges the logarithmic derivatives are $O_L(\log^2(2+|\Im s|))$ by the argument with the finitely many Hecke factors in \cite[\LP{2612.02665v2}{22}]{L8}. Quadratic decay suffices to make the horizontal integrals tend to zero. The unit zero counts also give absolute convergence in \eqref{eq:PhiL}.

The trivial character gives pole residues $-\Phi_1(0)-\Phi_1(1)=-2M$. For the local conventions see \href{https://www.math.iitb.ac.in/~dprasad/artin.pdf\#page=8}{Prasad and Yogananda, \S\S2--3}. On the inertia invariants the trace of $c_p^l$ is the trace of its product with the averaging projector. Hence
\[
 \frac1m\sum_\chi\overline{\chi(h)}
      \frac1{|I_p|}\sum_{x\in I_p}\chi(c_p^l x)=\mu_{p,l}(h)
\]
by character orthogonality. The Euler derivatives therefore give $-2(P_K+P_{\le K})$. Solving the residue identity for $P_K-M$ yields
\begin{equation}\label{eq:reflected}
 P_K-M=\sum_\chi\frac1{2\pi i}\int_{\Re s=2} A_\chi(s)\Phi_\chi(s)\,ds
             -P_{\le K}-\tfrac12\mathcal Z .
\end{equation}

\paragraph{The conductor.}
Write $d_\chi=\chi(e)$ and $q_\chi$ for the Artin conductor. At $p$ the \href{https://warwick.ac.uk/fac/sci/maths/people/staff/fbouyer/galois_representations_study_group.pdf\#page=7}{Artin conductor formula (Definition~3.3)} gives its exponent as
\[
 \sum_{j\ge0}\frac{|I_{p,j}|}{|I_p|}\big(d_\chi-\dim V_\chi^{I_{p,j}}\big).
\]
For $h\ne e$, orthogonality kills the regular character in this expression and the averaging projector gives
$m^{-1}\sum_\chi\overline{\chi(h)}\log q_\chi=-A(h)$.
For $h=e$ the same sum equals $D_L$ by the conductor-discriminant formula. Since $A_\chi$ includes $\tfrac12\log q_\chi$, the contributions are $-A(h_{ij})W_{ij}(0)/2$ for distinct labels and $D_L W_{ii}(0)/2$ on the diagonal. Different intervals of the same label have $W_{ij}(0)=0$.

\paragraph{The real place.}
Put $\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$, $G_0=(\log\Gamma_\R)'$ and $G_1(s)=G_0(s+1)$. If $c_\infty$ is complex conjugation, the dimensions of its two eigenspaces give
\[
 A_\chi=\tfrac12\log q_\chi+\tfrac{d_\chi}2(G_0+G_1)
                  +\tfrac{\chi(c_\infty)}2(G_0-G_1).
\]
Duplication and the digamma integral used in Lemma~\ref{le:abs} give
\[
 G_0+G_1=-\log(2\pi)+\psi(s),\qquad
 G_0-G_1=-\int_0^\infty\frac{e^{-sv}}{1+e^{-v}}\,dv,
 \qquad \psi=\Gamma'/\Gamma.
\]
Inversion of the difference gives the last integral of \eqref{eq:deficit} with the opposite sign in \eqref{eq:reflected}. The sum contributes only when $h_{ij}=e$, in which case its contribution is
\[
 \tfrac12\left[
 (-\log(2\pi)-\gamma_{\rm E})W_{ij}(0)
 +\int_0^\infty\frac{e^{-v}W_{ij}(0)-e^{-v/2}W_{ij}(v)}{1-e^{-v}}\,dv\right].
\]
The Lipschitz bound gives convergence at zero even when endpoints touch. The interchange on the contour follows as in Lemma~\ref{le:abs}, with majorant $O(\log(2+|s|)/(1+|s|^2))$ after the absolute digamma difference is integrated in $v$.

For distinct intervals of the same label this gives the negative of the $\sinh$ integral in \eqref{eq:deficit}. On the diagonal $W_{ii}(0)=w_i(1-e^{-b_i})$ and $e^{-v/2}W_{ii}(v)=w_i(e^{-v}-e^{-b_i})_+$ for $v\ge0$. The integral is
\[
 w_i\{b_i e^{-b_i}-(1-e^{-b_i})\log(1-e^{-b_i})\}.
\]
Adding the conductor yields exactly $w_i C_L(b_i)$. This proves \eqref{eq:deficit}. Finally $\zeta_L=\prod_\chi L(s,\chi)^{d_\chi}$, so under the hypotheses of the sign assertion every summand in $\mathcal Z$ is nonnegative by \eqref{eq:hs}.
\end{proof}

\paragraph{The contribution at a common endpoint.}
Split $[0,b_1+b_2)$ of height one into two intervals with the same label. The functions $f_\tau$, the prime sums, the mean and the zero sum stay fixed. Set $x=1-e^{-b_1}$ and $y=e^{-b_1}(1-e^{-b_2})$. By \eqref{eq:CL} the diagonal increases by
\[
 \tfrac12\{(x+y)\log(x+y)-x\log x-y\log y\}.
\]
Only the earlier-to-later order contributes to the new $\sinh$ integral. Substituting $e^{-u}$ and $e^{-(u+v)}$ for the two time coordinates, then measuring their distances from $e^{-b_1}$, gives $\frac12\int_0^x\int_0^y (s+t)^{-1}\,dt\,ds$. This is exactly the increase above.

\begin{corollary}[Two strict subtractions]\label{cor:strict}
Under the sign hypotheses of Theorem~\ref{th:deficit}, if $L$ is totally real one may replace each coefficient $C_L(b)$ in Liu's upper bound by
\[
 C_L(b)-\tfrac12\left\{(1+e^{-b})\log\frac{2}{1+e^{-b}}-be^{-b}\right\}.
\]
For $L=W$ and two intervals whose relative label is a transposition, their two orders together subtract at least $(\log23)W_{ij}(0)/6$ from the diagonal bound, in addition to a positive integral whenever both heights are positive.
\end{corollary}
\begin{proof}
For totally real $L$ one has $\nu(e)=1$. Keep the diagonal in the last term of \eqref{eq:deficit}. The bracket is $\int_0^b(e^{-v}-e^{-b})/(1+e^{-v})\,dv>0$. For $W$ the only ramified prime is $23$. Its inertia group has order two, wild inertia is trivial and complex conjugation is a transposition. Thus $A(h)=(\log23)/6$ and $\nu(h)=1/3$ at each transposition, while both vanish at a three-cycle. The two orientations together integrate the overlap on both half-lines. The totally real subtraction does not apply to $W$.
\end{proof}

\subsection{The coefficient for the cubic splitting field}

The factorization \eqref{eq:Fc} gives the required entireness for $W$. If $\alpha=0$, Theorem~\ref{th:deficit} therefore gives $C(T;\beta,K)\le C_W(\beta)$, uniformly in $T$ and $K$. Put $A=\tfrac12\log23-\log(2\pi)-\gamma_{\rm E}$. Then
\[
 B'(\beta)=\tfrac12e^{-\beta}\{A-\log(1-e^{-\beta})-\beta\}.
\]
The bracket decreases and stays positive at $1/10$. Since $B(0+)=0$,
\[
 0<B(\beta)\le B(1/10)<0.11685<0.117 .
\]
For the last bound use the Taylor sums of degrees 23 and 24 for $e^{-1/10}$ and 24 terms with the first omitted term for each arctangent in $\pi=16\arctan(1/5)-4\arctan(1/239)$. Reduce logarithms to $1\le y\le2$ by powers of two. For $x=(y-1)/(y+1)$ use $2\sum_{j<32}x^{2j+1}/(2j+1)$ with remainder at most $2x^{65}/(65(1-x^2))$. At $n=1024$ the trapezoid rule for $1/x$ bounds $\gamma_{\rm E}$ between $\sum_{j=1}^n1/j-\log n-1/(2n)$ and that number plus $1/(6n^3)+1/(12n^2)$. The bound applies to every admissible list. Attainment is a further question.

\begin{prop}[One separation and one label]\label{pr:laplist}
For any fixed $0<\beta\le1/10$ and $K\ge23$, $\alpha=0$ is equivalent to
\[
 \int_{\beta}^{\infty} e^{-\varepsilon t}E_\beta(t)_+\,dt<\infty
                  \quad\text{for every }\varepsilon>0.
\]
One may keep only first powers in \eqref{eq:allpowers} with the same centering.
\end{prop}
\begin{proof}
On the line the list bound gives $E_\beta(t)\le 2B(\beta)$ for $t>\beta$. Conversely, extend the formula \eqref{eq:allpowers} to $t\ge0$ and add $2c_\beta$ to the result, calling it $F(t)$. These changes preserve the test. Each retained translate is supported in $t>0$, so for $\Re z>1/2$ the transform of $F$ is
\[
 \frac{D_\beta(z)}6
 \left[-\frac{\zeta_W'}{\zeta_W}(1/2+z)
 -\sum_{p\le K,\ j\ge1}\frac{\Lambda_W(p^j)}{p^{j(1/2+z)}}\right]
 -\frac{c_\beta}{z-1/2}-\frac{c_\beta}{z+1/2}.
\]
The pole at $1/2$ cancels by \eqref{eq:D}. Section~\ref{sec:two} excluded real zeros in the strip. The transform of $F_+$ is holomorphic in $\Re z>0$ by hypothesis. Subtracting the display continues the transform of $F_-=(-F)_+$ through every positive real point. If its abscissa were positive, Taylor expansion at a real point just to its right would cross it. The terms toward the left are integrals of nonnegative functions, so monotone convergence would give convergence beyond the abscissa. This is the positivity argument of Liu's Lemma~7.1 \cite{L8}. Both transforms are therefore holomorphic in $\Re z>0$. A zero there in the shifted variable would have residue $-\operatorname{ord}_{1/2+z}(\zeta_W)D_\beta(z)/6\ne0$, a contradiction. Chebyshev bounds the omitted powers by $O(1)$ as in Proposition~\ref{pr:constants}.
\end{proof}
To deduce (2) from (3) in Theorem~\ref{th:prime3}, fix one admissible $\beta,K$. For $t>\beta$ take the two identity intervals starting at $0,t$ with heights $1,e^{t/2}$ and put $T=\max(1,t+\beta)$. Their energy is two, so $E_\beta(t)_+\le 2C(T;\beta,K)\le 2B(\beta)$. The integral in Proposition~\ref{pr:laplist} converges for every $\varepsilon>0$, giving $\alpha=0$.

\subsection{A list bound conditional on a finite zero check}\label{ss:height}

Suppose we know the line condition for $\zeta_W$ only through height $U$. The diagonal in \eqref{eq:CL} stays fixed. In \eqref{eq:PhiL} a high zero still sees the entire list, including the pairs $i=j$. I estimate its contribution before taking the supremum. No verification up to any specified height is assumed elsewhere.

\begin{prop}[Dependence on the distance to the line]\label{pr:height}
Write $\rho=1/2+z$, $a=|\Re z|$, $\gamma=\Im z$, and $w(\gamma)=\min(\beta,2/|\gamma|)$, with $w(0)=\beta$. For $T\ge1$,
\begin{equation}\label{eq:height}
 C(T;\beta,K)\le B(\beta)+\frac{T}{2\beta}
          \sum_{\rho}w(\gamma)^2\sinh^2(aT/2).
\end{equation}
If all nontrivial zeros through $|\gamma|\le U$ are on the line, $U\ge1$, then
\begin{equation}\label{eq:height2}
 C(T;\beta,K)\le B(\beta)+
 \min\left\{\frac{2T}{\beta}\sinh^2(T/4),\
        \frac{e^{T/2}}{1-e^{-\beta}}+2\sinh^2(\beta/2)\right\}
         \sum_{|\gamma|>U}\gamma^{-2}.
\end{equation}
Both sums use $\zeta_W$ with multiplicities and both signs of the ordinate.
\end{prop}
\begin{proof}
Use the real orthogonal representations $\pi$ of $S_3$, of degrees $d=1,1,2$. Set $h_i=n_i e^{-t_i/2}$, $E=\sum h_i^2$, $y_i(u)=t_i+u-T/2$, and form matrices
\[
 \binom{C_i}{S_i}=
 \int_0^\beta e^{-u/2+i\gamma y_i(u)}
  \binom{\cosh(a y_i(u))\,\pi(\tau_i)}
        {\sinh(a y_i(u))\,\pi(\tau_i)}\,du .
\]
For a zero of the individual factor, the real part of its term in $P_K-M$ is
\begin{equation}\label{eq:tilted}
 \frac1{12}\left(\left\|\sum_i h_i S_i\right\|_{\rm HS}^2
               -\left\|\sum_i h_i C_i\right\|_{\rm HS}^2\right).
\end{equation}
Indeed the real part of the integral in \eqref{eq:PhiL}, averaged with the reversed ordered pair and the two integration variables interchanged, contains
$\cosh(a(y_i-y_j))\cos(\gamma(y_i-y_j))$. Expanding both differences gives \eqref{eq:tilted}, also when $i=j$. Thus a zero on the line costs nothing in an upper bound.

Let $D_i$ be $\sinh(a\max_{0\le u\le\beta}|y_i(u)|)$ for an interval entirely on one side of $T/2$, and $\sinh(a\beta)$ for an interval straddling $T/2$. Both are at most $\sinh(aT/2)$. I claim $\|S_i\|_{\rm HS}\le\sqrt d\, w(\gamma)D_i$. The absolute integral gives the factor $\beta$. For the other estimate integrate by parts with $f=e^{-u/2}\sinh(a y_i(u))$. Its derivative has the sign of $a-\tfrac12\tanh(a y_i(u))$. On the left $f$ is nonpositive and increasing. On the right $f$ is nonnegative with at most one maximum. In either case $|f(0)|+|f(\beta)|+\int_0^\beta |f'|\le2D_i$. On a straddling interval $f$ is increasing since $\beta<1$. The same bound follows from $\sinh(al)+\sinh(a(\beta-l))\le\sinh(a\beta)$ for the length $l$ on the left.

Cauchy's inequality costs $E\sum_i\|S_i\|_{\rm HS}^2/12$ in \eqref{eq:tilted}. At most $T/\beta$ intervals fit per label. The degree $d$ enters the multiplicity in $\zeta_W$. This gives \eqref{eq:height}, with absolute convergence by the unit zero count. For \eqref{eq:height2} use $a\le1/2$ and $w(\gamma)\le2/|\gamma|$. For the second coefficient order the intervals of each label from the nearer end of $[0,T]$ in each half. Interval $j$, numbered from zero, has distance at least $j\beta$ from that end. At most one interval straddles the midpoint. Thus per label
\[
 \sum D_i^2\le2\sum_{0\le j<\lfloor T/(2\beta)\rfloor}
    \sinh^2((T/2-j\beta)/2)+\sinh^2(\beta/2)
 \le\frac{e^{T/2}}{2(1-e^{-\beta})}+\sinh^2(\beta/2).
\]
Using this estimate before summing over the six labels proves the result.
\end{proof}

A bound for the remaining sum follows by taking the logarithmic derivative of the completed product of $\zeta_W$, with the poles removed, at $s=1+U$. Pair the zeros by reflection and drop the nonpositive Euler derivative. Since $U\le s-\Re\rho\le U+1$, for $|\gamma|>U$ this gives
\[
 \sum_{|\gamma|>U}\gamma^{-2}
 \le \frac{2+2/U+1/U^2}{U}
 \left\{\frac1{1+U}+\frac1U+\tfrac32\log23-3\log(2\pi)+3\psi(1+U)\right\}.
\]
Indeed the product sums $(s-\Re\rho)/((s-\Re\rho)^2+\gamma^2)$ over all zeros, and the prefactor converts each term in the tail to an upper bound for $\gamma^{-2}$.

\begin{prop}[The range of $T$ for a given verification height]\label{pr:range}
Under the finite-height hypothesis of Proposition~\ref{pr:height}, put $L=\log U$ and $\omega=L^{1/3}(\log L)^{-1/3}$ for large $U$. There exists $c>0$ depending only on $W$ such that
\[
 C(T;\beta,K)\le B(\beta)+O_W(\beta^{-1}e^{-c\omega})
                  \qquad(1\le T\le4L+c\omega).
\]
For all $T\ge1$ a separate estimate is
\[
 C(T;\beta,K)\le B(\beta)+O_W\!\left(
     e^{(T-\beta)/2}\frac{\log(2U)}U\left(1+\frac1{U\beta}\right)\right).
\]
\end{prop}
\begin{proof}
Let $E_3$ be the field of one cubic root. Its permutation representation gives $\zeta_{E_3}=\zeta D_3$. By \eqref{eq:Fc} each zero count for $W$ is at most the corresponding count for $F_0$ plus twice that for $E_3$. Apply Balog--Ono \cite[(1.4), Lemmas~3.2--3.3]{BO} to the trivial extension of each field over itself. The density constants for the quadratic and cubic fields are $8/3$ and $3$. On $H<|\gamma|\le2H$, $H=2^j U$, reflect to $\Re\rho\ge1/2$ at cost at most two. For $v=1-\Re\rho$ the count with $v\le x\le1/2$ is $O_W(H^{7x/2}\log^A H)$, and $v\ge c_1(\log H)^{-2/3}(\log\log H)^{-1/3}$.

At $T_0=4L+c\omega$ divide the $v$ range into bins of width $1/\log H$. The sum of $e^{aT_0}/\gamma^2$ on the shell is at most a constant times
\[
 (\log H)^{A+1} e^{c\omega/2}
 \max_v\exp\{-vL/2-(2-7v/2)j\log2\}.
\]
The maximum uses occupied bins, with bounded rounding cost. For $j\log2\le L$ the first exponent is $\le-c_2\omega$. For larger $j$, $2-7v/2\ge1/4$ supplies a geometric tail. Sum the shells in \eqref{eq:height} and choose $c$ sufficiently small to absorb powers of $L$. Monotonicity in $T$ proves the first assertion. This is an asymptotic estimate with field-dependent constants.

For the second assertion put $S=T-\beta$ and
$V(z)=\sum_i h_i\pi(\tau_i)e^{z(t_i-S/2)}$. The complete term of an individual zero in the numerator is
$-D_\beta(z)\langle V(z),V(-\bar z)\rangle/12$, with the inner product linear in the first entry. This follows by factoring the two interval transforms in \eqref{eq:PhiL}. We have $|D_\beta(z)|\le4/\gamma^2$.

Group the starts by $k=\lfloor t_i\rfloor$ and put $y_i=t_i-k$ in one group. Let $P(z)=\sum h_i\pi(\tau_i)e^{zy_i}$ on that group. By subharmonicity integrate on disks of radius $1/2$ about the zeros in one shell. Their overlap is $O_W(\log(2H))$ by the unit count. Hence
\[
 \sum_{\rm shell}\|P(z)\|_{\rm HS}^2
 \ll_W \log(2H)\int_{-1}^1\int_{-3H}^{3H}\|P(x+iu)\|_{\rm HS}^2\,du\,dx
 \ll_W \log(2H)(H+\beta^{-1})d\sum_{\rm group}h_i^2 .
\]
For the last inequality majorize the inner cutoff by $e\exp(-u^2/(9H^2))$. Up to a constant the entries after integration are bounded by $dH\exp(-9H^2(y_i-y_j)^2/4)$ before multiplying by $h_i h_j$. Same-label spacing gives row sums $O(d(H+\beta^{-1}))$. Use $2h_i h_j\le h_i^2+h_j^2$.

In the shell norm, sum the group norms with factors $e^{|k-S/2|/2}$ for either argument $z,-\bar z$. Cauchy and $\sum_{0\le k\le S} e^{|k-S/2|}\ll e^{S/2}$ bound each squared norm by $O_W(e^{S/2}\log(2H)(H+\beta^{-1})dE)$. Apply Cauchy over zeros, multiply by the bound for $D_\beta$ and sum the geometric shells and the three factors.
\end{proof}

\section{The signed area of a triangle formed from split-prime moments}\label{sec:gauss}

In Proposition~\ref{pr:whole} the triangle measures the signed correlation, including prime powers. Here I form its two edges from the moments of the split primes in \eqref{eq:Bmom}. The linear combinations defining the edges cancel the pole of $\zeta_W$. The omission of the squares then determines the sign of the area on the line.

\subsection{The ordered product and the sum over pairs}

Set $a=B_1$, $b=B_2-2t B_0$ and $c=B_3-4t B_1$. The oriented edges are $U=a\mathbf j+b\mathbf k$, $V=b\mathbf j+c\mathbf k$ and $-U-V$. For $w$ central with $w^3=0$,
\[
 (1+wU)(1+wV)(1-w(U+V))=1+w^2(-U^2-VU-V^2).
\]
Since $\mathbf j\mathbf k=\mathbf i$ and $\mathbf k\mathbf j=-\mathbf i$, the $\mathbf i$ coordinate of the second coefficient is $ac-b^2=\Delta_n(T)$. This is twice the signed area. Interchanging the first two edges reverses its sign.

Expanding the products gives an equivalent inequality for distinct primes,
\begin{equation}\label{eq:pairtest}
 \sum_{\substack{p,q\in\mathcal P_T\\p<q}}
 w_pw_q\big(\log(p/q)\big)^2(r_p r_q+4t)\ \ge\ 4t^2 B_0^2.
\end{equation}
The terms containing $r_p r_q$ sum to $B_1B_3-B_2^2$. The other terms give $4t(B_0B_2-B_1^2)$. Thus the left side minus the right side is exactly $\Delta_n(T)$. The right side includes the diagonal. Four sums over the primes suffice to evaluate the difference.

For $B_0>0$, give $p$ probability $w_p/B_0$. Let $\mu,V_0,\kappa_3$ be the mean, variance and third central moment of $\log p$, and put $d_0=T+\log T+t-\mu$. Expanding about $\mu$ gives
\[
 \frac{\Delta_n(T)}{B_0^2}=d_0^2V_0-d_0\kappa_3-(V_0-2t)^2 .
\]
In particular, controlling the variance alone leaves the signed third moment undetermined.

\subsection{Gaussian moments and the pole at one}

Keep $d=T+\log T$ and write $\lambda=1/(128n)$, $t=\lambda T$, $\epsilon=1/(2t)$ and
\[
 g_t(y)=\frac{e^{-y^2/(4t)}}{\sqrt{4\pi t}},\qquad
 x_p=\frac{\log p-d}{2t},\qquad
 c_p=6\frac{\log p}{\sqrt p}\,g_t(\log p-d).
\]
For a polynomial $f$ put
\[
 \mathcal D f=(1/2-x)f+\epsilon f',\qquad
 S(f)=\sum_{p\in\mathcal P_T} c_p\,\mathcal D f(x_p),\qquad
 S_k=S(x^k),\qquad D=S_0S_2-S_1^2 .
\]
Here $D$ depends on $n,T$. Completing the square gives $c_p=Cw_p$ with $C=6e^{-d/2+t/4}/\sqrt{4\pi t}$. Write $r=(x-1/2)/\epsilon$, so $r(x_p)=r_p$. Then
\[
 \mathcal D(1)=-\epsilon r,\quad
 \mathcal D(r)=1-\epsilon r^2,\quad
 \mathcal D(r^2)=2r-\epsilon r^3.
\]
Thus $(S(1),S(r),S(r^2))=-\epsilon C(a,b,c)$. The determinant of the moment matrix changes by $\epsilon^{-2}$ under the change of basis from $(1,x)$ to $(1,r)$. Consequently
\begin{equation}\label{eq:DDelta}
 D=\epsilon^4 C^2\Delta_n(T),\qquad
 e^{-t/2}D=\frac{9e^{-T}}{16T\pi t^5}\Delta_n(T).
\end{equation}

Let $\mathbb E_z$ denote the Gaussian average of a polynomial with mean $z$ and variance $\epsilon$, extended to complex $z$ by polynomial continuation. Gaussian integration by parts gives
\[
 \mathbb E_z(\mathcal D f)=(1/2-z)\mathbb E_z f.
\]
The first four moments of $1,x,x^2,x^3$ are $1,z,z^2+\epsilon,z^3+3\epsilon z$. Write $m_k(z)=\mathbb E_z x^k$.

\begin{lemma}[Squares removed from the Gaussian sum]\label{le:gauss}
Uniformly for $1\le n\le\log T$ and $k=0,1,2$, one has
\begin{equation}\label{eq:gaussexp}
 S_k=-m_k(0)-\sum_\rho (1/2-z)m_k(z)e^{zd+tz^2}
       +o(\epsilon^{k/2}),\qquad z=\rho-1/2.
\end{equation}
In particular if $\alpha=0$ then $S_0=-1+o(1)$, $S_1=o(\sqrt\epsilon)$, $S_2=-\epsilon+o(\epsilon)$ and $D/\epsilon\to1$.
\end{lemma}
\begin{proof}
For a polynomial $b$ of bounded degree and, temporarily, $d=T+v$, $|v|\le2\log T$, consider the sum over all integers of
\[
 \frac{\Lambda_W(l)}{\sqrt l}\,g_t(\log l-d)\,
                  b\left(\frac{\log l-d}{2t}\right).
\]
Its inverse Mellin integral on $\Re s=3/2$ has integrand
\[
 -\frac{\zeta'_W}{\zeta_W}(s)\,e^{zd+tz^2}\mathbb E_z b,\qquad z=s-1/2,
\]
and measure $ds/(2\pi i)$. Indeed tilting the Gaussian by $e^{zy}$ shifts the mean of $y/(2t)$ to $z$. Shift to $\Re s=-1/4$ as in Proposition~\ref{pr:constants}. The pole at one contributes $e^{d/2+t/4}\mathbb E_{1/2} b$. For $b=\mathcal D f$ this is zero. The left edge costs $O(e^{-3d/4+9t/16})$ and the residue at zero costs $O(e^{-d/2+t/4})$, up to polynomial factors in $T$. The Gaussian absorbs polynomial factors in $|\Im s|$ on the horizontal edges.

To obtain the indicated error, take $b=\mathcal D((x/\sqrt\epsilon)^k)$ before estimating the omitted terms. The function $g_t(y)b(y/(2t))$ is $t^{-1/2}$ times a Gaussian in $y/\sqrt{2t}$ multiplied by a polynomial with bounded coefficients. Its total variation is $O(t^{-1/2})$ and its modulus is $O(t^{-1/2}e^{-y^2/(8t)})$. In a unit interval about $u=\log p$ the first powers have total mass $O(e^{u/2})$ before smoothing. Outside $[T/2,3T/2]$ their weighted sum is exponentially small. At the upper end the exponent is at most $3T/4-(T/2-2\log T)^2/(8t)$ and decreases at a rate bounded away from zero farther out. The lower end gives a smaller contribution. The fixed omitted primes have summable mass over all powers. The terms with powers $j\ge3$ have mass $O((1+u)e^{-u/6})$ on unit intervals of $u=j\log p$ by Chebyshev, hence also cost $o(1)$.

For squares the allowed classes are the identity and transpositions. By the density $2/3$ in Proposition~\ref{pr:constants} and partial summation, the mass $\sum 6(\log p)/p$ over $l\le2\log p<l+1$ in those classes is bounded and tends to two. Replace the smoothed weight on each bin by its average there. The total error is at most a constant times the total variation, hence $o(1)$. The weight has bounded absolute integral and its mass on every fixed bounded interval tends to zero. Thus removing the squares subtracts $2\mathbb E_0 b+o(1)$. For our three polynomials, setting $v=\log T$ and multiplying by $\epsilon^{k/2}$ gives \eqref{eq:gaussexp}.

On the line Section~\ref{sec:two} gives a positive minimum for $|\Im\rho|$ by real nonvanishing and discreteness. The zero sum decays exponentially in $t$ by the unit count and $e^{-t(\Im\rho)^2}$. This proves the claimed limits, uniformly since $t\ge T/(128\log T)$.
\end{proof}

\subsection{Separation of equal exponential rates by a logarithmic shift}

If $z=a+i\gamma$, multiplication by $e^{-t/4}$ gives
\begin{equation}\label{eq:lines}
 e^{-t/4}|e^{zd+tz^2}|=T^a e^{TL_z(\lambda)},\qquad
 L_z(\lambda)=a-\lambda(1/4-a^2+\gamma^2).
\end{equation}
Suppose $\alpha>0$. Given $0<\eta<\alpha$, choose a zero with $a>\alpha-\eta/2$. For every sufficiently large fixed $n$ its rate exceeds $\alpha-\eta$. Keep such an $n$. The maximum $L_*$ exists since $L_z(\lambda)\to-\infty$ with $|\gamma|$. Among the finitely many maximizers take the largest $a_*$, and among these take $\gamma_*>0$. The values $L_*,a_*$ determine $\gamma_*^2$. Thus apart from repetitions there is exactly one leading conjugate pair. The shift $\log T$ in the center supplies the factor $T^{a_*}$ that separates this pair from every other maximizer.

\begin{proof}[Completion of the proof of Theorem~\ref{th:prime3}]
Theorem~\ref{th:deficit} and Proposition~\ref{pr:laplist} give the equivalence of the second and third assertions. By Lemma~\ref{le:gauss}, the second implies eventual strict positivity in \eqref{eq:prime3} for each fixed $n$.

With $\alpha>0$ fix $n$ as above. Write $z=a_*+i\gamma_*$ and let $m$ be its multiplicity. Terms tied in exponential rate but with smaller real part are $o(T^{a_*}e^{L_*T})$. The next smaller exponential rate is separated by some $\delta_n>0$. The corresponding tail costs $O_n(T^{1/2}e^{(L_*-\delta_n)T})$, by extracting the exponential for $T-1$ and summing $(1+|\gamma|^3)e^{L_z(\lambda)}$ for the remaining unit. Put
\[
 A=-2m(1/2-z)e^{i\gamma_*(d+2t a_*)}.
\]
Then \eqref{eq:gaussexp} gives
\[
 e^{-t/4}(S_0,S_1,S_2)=T^{a_*}e^{L_*T}
       \left(\Re A,\Re(Az),\Re(A(z^2+\epsilon))\right)+o(T^{a_*}e^{L_*T}).
\]
The two-by-two determinant eliminates the phase in its leading term, since
\[
 \Re A\,\Re(A(z^2+\epsilon))-(\Re(Az))^2
           =-\gamma_*^2|A|^2+\epsilon(\Re A)^2.
\]
It follows that
\begin{equation}\label{eq:negdet}
 e^{-t/2}D=\left(-4m^2|1/2-z|^2\gamma_*^2+o(1)\right)T^{2a_*}e^{2L_*T}.
\end{equation}
By real nonvanishing, $\gamma_*\ne0$. The determinant is strictly negative for every sufficiently large $T$ at this fixed $n$. This applies to every sufficiently large fixed $n$, including when $T$ is restricted to integers. The starting value of $T$ can depend on $n$. No uniform separation of the rates is used.
\end{proof}

\begin{corollary}[The exponent from the negative areas]\label{cor:detexp}
For every integer function $J(T)\to\infty$ with $1\le J(T)\le\log T$,
\[
 \lim_{T\to\infty}\frac1{2T}\log\left(1+
       \max_{1\le n\le J(T)}\frac{9e^{-T}}{16T\pi t^5}(-\Delta_n(T))_+\right)=\alpha,
             \qquad t=\frac{T}{128n}.
\]
\end{corollary}
\begin{proof}
Equation~\eqref{eq:gaussexp} and $\sum_\rho(1+|\gamma|^3)e^{-\gamma^2}<\infty$ give $e^{-t/4}|S_k|\ll 1+T^{1/2}e^{\alpha T}$. This gives the upper bound by \eqref{eq:DDelta}. If $\alpha>0$, for each $\eta$ choose just one fixed $n$ as in \eqref{eq:negdet}. It is eventually included in the maximum. Let $\eta$ decrease to zero.
\end{proof}
A common positive rescaling of the weights preserves the sign test. The rate in this corollary uses the stated normalization. There is a precision issue even on the line. For fixed $n$, \eqref{eq:DDelta} and Lemma~\ref{le:gauss} give
\[
 \Delta_n(T)\sim\frac{8\pi}{9}t^4 e^{d-t/2},\qquad
 \frac{\Delta_n(T)}{4t^2 B_0^2}\sim 2t\,e^{-d-t/2}.
\]
Indeed $B_0\sim\sqrt{4\pi t}\,e^d/6$ by the constant weight in Proposition~\ref{pr:weights} below. Thus the two sides of \eqref{eq:pairtest} can agree to many digits. A numerical sign test needs an error bound on their difference.

\begin{corollary}[A determinant for an arbitrary fixed number field]\label{cor:fielddet}
Let $F$ be any fixed number field. Include every unramified rational prime in the range of \eqref{eq:Bmom} above a fixed cutoff and multiply $w_p$ by the number of prime ideals of $F$ of norm $p$. Form $a,b,c$ from these new moments as above. All nontrivial zeros of $\zeta_F$ lie on the line if and only if for infinitely many fixed $n$ there are arbitrarily large $T$ with
\[
                  ac-b^2-(b+ta)^2\ge0 .
\]
\end{corollary}
\begin{proof}
The prime weights now supply the first-power coefficients of $-\zeta_F'/\zeta_F$. In $c_p$ replace six by the number of prime ideals of norm $p$ and omit six from $C$. With $\pi$ the permutation action of the Galois group of the normal closure on embeddings of $F$, put $\nu_F=\operatorname{avg}_g\operatorname{Fix}(\pi(g^2))$. Each cycle of length $l$ dividing $k$ contributes $l$ to the coefficient of $\log p$ in $\Lambda_F(p^k)$, so the coefficient is the number of embeddings fixed by $g_p^k$. See \href{https://websites.math.leidenuniv.nl/algebra/Lenstra-Chebotarev.pdf\#page=3}{Lenstra, Fact~2.1 and Theorem~3.1}. By the \href{https://math.mit.edu/classes/18.785/2021fa/LectureNotes28.pdf\#page=6}{Chebotarev density theorem} and partial summation the square mass per unit interval of $2\log p$ tends to $\nu_F/2$. The estimate $\Lambda_F(p^k)\le[F:\Q]\log p$ suffices for higher powers. The identity element gives $\nu_F>0$. A zero at $1/2$ of multiplicity $m_{\rm cen}$ contributes $-m_{\rm cen} m_k(0)/2$ to $S_k$. On the line the same proof as in Lemma~\ref{le:gauss} gives
\[
 \frac{S_0 S_2-2S_1^2}{\epsilon}\longrightarrow
                      (\nu_F/4+m_{\rm cen}/2)^2>0.
\]
For a nonreal leading pair off the line the extra subtraction only decreases the determinant. For a real leading zero $z=a_*>0$ the three leading entries are proportional to $(1,a_*,a_*^2+\epsilon)$ with a nonzero common factor. After removing its square, the new determinant is $\epsilon-a_*^2<0$ eventually. The tie argument applies unchanged, allowing $\gamma_*=0$. Finally $S_1=-\epsilon^2 C(b+ta)$ proves the stated conversion by \eqref{eq:DDelta}. The argument is field by field. The contour estimates of Proposition~\ref{pr:constants} use only the completed Dedekind function, its product and its functional equation. No Artin holomorphy assumption enters. For $F=\Q$ every prime has weight factor one. For $F=W$ split primes have factor six and the other unramified primes have factor zero.
\end{proof}

\subsection{Three nonnegative weights on one set of primes}

One can also keep the three prime sums separate. This alternative uses their upper bounds, with the pole displayed explicitly.

\begin{prop}[Three simultaneous upper bounds]\label{pr:weights}
For $x_p=(\log p-d)/(2t)$ and $t=T/(128n)$ consider
\begin{equation}\label{eq:3weights}
 6\sum_{p\in\mathcal P_T}(\log p)\,g_t(\log p-d+t)b_j(x_p)
        \le e^d P_j(1/2),\qquad j=0,+,-,
\end{equation}
where
\[
 \begin{array}{c|ccc}
 j&0&+&-\\ \hline
 b_j(x)&1&(x+1/2)^2&(x-1/2)^2\\
 P_j(z)&1&(z+1/2)^2+\epsilon&(z-1/2)^2+\epsilon
 \end{array}
 \qquad(\epsilon=1/(2t)).
\]
In Theorem~\ref{th:prime3} one may replace \eqref{eq:prime3} by the three inequalities \eqref{eq:3weights} at a common $T$, including the version with infinitely many fixed indices.
\end{prop}
\begin{proof}
Let $R_j$ be the difference of the two sides multiplied by $e^{-d/2+t/4}$. Gaussian inversion as in Lemma~\ref{le:gauss} gives
\[
 R_j=-2P_j(0)-\sum_\rho P_j(z)e^{zd+tz^2}+o(1).
\]
The limits on the line are $-2,-1/2,-1/2$. For the other direction I first exclude a small range of ordinates. The completed product used after Proposition~\ref{pr:height} gives at $s=3/2$
\[
 \sum_\rho\Re\frac1{1-z}
 \le\frac{26}{3}-3\gamma_{\rm E}+\tfrac32\log23-3\log(8\pi)<2
\]
by $\psi(3/2)=2-\gamma_{\rm E}-2\log2$ and the bounds $\gamma_{\rm E}>0.577$, $\log23<3.136$, $\log(8\pi)>3.224$. A nonreal zero off the line gives four distinct terms by conjugation and reflection. If $\gamma^2\le3/4$ each is at least $1/2$, since $x/(x^2+\gamma^2)\ge1/2$ for $1/2\le x\le3/2$. Thus $\gamma^2>3/4$ off the line.

For $z=a+i\gamma$ with $a>0$, the identity
\[
 (a^2+\gamma^2-1/4-\epsilon)
       +(1/2-a)P_+(z)+(1/2+a)P_-(z)=0
\]
has three positive coefficients on $1,P_+(z),P_-(z)$ when $0\le\epsilon\le1/2$. The imaginary parts of the last two points have opposite signs. The origin lies inside their triangle with $1$. For every rotation the three real parts therefore include both signs. For fixed $z$ their maximum and the negative of their minimum are bounded below by a positive constant by compactness of the phase circle and the indicated $\epsilon$ range. Apply this to the unique leading pair in the proof of Theorem~\ref{th:prime3}. One of the three residuals is positive at every sufficiently large $T$.
\end{proof}

\paragraph{Three equally spaced centers.}
Alternatively keep just $b_0=1$ and replace $d$ in the Gaussian center and in $e^d$ in \eqref{eq:3weights} by $d+v$, $v=0,h,2h$, keeping $t$ and the prime set fixed. For each fixed $n$ and each positive rational $h$ require arbitrarily large common $T$ for the three bounds. This again characterizes $\alpha=0$. In the normalized residual the coefficient of the leading pair gains $e^{zv}$. Choose $h$ with $|\gamma_*h-2\pi/3|<1/12$. With exact spacing $2\pi/3$, one of the three cosines is at least $1/2$ and one at most $-1/2$. The chosen spacing changes each by at most $1/6$. The leading pair therefore gives both signs. On the line all three residuals tend to $-2$.

\subsection{Consecutive integer scales near the prime-square limit}

For the first sum $S_0$ the correction from omitted squares is $-1$. The next result counts consecutive integers at which that one sum is close to its limit on the line. I take the same ratio $64$ between endpoints as in \eqref{eq:sign}.

\begin{corollary}[Length of the longest run]\label{cor:gaussruns}
Fix $n\ge1$, $\lambda=1/(128n)$. Call an integer $m$ good if at $T=\log m$,
\[
                             |S_0+1|\le1/2 .
\]
Let $G_n(M)$ count the integers in the longest run of consecutive good integers in $[M,64M]$, and put
\[
 \sigma_n=\max_{\rho}\Re(z+\lambda z^2),\qquad z=\rho-1/2.
\]
If $\sigma_n<0$, the entire block is good for all sufficiently large $M$. Otherwise let $a_*$ be the largest real part of $z$ among the maximizers. Then
\[
             G_n(M)\asymp_n M^{1-\sigma_n}(\log M)^{-a_*}.
\]
In either case $G_n(M)>M^{1/2+1/(256n)}$ eventually, and
\begin{equation}\label{eq:gaussruns}
       \lim_{n\to\infty}\lim_{M\to\infty}
               \frac{\log G_n(M)}{\log M}=1-\alpha .
\end{equation}
\end{corollary}
\begin{proof}
Lemma~\ref{le:gauss} gives $S_0+1=H(T)+o(1)$, where
\[
 H(T)=-\sum_\rho(1/2-z)e^{z(T+\log T)+\lambda Tz^2}.
\]
The maximum exists by the quadratic decay in the ordinate. For $\sigma_n<0$ the whole sum tends to zero. Otherwise $a_*>0$ since $\zeta_W$ has no real zero in the strip. Choose the leading $z_*=a_*+i\gamma_*$ with $\gamma_*>0$ as in \eqref{eq:lines}. Put $A=M^{\sigma_n}(\log M)^{a_*}$. Even for $\sigma_n=0$, $A\to\infty$. On $0\le u\le\log64$,
\[
 \frac{H(\log M+u)}A
   =C e^{\sigma_n u}\cos(\omega u+\phi_M)+o(1)
       \quad\text{in }C^1,\qquad
 \omega=(1+2\lambda a_*)\gamma_*,
\]
with $C=2\ord_{1/2+z_*}(\zeta_W)|1/2-z_*|>0$. Differentiating the zero sum costs an extra $O_n(1+\gamma^2)$ in the convergent tail estimate preceding \eqref{eq:negdet}. The factor $(1+u/\log M)^{z_*}$ tends to one in $C^1$. I differentiate only $H$ here.

By Proposition~\ref{pr:weights} and its proof, $\gamma_*^2>3/4$. Thus $\pi/\omega<4<\log64$, so a cosine zero lies in the central interval of length four. Take small fixed disjoint neighborhoods of the cosine zeros, including any that meet the block at an endpoint. On each the derivative of $H$ has constant sign and magnitude comparable to $A$. Outside them $|H|\gg_n A$. The central neighborhood therefore contains a zero of $H$ and an interval of length $\gg_n1/A$ where $|H|\le1/4$. Conversely all good integers have $|H|\le1$ eventually. In each of the $O_n(1)$ neighborhoods this last inequality holds on a set of length $O_n(1/A)$ by monotonicity.

Now $\sigma_n<1/2-\lambda/2$ by $a_*<1/2$ and $\gamma_*^2>3/4$. Consequently $M/A\to\infty$, and $m=Me^u$ converts the two length bounds into the asserted counts. Finally $\sigma_n\to\alpha$ by first fixing a zero with real part arbitrarily close to $1/2+\alpha$, and using $\sigma_n\le\alpha+\lambda/4$ for the reverse bound. This proves \eqref{eq:gaussruns}.
\end{proof}

\paragraph{The total number of integers satisfying the inequality.}
The upper estimate just proved counts \emph{all} good integers in $[M,64M]$. Their number is at least $G_n(M)$, so it has the same order and the same limit in \eqref{eq:gaussruns}. In particular $\alpha=0$ if and only if, for infinitely many fixed integers $n\ge2$, arbitrarily large blocks have at least $M^{1-1/n}$ good integers. One may require them to be consecutive. Indeed on the line the whole block is eventually good. Conversely, the stated count makes the inner limit at least $1-1/n$ along those $n$.

\subsection{The three moments on a complete run}\label{ss:runmatrix}

A run in Corollary~\ref{cor:gaussruns} may stop at the edge of the block. For the next calculation I follow it to both ends. A \emph{complete run} $[L,R]$ consists of good integers with $L-1$ and $R+1$ both bad. Write $U=S_0+1$ and put
\[
 J=(1+1/T)S_1+\lambda(S_2-\epsilon S_0).
\]
The combination $J$ gives the slope of $U$ between consecutive samples, to within $o(1)$ in the variable $T$. A subscript $m$ on $U,J,D$ or the moment matrix means evaluation at $T=\log m$.

\begin{prop}[Length, orientation and endpoint values]\label{pr:complete}
Fix $n$ with $\sigma=\sigma_n\ge0$. Take the leading $z=a+i\gamma$ of Corollary~\ref{cor:gaussruns} with $\gamma>0$. Put
\[
 r_*=1+2\lambda a,\quad \omega=r_*\gamma,\quad
 A(T)=T^a e^{\sigma T},\quad C_*=2\ord_{1/2+z}(\zeta_W)|1/2-z|.
\]
Every sufficiently late good integer belongs to a complete run, and each sufficiently late block $[M,64M]$ contains one. On such runs with $L\to\infty$ let
\[
 h=\log(R/L),\qquad \eta=\operatorname{sgn}(U_R-U_L).
\]
Then $R>L$, $\eta=\pm1$ and $h\sim1/(C_*\omega A(\log L))$. Uniformly for $L\le m\le R$, with $x=\log(m/L)/h$,
\begin{equation}\label{eq:runmatrix}
 h\begin{pmatrix}S_0&S_1\\S_1&S_2\end{pmatrix}_{\!m}
 =\frac{\eta}{r_*}\begin{pmatrix}0&1\\1&2a\end{pmatrix}+o(1),
 \qquad h^2D_m=-r_*^{-2}+o(1),
\end{equation}
\begin{equation}\label{eq:runvalues}
 \begin{aligned}
 J_m&=\eta\{h^{-1}+\sigma(2x-1)\}+o(1),\\
 U_m&=\eta\{x-1/2+\sigma h x(x-1)\}+o(h).
 \end{aligned}
\end{equation}
\end{prop}

\begin{proof}
For $k=0,1,2$ let
\[
 H_k(T)=-\sum_{\rho}(1/2-z_\rho)z_\rho^k e^{z_\rho d+tz_\rho^2},
 \qquad z_\rho=\rho-1/2,\qquad H=H_0 .
\]
By \eqref{eq:gaussexp},
\[
 U=H+o(1),\quad S_1=H_1+o(\sqrt\epsilon),\quad
 S_2-\epsilon S_0=H_2+o(\epsilon),\quad J=H'+o(\sqrt\epsilon),
\]
where $H'=(1+1/T)H_1+\lambda H_2$. The leading term of $H_k$ is $\Re(z^k B)$, where
\[
 B=-2\ord_{1/2+z}(\zeta_W)(1/2-z)e^{(\sigma+i\omega)T}T^z .
\]
As in Corollary~\ref{cor:gaussruns}, each differentiation costs $O_n(1+|\Im z_\rho|^2)$ in the Gaussian tail. Thus the remainder and its first two derivatives are $o(A)$. In particular
\begin{equation}\label{eq:runode}
 H''=2\sigma H'-(\sigma^2+\omega^2)H+o(A).
\end{equation}

The error $o(1)$ in $U$ alone could conceal gaps near the endpoints. For $\delta=\log(1+1/m)$ I compare adjacent prime sums directly and obtain
\begin{equation}\label{eq:runstep}
                   U_{m+1}-U_m=\delta(J_m+o(1)).
\end{equation}
Indeed on the common set of primes $x_p=O_n(1)$. The ratio of the new $c_p$ to the old, and the new coordinate, are respectively
\[
 1+\delta\{(1+1/T)x_p+\lambda(x_p^2-\epsilon)\}+O_n(\delta^2),
 \qquad x_p-\delta\epsilon(1+1/T+2\lambda x_p)+O_n(\delta^2).
\]
Multiplying the new weight by $1/2$ minus the new coordinate gives the summand of $J$ at first order. Summing the remainder over integers up to $e^{3T/2+O(\delta)}$ costs $O_n(\delta^2(1+T)e^{3T/4})=o(\delta)$. At primes entering or leaving the sum, $|\log p-d|\ge T/2-O(\log T)$. Their combined cost, including terms of $J$, is at most $\exp((3/4-1/(16\lambda)+o(1))T)=o(\delta)$.

The argument of $B$ increases at speed $\omega+\gamma/T$. In small fixed neighborhoods of the zeros of its cosine, $H'$ has constant sign and size $\asymp_n A$. At the two ends $U$ has opposite signs and size $\asymp_n A$, and between neighborhoods $|U|\gg_n A$. By \eqref{eq:runstep} the sampled values in each neighborhood are strictly monotone with steps $O_n(A/m)=o(1)$. Thus each crossing gives one complete run. The spacing argument of Corollary~\ref{cor:gaussruns} places a whole crossing in every late block.

Put $A_L=A(\log L)$. The two bad neighbors give $U_L=-\eta/2+O_n(A_L/L)$ and $U_R=\eta/2+O_n(A_L/L)$. Summing \eqref{eq:runstep} gives $h\asymp_n1/A_L$, hence $A\sim A_L$ on the run. Between adjacent samples $H$ changes by $O_n(A_L/L)$, so $H=O(1)$ throughout. Therefore $\Re B=o(A)$ and $H'\sim\eta C_*\omega A_L$. This proves the formula for $h$. Since $z^2=2az-|z|^2$, one has $H_2=2aH_1+o(A)$ and $H'=r_*H_1+o(A)$ here. This proves \eqref{eq:runmatrix}.

Finally $A_L/L=o(h)$ since $2\sigma<1$. Sum \eqref{eq:runstep} from $L$ to $m$, replacing $J$ by $H'$. The total error is $o(h)$, including a Riemann sum error $O_n(A_Lh/L)$ by \eqref{eq:runode}. Thus
\[
              U_m-U_L=\int_{\log L}^{\log m} H'(v)\,dv+o(h).
\]
At $m=R$ this fixes the mean of $H'$ at $\eta/h+o(1)$. By \eqref{eq:runode}, $H''=2\sigma\eta/h+o(1/h)$ uniformly. Integration with this mean gives the formula for $J_m$. A second integration gives \eqref{eq:runvalues}.
\end{proof}

\paragraph{Recovery of the leading zero.}
At the right endpoint $\eta J_R-h^{-1}\to\sigma$ and $S_2/(2S_1)\to a$, so $\gamma^2=a^2+(a-\sigma)/\lambda$. At the nearest integer to $\sqrt{LR}$ one has $-4\eta U_m/h\to\sigma$, since rounding changes $x$ by $O(1/(Lh))=o(h)$. The first subtraction needs absolute errors $o(1)$ in $J_R$ and $o(h^2)$ in $h$.

Even the endpoints of consecutive complete runs suffice. Their phases differ by $\pi+o(1)$, so $\log(L_{i+1}/L_i)\to\pi/\omega$. The length formula then gives $\log(h_i/h_{i+1})\to\sigma\pi/\omega$. The root of $z+\lambda z^2=\sigma+i\omega$ with positive real part is unique.

\paragraph{Simultaneous bounds.}
On every sufficiently late complete run $S_1$ and $S_2$ have sign $\eta$ and both diverge in magnitude by \eqref{eq:runmatrix}. The signs alternate between runs since consecutive cosine zeros have opposite slopes. Consequently $\alpha=0$ if and only if, for infinitely many fixed $n$, arbitrarily large good integers satisfy both $S_1\le1$ and $-S_2\le1$. For $\sigma_n<0$ all three tests eventually hold by \eqref{eq:gaussexp}. For $\sigma_n\ge0$ either additional bound alone holds on alternate runs, but they never hold together on a sufficiently late run. Now use $\sigma_n\to\alpha$ and the strict negativity of each $\sigma_n$ on the line.

For fixed $b,c>0$ and $\sigma_n\ge0$ the exact joint threshold is
\begin{equation}\label{eq:runellipse}
 \lim_{M\to\infty}\min_{M\le m\le64M}
 \frac{\max(|U_m|/b,|S_1|/c)}{A(\log m)}
 =\frac{C_*\gamma}{\sqrt{\gamma^2 b^2+(c+ab)^2}},
 \qquad T=\log m.
\end{equation}
Indeed the normalized pair $(u,v)=(U_m,S_1)/A(\log m)$ differs by $o(1)$ from $(\Re B,\Re(zB))/A$, which traces the ellipse $\gamma^2u^2+(v-au)^2=C_*^2\gamma^2$. On $|u|\le b$, $|v|\le c$ the quadratic is largest at $(b,-c)$ and its negative. Dilate this box until it meets the ellipse. Every phase modulo $\pi$ is approached on every late block since the phase sweep exceeds $\pi$ and the mesh tends to zero. This gives both bounds in \eqref{eq:runellipse}.

\paragraph{The same inequality at two prescribed scales.}
The first sum alone suffices at two prescribed scales. For infinitely many fixed $n$, require arbitrarily large $m$ for which both $m$ and
$k=\lceil m\exp(1/(4\sqrt n))\rceil$ are good. On the line every sufficiently large $m$ works for each fixed $n$. If $\sigma_n\ge0$, then $\gamma^2\le a/\lambda+a^2<64n+1/4$ and $0<\omega<9\sqrt n$. Thus the two phases differ by $\omega/(4\sqrt n)+o(1)$ with limit strictly between zero and $\pi$. Their cosines cannot both tend to zero, as the two inequalities and $A\to\infty$ require. Since $\sigma_n\to\alpha$, the two-scale condition is equivalent to $\alpha=0$.

\subsection{The frequency of an upper bound for one split-prime sum}\label{ss:frequency}

Proposition~\ref{pr:weights} tests three sums at the same scale. I now retain only the first and count how often its upper bound holds. I use $T=j^{3/2}$ to avoid imposing any nonresonance condition on the ordinates of the zeros.

\begin{theorem}[The harmonic excess for one prime sum]\label{th:frequency}
Fix a positive integer $n$, and take $T=j^{3/2}$, $t=T/(128n)$, $d=T+\log T$. Let $I_j$ be the indicator of
\begin{equation}\label{eq:frequency}
             6\sum_{p\in\mathcal P_T}(\log p)\,g_t(\log p-d+t)\le e^d .
\end{equation}
Put $E_n(N)=\sum_{j=1}^N(I_j-1/2)/j$. If $\sigma_n<0$, all sufficiently late tests pass and $E_n(N)=\tfrac12\log N+O_n(1)$. If $\sigma_n\ge0$, then for some $\delta_n>0$
\[
       \sum_{j\le N}I_j=N/2+O_n(N^{1-\delta_n}),
       \qquad E_n(N)\ \text{has a finite limit}.
\]
Thus $\alpha=0$ if and only if $E_n(N)$ is unbounded above in $N$ for infinitely many fixed $n$.
\end{theorem}

\begin{proof}
Multiply the left side of \eqref{eq:frequency} minus the right by $e^{-d/2+t/4}$. If $\sigma_n<0$ the zero sum in the proof of Proposition~\ref{pr:weights} decays exponentially up to powers of $T$, leaving the limit $-2$. Otherwise use the leading $z=a+i\gamma$, $\omega$ and $A$ of Proposition~\ref{pr:complete}. After division by $2\ord_{1/2+z}(\zeta_W) A(T)$ the result is
\begin{equation}\label{eq:sparsephase}
       -\cos\phi_j+O_n(j^{-\nu_n}),\qquad
       \phi_j=\omega j^{3/2}+\tfrac32\gamma\log j
\end{equation}
for some $\nu_n>0$. Indeed the other maximizers apart from the conjugate have a strictly smaller power of $T$, the lower rates have an exponential gap, and even at $\sigma_n=0$ bounded errors gain $T^{-a}$.

I give the discrepancy estimate for any arc of the circle, including arcs that shrink with $N$. On $[N,2N]$ put $f(x)=k\phi_x/(2\pi)$ for $1\le k\le N^{1/6}$, continuing the formula to real $x$. For large $N$,
$f''(x)\asymp_n D_k=kN^{-1/2}$. Remove the pieces where $f'$ is within $\sqrt{D_k}$ of an integer. There are $O_n(ND_k+1)$ pieces and each has length $O_n(1/\sqrt{D_k})$. On a remaining interval the sum of $e^{2\pi i f(j)}$ is $O_n(1/\sqrt{D_k})$. In fact discard an endpoint if necessary and telescope the differences of successive exponentials against
\[
                 \big(e^{2\pi i(f(j+1)-f(j))}-1\big)^{-1}.
\]
The increments are monotone and remain between two consecutive integers at distance at least $\sqrt{D_k}$ from both. For increment $v$ the reciprocal equals $-1/2-(i/2)\cot(\pi v)$. Its supremum and total variation are $O(1/\sqrt{D_k})$. Summing over the pieces gives
\[
 \left|\sum_{j\in I}e^{ik\phi_j}\right|\ll_n N\sqrt{D_k}+1/\sqrt{D_k}
                  \qquad (I\subset[N,2N]\ \text{an interval}).
\]

Measure arcs in turns. Enlarge and contract the arc by $\eta=N^{-1/12}$ at both ends, using the whole or empty circle if needed. Convolve their indicators with the Fej\'er kernel
\[
 K_H(x)=\frac1H\left(\frac{\sin\pi Hx}{\sin\pi x}\right)^2,
                 \qquad H=\lfloor N^{1/6}\rfloor.
\]
By the geometric sum formula its integral is one and its Fourier coefficients vanish at $|k|\ge H$. Its mass outside distance $\eta$ of the origin is $O(1/(H\eta))$ by the sine bound. Adding that mass to the first convolution and subtracting it from the second gives upper and lower bounds for the original indicator. The nonconstant Fourier coefficients are $O(1/|k|)$ by direct integration of the arc. Hence the difference between the count and the arc fraction times the sample size is
\[
 \ll_n N\eta+N/(H\eta)+N^{3/4}\sqrt H+N^{1/4}\ll_n N^{11/12}.
\]
The condition in \eqref{eq:frequency} selects a semicircle by \eqref{eq:sparsephase} up to arcs of length $O_n(N^{-\nu_n})$ at its two ends. The estimate applies also to those arcs. Sum over dyadic intervals with $\delta_n=\min(1/12,\nu_n)$. Partial summation gives the convergence of $E_n$. The equivalence follows as in the simultaneous test after Proposition~\ref{pr:complete}.
\end{proof}

\begin{corollary}[Two nonnegative weights on the same primes]\label{cor:twoGauss}
Let $I_j^*$ indicate simultaneous success in \eqref{eq:frequency} and in
\begin{equation}\label{eq:twogauss}
 6\sum_{p\in\mathcal P_T}(\log p)\,g_t(\log p-d+t)
             (e^{t x_p^2/2}-1)
 \le e^d(\sqrt2\,e^{t/4}-1),\qquad x_p=\frac{\log p-d}{2t}.
\end{equation}
For $\sigma_n<0$ both hold eventually. For $\sigma_n\ge0$ one has
$\sum_{j\le N}I_j^*\ll_n N^{1-\delta_n}$ for some $\delta_n>0$.
In particular $\alpha=0$ if and only if $\sum_j I_j^*/j$ diverges for infinitely many fixed $n$.
\end{corollary}
\begin{proof}
Let $R_t$ denote the normalized difference in the proof of Theorem~\ref{th:frequency}. For $y=\log p-d$ one has the exact identity
\[
 g_t(y+t)e^{y^2/(8t)}=\sqrt2\,e^{t/4}g_{2t}(y+2t).
\]
Thus the difference in \eqref{eq:twogauss}, multiplied by $e^{-d/2+t/4}$, is $\sqrt2 R_{2t}-R_t$ with the same prime set. The proof of Lemma~\ref{le:gauss} still applies at $2t\le T/64$, since the upper cutoff exponent divided by $T$ is at most $3/4-64/32+o(1)$.

Every $z=a+i\gamma$ in the zero sum satisfies $\gamma^2-a^2\ge c_W>0$. Off the line use $\gamma^2>3/4$, and on the line use the positive minimum ordinate in absolute value. Doubling $t$ thus reduces every exponential rate by at least $\lambda c_W$. If $\sigma_n<0$, the two normalized differences tend to $-2$ and $-2(\sqrt2-1)$. Otherwise
\[
 R_{2t}=O_n(1+T^{1/2}e^{(\sigma_n-\lambda c_W)T})
\]
by the Gaussian tail estimate. After division by $A(T)$ this is $O_n(j^{-\nu})$ for some $\nu>0$, even if $\sigma_n=0$, since $a>0$ for the leading zero. Simultaneous success requires $\sqrt2 R_{2t}\le R_t\le0$, forcing $|\cos\phi_j|\ll_n j^{-\min(\nu,\nu_n)}$ by \eqref{eq:sparsephase}. The arc estimate gives the asserted count, and partial summation gives convergence in this case.
\end{proof}
The arithmetic question is whether the simultaneous successes carry infinite harmonic weight for the required indices. For the first test alone Theorem~\ref{th:frequency} already guarantees lower density at least one half.

\subsection{A fixed Gaussian and positive quadrature}\label{ss:quadrature}

In \eqref{eq:prime3} the Gaussian variance increases with $T$. For fixed variance I instead vary the centers. The sample points below depend on the three theta kernels of Section~\ref{sec:two}, independently of the unknown zeros.

\begin{theorem}[A positive quadrature for the split-prime sum]\label{th:quadrature}
Set $L=2\log T$ and define on $[-L,L]$
\[
 A_T(v)=6\!\!\sum_{\substack{p\in\mathcal P,\ p>K\\|\log p-T|\le8\sqrt T}}
       \frac{\log p}{\sqrt p}\,g_4(T+v-\log p)-e^{1+(T+v)/2}.
\]
For any fixed $c_0>0$, take the $n=\lceil c_0 T/\log T\rceil$ Gaussian quadrature nodes $v_i$ and weights $\omega_i$ of the probability measure proportional to $\mathcal K(v)\,dv$ on that interval. Then
\begin{equation}\label{eq:quad}
 P_T=\sum_i\omega_i(A_T(v_i))_+,\qquad
 \lim_{T\to\infty}\frac{\log(1+P_T)}T=\alpha.
\end{equation}
If $\alpha=0$, then $\limsup_T\max_{|v|\le L} A_T(v)<-0.33$.
\end{theorem}
\begin{proof}
The same contour with $t=4$ gives uniformly
\[
 A_T(v)=-2-\sum_\rho e^{4z^2+z(T+v)}+o(1).
\]
For the fixed Gaussian, first truncate at a fixed distance from the center. Partial summation using \eqref{eq:pit} gives the square density two there. The bounded mass per unit interval makes the omitted square tails uniformly small as this distance increases. For first powers outside the stated cutoff sum the bounds $O(e^{u/2})$ per unit log interval against the Gaussian. Completing the square gives $O(e^{-2T})$ for large $T$. Higher powers and the finitely many omitted primes contribute $o(1)$ as in Lemma~\ref{le:gauss}, by summability and translation. If $\alpha=0$ then
$e^{-4\gamma^2}\le(1+4\gamma^2)^{-1}\le D_{\log4}(i\gamma)$. Lemma~\ref{le:abs} proves the strict margin.

Suppose $\alpha>0$. Put $F(u)=-\sum_{\Re z>0}e^{4z^2+zu}$, so $A_T(v)=F(T+v)+O(1)$ and each has modulus at most $e^{\alpha T+o(T)}$. Write $I_T$ for integration against the probability measure in the theorem. The two convolutions in Lemma~\ref{le:blocks} give a fixed $\delta>0$ with
\[
 |I_T F(T+\cdot)|\ll e^{(\alpha-\delta)T},\qquad
 I_T |F(T+\cdot)|\gg_{z_*}e^{T\Re z_*}\quad(\Re z_*>\alpha-\delta).
\]
Indeed the full first integral vanishes. In the second use $H_*(-v)$ from that lemma, dominated by a constant times $\mathcal K(v)$, to retain only $z_*$. Both truncation errors are $O_*(e^{(\alpha-\delta)T})$ by \eqref{eq:tail} and $e^{L/2}=T$. The normalizing mass tends to a finite positive constant.

On the complex circle $|v|=\sqrt n$ one has $|F(T+v)|\ll e^{\alpha T+\sqrt n/2+n/8}$ by $-4\gamma^2+\sqrt n|\gamma|\le-2\gamma^2+n/8$. For the real Taylor polynomial $p$ of degree $n-1$, the Cauchy remainder multiplies this bound by $(L/\sqrt n)^n/(1-L/\sqrt n)$. Thus $p$ approximates both $F(T+\cdot)$ and $A_T$ on the interval with error $O(e^{(\alpha-\kappa)T})$, where $\kappa=\min(\delta,c_0/3,\alpha/2)$. Indeed $n\log(L/\sqrt n)=(-c_0/2+o(1))T$.

The quadrature is positive and integrates $p$ and $p^2$ exactly. To see this, the monic orthogonal polynomial of degree $n$ has $n$ interior sign changes by testing against the product of its sign-change factors. Divide any polynomial of degree at most $2n-1$ by this polynomial and interpolate the remainder at the roots. Integrating the squares of the Lagrange polynomials proves positivity. For $0<\eta<\kappa/3$ and $\Re z_*>\alpha-\eta$,
\[
 \begin{aligned}
 e^{2(\alpha-\eta)T}&\ll (I_T|p|)^2\le I_T p^2\\
 &\le\|p\|_\infty\left(2\sum_i\omega_i(p(v_i))_+-I_Tp\right)\\
 &\le e^{\alpha T+o(T)}\left(2P_T+O(e^{(\alpha-\kappa)T})\right).
 \end{aligned}
\]
Let $\eta$ tend to zero. This proves \eqref{eq:quad}. The second moment is needed because the positive part of $p$ need not be a polynomial.
\end{proof}

\paragraph{The signed quadrature mean.}
For $c_0>1/2$ I get the unconditional relation
\[
                   \sum_i\omega_i A_T(v_i)=-2+o(1).
\]
Apply the circle estimate to the full Gaussian zero sum, using degree $2n-1$ and radius $\sqrt{2n}$. The error is $\exp((\alpha-c_0+o(1))T)=o(1)$. The full convolution with $\mathcal K$ annihilates every zero term by Section~\ref{sec:two}. The tails beyond $2\log T$ cost at most $\exp((1/2-2\pi/\sqrt{23}+o(1))T)$ by \eqref{eq:tail}. Quadrature integrates the polynomial exactly. Only the contribution of the omitted squares remains.

Thus at least one node has a negative value for every sufficiently large $T$ in this range of $c_0$. In \eqref{eq:quad} the positive part must be taken before summation. Subexponential growth of $P_T$ on any unbounded sequence would suffice. The saving in this formulation concerns the number of centers. At each center the full sum over the indicated primes is still required.

\subsection{A direct estimate from one fixed interval width}\label{ss:transfer}

I return to the first-power tent $A_b$ in \eqref{eq:center}. Fix $b=1/10$ and $K\ge23$. The arithmetic estimate I need is
\begin{equation}\label{eq:unit}
 \int_X^{X+1}(A_b(u))_+\,du\ll_\eta e^{\eta X}
                \qquad(X\ge0,\ \eta>0).
\end{equation}
Take the positive part after summing the primes. This is the first-power hypothesis of Proposition~\ref{pr:laplist}. Indeed \eqref{eq:allpowers} restricted to $j=1$ is $A_b(u)-c_b(2+e^{-u/2})$. Finiteness of the integral of $(A_b)_+$ with weight $e^{-\eta u}$ bounds each unit interval separately. Conversely sum \eqref{eq:unit} with $\eta/2$ in place of $\eta$ against that weight. Theorem~\ref{th:trim} reduces the open estimate \eqref{eq:unit} to interval minima.

\begin{prop}[From the tent to four moments]\label{pr:transfer}
Assume \eqref{eq:unit}. For each fixed positive integer $n$ there exists $c_n>0$ such that, as $T\to\infty$,
\begin{equation}\label{eq:matrixexp}
 \begin{pmatrix}S_0&S_1/\sqrt\epsilon\\ S_1/\sqrt\epsilon&S_2/\epsilon\end{pmatrix}
 =-I_2+O_n(e^{-c_nT}),\qquad
 \Delta_n(T)=\frac{8\pi}{9}t^4e^{d-t/2}(1+O_n(e^{-c_nT})).
\end{equation}
The omitted squares alone contribute $I_2+O(e^{-cT/n})$ before subtraction, for some $c>0$ uniformly on $1\le n\le\log T$. This last estimate is unconditional.
\end{prop}

\begin{proof}
I give the transfer directly, without summing over nontrivial zeros. For $k=0,1,2$ put
\[
 f_k(x)=(x/\sqrt\epsilon)^k,\quad
 \phi_k(y)=g_t(y)\mathcal Df_k(y/(2t)),\qquad
 \Psi_k(s)=e^{-ts^2}\int_\R\phi_k(y)e^{sy}\,dy
       =(1/2-s)\mathbb E_s f_k .
\]
Thus $\Psi_k$ is a polynomial in $\sqrt t\,s$ of degree at most three with bounded coefficients for $t\ge1$. The entries of the scaled matrix are the sums of $6(\log p)\phi_k(\log p-d)/\sqrt p$ over $\mathcal P_T$. Write $\LL_Z=-Z'/Z$.

\paragraph{The omitted squares.}
Put $B_2^*(s)=6\sum_{p>K,\ g_p^2=e}(\log p)p^{-1-2s}$ for $\Re s>0$. For $p\ne23$,
\[
 6\,\ind_{g_p^2=e}=6\,\ind_{g_p=e}+3(1-\chi(p)).
\]
Hence $B_2^*(s)$ differs from
$(\LL_{\zeta_W}+3\LL_\zeta-3\LL_{L(\cdot,\chi)})(1+2s)$
by a function holomorphic on $\Re s>-1/4$. Only higher powers and finitely many excluded primes enter the difference. The transforms for $L(\cdot,\chi)$ and $D_3$ in Section~\ref{sec:two} are positive at one. By \eqref{eq:Fc}, $B_2^*$ has principal part $(1+3)/(2s)=2/s$ at zero.

The square sum is the integral of
\[
            B_2^*(s)e^{ds+ts^2}\Psi_k(s)\,\frac{ds}{2\pi i}
\]
on $\Re s=1/T$. There $|B_2^*(s)|\le B_2^*(1/T)\ll T$. Fix $r>0$ small enough that $B_2^*(s)-2/s$ is holomorphic on $|s|\le2r$. Keep the tails $|\Im s|\ge r$ on their original line and move the central segment to $-\delta$ with $0<\delta<\min(r/2,1/2)$. On the horizontal sides $\Re(ds+ts^2)\le O(1)-3tr^2/4$, and on the new vertical segment it is at most $-\delta d+t\delta^2$. The original tails have Gaussian decay. All these errors are $O(e^{-cT/n})$ after absorbing powers of $T$, even for $n\le\log T$. The residues $2\Psi_k(0)$ are $1,0,1$, proving the unconditional assertion.

\paragraph{The passage from one sign to both.}
Put
\[
 \mu=\sum_{\ell\ge2}\frac{\Lambda_W(\ell)}{\sqrt\ell}\delta_{\log\ell}
                 -e^{u/2}\,du,\qquad F=H_b*\mu .
\]
By \eqref{eq:D}, $F=6A_b+O(1)$. Indeed Chebyshev bounds the square mass in each unit interval, the higher powers have summable mass and the finitely many excluded primes have summable mass as well. Write $K_4$ for $k_0*k_1*k_2*k_2$ normalized to integral one. The second copy of $k_2$ corresponds to the square of $D_3$ in \eqref{eq:Fc}. The transforms in Section~\ref{sec:two} and gamma duplication give, with $s=1/2+z$,
\[
 \mathcal BK_4(z)=c_*s(s-1)B_W^s\Gamma(s)^3\zeta_W(s),\qquad
 B_W=23^{3/2}/(2\pi)^3,\qquad c_*>0.
\]
The kernel is strictly positive. It and its first derivative decay faster than every exponential by the theta series and evenness.

On $\Re s>1$ differentiate the product and solve for $\mathcal BK_4(z)\LL_{\zeta_W}(s)$. Invert and then subtract the density. This gives
\begin{align*}
 (K_4*\mu)(u)={}&(u+\log B_W-3\gamma_{\rm E})K_4(u)
 +\int_0^\infty e^{-v/2}K_4(u-v)\,dv\\
 &-e^{u/2}\int_u^\infty e^{-v/2}K_4(v)\,dv\\
 &+3\int_0^\infty
      \frac{e^{-v}K_4(u)-e^{-v/2}K_4(u-v)}{1-e^{-v}}\,dv .
\end{align*}
Indeed $-(\mathcal BK_4)'$ gives $uK_4$. The term $1/(s-1)$ gives $e^{u/2}\int_{-\infty}^u e^{-v/2}K_4(v)\,dv$ before subtracting $e^{u/2}\mathcal BK_4(1/2)$. The last integral uses the digamma formula in Lemma~\ref{le:abs}, with the same justification for interchange. In both the sup norm and $L^1(e^{|u|/4}du)$ its numerator is $O(v)$ as $v\downarrow0$ by the derivative bound, and $O(e^{-v/4})$ for $v\ge1$ by translation. The first two integrals are convolutions with one-sided exponentials of rate $1/2$. Thus $K_4*\mu$ is bounded and integrable with weight $e^{|u|/4}$.

All these convolutions converge absolutely by the kernel decay. By \eqref{eq:unit} and summation over unit intervals, $K_4*F_+\ll_\eta e^{\eta|u|}$, since on the far left $F$ is just the negative density term. Now $K_4*F_-=K_4*F_+-H_b*(K_4*\mu)$. The positive minimum of $K_4$ on $[-1,1]$ gives
\begin{equation}\label{eq:abstent}
                 \int_X^{X+1}|F(u)|\,du\ll_\eta e^{\eta|X|}.
\end{equation}

\paragraph{A finite convolution identity.}
Write $\phi(y)=\phi_k(-y)$, so $(\mu*\phi)(d)$ gives the sum over all powers. The density integrates to zero since $\Psi_k(1/2)=0$. Put
\[
 R=K_4*\mu,\quad k_*=K_4*K_4,\quad L=\delta_0-k_*,
 \quad J=\lfloor\kappa t\rfloor,\quad \psi=L^{*J}*\phi
\]
with $\kappa>0$ small. Telescoping gives
\begin{equation}\label{eq:telescoping}
 \mu*\phi=R*K_4*\sum_{\ell=0}^{J-1}L^{*\ell}*\phi+\mu*\psi .
\end{equation}
Only the last term will need \eqref{eq:abstent}. At fixed $t$ the factors $K_4,L,\phi$ have all exponential moments. The Gaussian bound for $\phi$ and the growth of $|\mu|$ on unit intervals justify the rearrangement by absolute convergence.

For $B>0$ write $M_B=\int_\R e^{B|v|}k_*(v)\,dv$. Completing the square gives
\[
 \sup_y e^{B|y|}|\phi^{(i)}(y)|\ll_B(1+t)^{C_1}e^{B^2t}
                     \qquad(i=0,2,\ t\ge1)
\]
for an absolute $C_1$. Since $R$ has finite absolute moment with weight $e^{|u|/4}$, the first term of \eqref{eq:telescoping} at $d$ costs at most
\[
 O\big((1+t)^{C_1+1}e^{-d/4+t/16}(1+M_{1/4})^J\big).
\]
Take $\kappa\log(1+M_{1/4})<1/16$. This bound is exponentially small in $T$ without \eqref{eq:unit}.

The real Fourier multiplier $\widehat k_*(\xi)=\widehat K_4(\xi)^2$ lies in $[0,1]$ by evenness and normalization. For some $r_0>0$ it is at least $1/2$ on $|\xi|\le r_0$. Use the convention $e^{-i\xi y}$, so
$|\widehat\phi(\xi)|\ll(1+\sqrt t|\xi|)^3 e^{-t\xi^2}$. Inverting with the factor $(1-\widehat k_*)^J$ gives
$\|\psi^{(i)}\|_\infty\ll e^{-a_1t}$ for $i=0,2$ and some $a_1>0$. Use $2^{-J}$ on $[-r_0,r_0]$ and the Gaussian tail elsewhere. The estimate at $B=1$ also gives $|\psi^{(i)}(y)|\ll e^{A_1t-|y|}$ for some $A_1>0$. A geometric mean with sufficiently small weight on this last bound gives constants $a,b_0>0$ with
\[
                    |\psi(y)|+|\psi''(y)|\ll e^{-at-b_0|y|}.
\]

\paragraph{Inversion of the tent.}
Put $q=e^{-b/2}$, $\tau_b f(x)=f(x+b)$ and $m=\mu*\psi$. The derivative of $H_b$ has jumps $q,-(1+q^2),q$ at $-b,0,b$ and $H_b''=H_b/4$ elsewhere. Hence
\[
 (I-q\tau_b)(I-q\tau_{-b})m=F*(\psi/4-\psi'').
\]
For $0<\eta<\min(b_0,1/2)$ the right side is $O_\eta(e^{-at+\eta|x|})$ by \eqref{eq:abstent}. Invert each factor by a geometric series. Since $qe^{\eta b}<1$, this gives a continuous particular solution $p_t$ with the same bound. On each progression of step $b$ the homogeneous equation has the two roots $e^{\pm b/2}$. Solving for their coefficients from two successive values gives continuous $b$-periodic $P,Q$ with
\[
               m(x)-p_t(x)=e^{x/2}P(x)+e^{-x/2}Q(x).
\]
At fixed $t$, $\psi$ decays faster than every exponential. Thus $m(x)=O_t(e^{x/2})$ at $-\infty$, and $Q=0$.

Since $K_4*m=R*\psi$ is bounded at fixed $t$ and $K_4*p_t=O_{t,\eta}(e^{\eta|x|})$, the periodic function $\int_\R K_4(v)e^{-v/2}P(x-v)\,dv$ tends to zero at $+\infty$. It vanishes identically. The multiplier at frequency $\omega=2\pi j/b$ is $\mathcal BK_4(1/2+i\omega)$. At zero it is positive. For $\omega\ne0$, apply $3+4\cos u+\cos(2u)\ge0$ to the logarithm of the Euler product to obtain
\[
 \zeta_W(1+\sigma)^3
 |\zeta_W(1+\sigma+i\omega)|^4
 |\zeta_W(1+\sigma+2i\omega)|\ge1\qquad(\sigma>0).
\]
A zero at $1+i\omega$ would bound the product by $O_\omega(\sigma)$ as $\sigma\downarrow0$, since the pole at one is simple. Thus every multiplier is nonzero and Fourier uniqueness gives $P=0$.

Now choose $\eta$ also smaller than $a/(256n)$. Then $m(d)=p_t(d)\ll_\eta e^{-at+\eta d}$ is exponentially small in $T$ for this fixed $n$. This proves the same estimate for $(\mu*\phi)(d)$ by \eqref{eq:telescoping}. Powers $p^j$ with $j\ge3$ cost exponentially little since
\[
     \sum_p\sum_{j\ge3}(\log p)p^{-j(1/2-B)}<\infty\qquad(0<B<1/6).
\]
Apply the weighted supremum bound for $\phi$ to get $O_B((1+t)^{C_1}e^{-Bd+B^2t})$. The same bound applies to all powers of the finitely many excluded primes. First powers outside the cutoff cost exponentially little by the unit interval estimate in Lemma~\ref{le:gauss}. Subtracting the contribution of squares leaves $-I_2$ to the precision claimed. The scaled matrix on the left of \eqref{eq:matrixexp} has determinant $D/\epsilon$, so \eqref{eq:DDelta} gives \eqref{eq:matrixexp}.
\end{proof}

The choice of $\eta$ depends on $n$. A uniform version of this argument for growing $n$ would need control of the constant in \eqref{eq:unit} as $\eta$ decreases.

\clearpage
\subsubsection{Fourth-power samples of the split-prime tent}\label{sss:fourthtent}

I can replace the integral in \eqref{eq:unit} by a sum over fourth powers. Keep $b=1/10$, $r=e^{-b}$ and $K\ge23$. Write $E=6A_b$ and, for $X>0$, put
\[
 f(X)=\sqrt X\,E(\log X)
 =\sum_{\substack{p\in\mathcal P\\p>K}}\frac{6\log p}{p}
      \max\{0,\min(p-rX,X-rp)\}-b(1-r)X .
\]
The estimate \eqref{eq:unit} is equivalent to the bound
\[
                 \sum_{j=M}^{2M} E_+(4\log j)\ll_\varepsilon M^{1+\varepsilon}\qquad(M=1,2,\ldots,\ \varepsilon>0).
\]
The error bound below is unconditional. The estimate for the sum remains open.

For $0<A<C$ define
\[
 I_{A,C}(g)=\int_{A^2}^{C^2}\frac{g(X)}{X^{3/2}}\,dX,\qquad
 Q_{A,C}(g)=\frac{2(C-A)}{A+C}
       \left(\frac{g(A^2)}A+\frac{g(C^2)}C\right).
\]
Write $I_j,Q_j$ when $A=j^2$, $C=(j+1)^2$. I claim that
\[
        \sum_{j=M}^{2M-1}|I_j(g)-Q_j(g)|\ll 1
                      \qquad(g=f,\ f_+).
\]

\begin{proof}
The rule $Q$ integrates affine functions exactly. For a bend $h(X)=(X-u^2)_+$ with $A\le u\le C$, direct integration gives
\[
 0\le Q_{A,C}(h)-I_{A,C}(h)
 =\frac{4(C-u)(u-A)}{A+C}\le\frac{(C-A)^2}{A+C}.
\]
On the $j$th interval the last fraction is $2-1/(j^2+(j+1)^2)$. A convex piecewise affine function is an affine function plus bends weighted by its upward jumps in slope. Hence its total error is at most twice the increase in slope across the block. Bends at common endpoints cost zero.

Put $X_0=M^4$. Only primes $rX_0<p<16X_0/r$ can contribute on $[X_0,16X_0]$. For split primes above $K$ in this range put $a_p=6(\log p)/p$. Chebyshev gives $\sum a_p\ll1$. Each tent equals
\[
 (X-rp)_+-(1+r)(X-p)_++r(X-p/r)_+.
\]
Thus for $H=(1+r)\sum a_p(X-p)_+$ the functions $H$, $f+H$ and
$f_++H=\max\{f+H,H\}$ are convex with bounded slopes. Apply the slope bound to each and subtract to prove the claim. In particular only the bends of $H$ can increase the integral above the endpoint estimate. This gives
\[
 I_j(f_+)-Q_j(f_+)\le 2(1+r)\sum_{\substack{p\in\mathcal P,\ p>K\\ j^4<p<(j+1)^4}}a_p .
\]

Now $\sum I_j(f_+)=\int_{4\log M}^{4\log(2M)}E_+(u)\,du$, and the coefficient of each sample in $\sum Q_j(f_+)$ is comparable to $1/M$, including the two endpoints. Cover this log interval by three unit intervals in \eqref{eq:unit}, taking $\eta=\varepsilon/4$. Conversely, any unit interval in $[0,\infty)$ meets at most two such blocks with $M$ a power of two. Take $\varepsilon=4\eta$.
\end{proof}

\clearpage
\subsubsection{One sample per fourth-power interval with omissions}\label{sss:omitted}

For $X=Y^2$ put $R(Y)=f_+(Y^2)/Y=E_+(2\log Y)$. The interval $j^4\le X\le(j+1)^4$ becomes $J_j=[j^2,(j+1)^2]$.

\begin{theorem}\label{th:trim}
In each dyadic block $M\le j<2M$, $M$ a power of two, omit up to $\lfloor M^{1/3}\rfloor$ indices. For each retained $j$ choose any $Y_j\in J_j$. Then \eqref{eq:unit} holds if and only if some such choices on all sufficiently large blocks satisfy
\[
       \sum_{j\ {\rm retained}} R(Y_j)\ll_\varepsilon M^{1+\varepsilon}
                   \qquad(\varepsilon>0).
\]
Equivalently, take the minimum on each interval and discard the $\lfloor M^{1/3}\rfloor$ largest minima. If the estimate holds for these choices, it holds even for the sum of all the maxima.
\end{theorem}

\begin{proof}
Extend $H(X)=(1+r)\sum_{p\in\mathcal P,\ p>K}a_p(X-p)_+$ to all $X>0$. It has right derivative $q(X)=(1+r)\sum_{K<p\le X,\ p\in\mathcal P}a_p$. I first show that for $0<A\le Y\le C$,
\[
 R(Y)\le\max\{R(A),R(C)\}+\tfrac12(C-A)\big(q(C^2)-q(A^2)\big).
\]
For $A<C$ set $U=Y^2-A^2$, $V=C^2-Y^2$. The convex function $f_++H$ lies below its chord. Subtract $H(Y^2)$ using its supporting lines at $A^2,C^2$ with weights $V,U$ divided by $U+V$. This gives
\[
 (U+V)f_+(Y^2)\le V f_+(A^2)+U f_+(C^2)+UV\big(q(C^2)-q(A^2)\big).
\]
Concavity of the square root gives $VA+UC\le(U+V)Y$. Also
$UV=Y^2(C-A)^2-(Y^2-AC)^2$, so $2UV\le(U+V)\sqrt{UV}\le(U+V)Y(C-A)$. Divide by $(U+V)Y$ to get the stated inequality. Equality holds when $A=C$.

For now allow any set of at most $D$ omissions over $M/2\le j<4M$, where $1\le D\le M/4$ is an integer. Let $B$ be the sum of the retained values there. For $M\le j<2M$ with both neighbours retained, bracket $J_j$ by $Y_{j-1}$ and $Y_{j+1}$, even if $j$ itself is missing. The span is at most $6j+3$. Each reading occurs at most twice. The increases of $q$ telescope separately for even and odd $j$, with gaps only reducing the sum. Chebyshev gives $q((4M)^4)-q((M/2)^4)\ll1$. These maxima contribute at most $2B+O(M)$.

At most $2D$ indices remain since each omission affects only its two neighbours. For each remaining index, the next $2D$ intervals on each side contain at least $D$ retained readings. On each side choose one of size at most $B/D$. The sieve estimate in Section~\ref{sss:failure} bounds the maximum on $J_j$ by the larger of two readings within $L$ intervals on opposite sides, plus $O(L^2)$. With $L=2D$ each remaining maximum is at most $B/D+O(D^2)$. Thus
\[
             \sum_{j=M}^{2M-1}\max_{J_j}R\le 4B+O(M+D^3).
\]
For the three dyadic blocks in the theorem the omissions total at most $(2^{-1/3}+1+2^{1/3})M^{1/3}$. Thus $D=\lceil4M^{1/3}\rceil$ works for large $M$. By hypothesis $B\ll_\varepsilon M^{1+\varepsilon}$. Twice the sum of maxima bounds the fourth-power sum in Section~\ref{sss:fourthtent}, where dyadic blocks suffice. Conversely \eqref{eq:unit} gives the estimate at $Y_j=j^2$ without omissions.
\end{proof}

\clearpage
\subsubsection{High minima forced by failure of the integral bound}\label{sss:failure}

\paragraph{The sieve estimate.}
Take $M\le j<2M$ and $1\le L\le M/2$ integral. Choose $A$ in one of the $L$ intervals immediately to the left of $J_j$ and $C$ in one of the $L$ intervals immediately to its right. I claim that for an absolute constant $C_0$,
\[
                 \max_{J_j} R\le \max\{R(A),R(C)\}+C_0 L^2 .
\]
The chord inequality in Theorem~\ref{th:trim} reduces this to bounding the primes in $(A^2,C^2]$. Here $C-A\ll ML$, $A^2\asymp C^2\asymp M^4$ and $\ell=C^2-A^2\ll M^3L$.

Set $z=\lfloor\sqrt M\rfloor$ and write $\mu$ for the M\"obius function. Use the Selberg sieve with
\[
 G=\sum_{d\le z}\frac{\mu(d)^2}{\varphi(d)},\qquad
 \lambda_d=\frac dG\sum_{k\le z/d}\frac{\mu(k)\mu(kd)}{\varphi(kd)}
 \quad(1\le d\le z).
\]
Grouping the harmonic sum by $\rad n$ gives $\sum_{n\le z}1/n\le G$, since all integers with radical $d$ have reciprocal sum $1/\varphi(d)$ for squarefree $d$. Thus $G\gg\log M$. Also $\lambda_1=1$ and $|\lambda_d|\le d$. For $1\le t\le z$ finite M\"obius inversion gives
\[
 \sum_{\substack{d\le z\\t\mid d}}\frac{\lambda_d}{d}
 =\frac{\mu(t)}{G\varphi(t)},\qquad
 \sum_{d,e\le z}\frac{\lambda_d\lambda_e}{[d,e]}
 =\sum_{t\le z}\varphi(t)\left(\frac{\mu(t)}{G\varphi(t)}\right)^2=\frac1G.
\]
In the first sum put $m=kd$ and use $\sum_{t\mid d\mid m}\mu(m/d)=\ind_{m=t}$. The second uses $(d,e)=\sum_{t\mid d,\,t\mid e}\varphi(t)$ and $[d,e]=de/(d,e)$. Every prime in the interval exceeds $z$ for large $M$, so counting multiples of $[d,e]$ gives
\[
 \#\{A^2<p\le C^2\}
 \le\sum_{A^2<n\le C^2}\left(\sum_{\substack{d\le z\\d\mid n}}\lambda_d\right)^2
 =\frac{\ell}{G}+O(z^4)\ll\frac{M^3 L}{\log M}.
\]
The error is bounded by $(\sum_{d\le z}d)^2$. Since $a_p\ll(\log M)/M^4$, the increase of $q$ is $O(L/M)$, as required.

\begin{corollary}\label{cor:highcells}
If \eqref{eq:unit} fails, then for some $0<\delta<2$ and infinitely many dyadic $M$,
\[
 \#\{M/2\le j<4M:\ \min_{J_j} R>M^\delta/56\}
                        \gg M^{(1+\delta)/3}.
\]
For each such $M$, at least one $J_j$ with $M\le j<2M$ has maximum at least $M^\delta$. Every such $J_j$ has a run of $\gg M^{\delta/2}$ intervals immediately to its left or right on which $R$ stays at or above $M^\delta/2$.
\end{corollary}
\begin{proof}
By Section~\ref{sss:fourthtent}, failure forces $\sum_{j=M}^{2M-1}\max_{J_j}R\ge M^{1+\delta}$ along a dyadic subsequence for some $0<\delta<2$. Otherwise twice this sum would bound the endpoint sum by $O_\varepsilon(M^{1+\varepsilon})$ for every $\varepsilon>0$. Omit the $Z$ indices counted above and take the other minima. Then $4B\le4(7M/2)M^\delta/56=M^{1+\delta}/4$. For $D=\max(1,Z)\le M/4$ the bound in Theorem~\ref{th:trim} forces $D^3\gg M^{1+\delta}$. For larger $D$ the claim follows from $\delta<2$.

A maximum reaches $M^\delta$ by averaging. Take $L=\lfloor cM^{\delta/2}\rfloor\le M/2$ with $0<c<(2C_0)^{-1/2}$. Values below $M^\delta/2$ on both sides within $L$ intervals would give $\max_{J_j}R<M^\delta/2+C_0L^2<M^\delta$.
\end{proof}

\clearpage
\subsubsection{One binary comparison at each fourth power}\label{sss:bits}

For $j\ge1$ the largest power of two dividing $j$ determines both the threshold and the weight. I keep just one bit at $j^4$ and count it with that weight. Put
\[
 L(j)=2^{\nu_2(j)},\qquad d_j=L(j)^3\,\ind_{\{E(4\log j)>L(j)^2\}} .
\]
Keep the cutoff $K_0=K\ge23$ and $r=e^{-1/10}$. For primes $p>K_0$ with three roots of $x^3-x-1$ modulo $p$, the comparison $f(j^4)>j^2L(j)^2$ takes the form
\[
 \sum_{\substack{p\in\mathcal P\\ p>K_0}}
  \frac{6\log p}{p}\max\{0,\min(p-rj^4,j^4-rp)\}
       >\frac{1-r}{10}j^4+j^2L(j)^2 .
\]
Equality contributes zero. The bound on the weighted count below remains open.

\begin{theorem}[Weighted count at fourth powers]\label{th:bits}
The estimate \eqref{eq:unit} holds if and only if, for every $\varepsilon>0$ and all sufficiently large powers of two $M$,
\[
                         \sum_{M\le j<2M} d_j\ll_\varepsilon M^{1+\varepsilon}.
\]
\end{theorem}

\begin{proof}
Put $u_j=\max_{J_j}R$, $B=[M,2M)$ and $B^*=[M/2,4M)$. I prove
\[
 \sum_{j\in B}d_j\ll M+\sum_{j\in B^*}u_j,\qquad
 \sum_{j\in B}u_j\ll M+\sum_{j\in B^*}d_j .
\]
For $M^2/4\le A\le Y\le C\le16M^2$, $C-A\le10Mh$ and $1\le h\le M/2$, Section~\ref{sss:failure} gives
\[
 R(Y)\le\max\{R(A),R(C)\}+C_1 h^2 .
\]
Indeed $C^2-A^2\ll M^3h$ suffices for the sieve bound. This includes samples at shared endpoints.

Suppose $j\in B$ and $d_j>0$. Write $L=L(j)\le M$. Then $R(j^2)>L^2$. Fix $0<c<1/4$ with $C_1c^2<1/2$ and put $h=\lfloor cL\rfloor$. The terms with $L<2/c$ contribute $O(M)$ in total, so assume $h\ge cL/2\ge1$. On at least one side of $j^2$ all $h$ adjoining intervals have $R>L^2/2$ throughout. Otherwise two points with $R\le L^2/2$ would bracket $j^2$ within a span of $4jh\le8Mh$, a contradiction.

Distribute $L^3$ equally over those $h$ intervals. Each receives $O(L^2)$. For fixed $L$ the indices are odd multiples of $L$, spaced $2L$ apart, so these runs are disjoint. An interval $J_k$ receives contributions only for $L^2<2u_k$. Their sum over powers of two is $O(u_k)$. This proves the first bound.

Conversely take $j\in B$ and any power of two $L\le M/16$. Choose consecutive odd multiples $a,a+2L$ of $L$ with $a\le j<a+2L$. Both lie in $B^*$ and their squares bracket $J_j$, also when $a=j$. Their span is $4L(a+L)\le10ML$. Thus $u_j>C_2L^2$ with $C_2>1+C_1$ forces at least one of $d_a,d_{a+2L}$ to equal $L^3$.

For $X\asymp M^4$ only $rX<p<X/r$ contribute, so Chebyshev gives $f_+(X)\ll M^4$ and $u_j\ll M^2$. Enlarge $C_2$ so that $u_j\le4C_2(M/16)^2$. For $u_j>C_2$ take the largest allowed $L$ with $u_j>C_2L^2$. Then $u_j\le4C_2L^2$. Assign $u_j$ to an endpoint $k$ with $d_k=L^3$. Since $L=L(k)$, only the two adjacent gaps of $2L$ intervals each can use $k$. Its total is at most $16C_2d_k$. The maxima at most $C_2$ cost $O(M)$ in total. This proves the second bound. Theorem~\ref{th:trim} now gives the equivalence since $B^*$ consists of three dyadic blocks.
\end{proof}

\clearpage
\subsubsection{Two quadrature errors from one quaternion product}\label{sss:tenterrors}

On $[A^2,C^2]$ any strictly positive maximum of $f(X)/\sqrt X$ occurs at an endpoint or a split prime $p>K$. Indeed $f$ is convex on each piece cut out by these primes. If the maximum is $B>0$, then $f-B\sqrt X$ is strictly convex there and cannot attain zero in the interior. With $K=23$, only the tent at $59$ contributes on $[16,81]$. Both endpoint values are negative, but $f(59)>0$. The endpoint rule misses the entire positive integral.

To compute both errors, subdivide at the interior bends $rp,p,p/r$ and at each sign change on an affine piece. Both $f$ and $f_+$ are now affine on every segment $[u^2,v^2]$. For $g=f,f_+$ write $\Delta g=g(v^2)-g(u^2)$ on that segment. Since
\[
 Q_{u,v}(g)=2\left(\frac{g(u^2)}u-\frac{g(v^2)}v\right)+\frac{4\Delta g}{u+v},
\]
the endpoint terms telescope, giving
\[
 I_{A,C}(g)-Q_{A,C}(g)=\sum x\,\Delta g,\qquad x=\frac4{u+v}-\frac4{A+C}.
\]

I take the second axis from a fixed pair of my quaternion spire
$(P,Q)\mapsto(e^{LQ},e^{-LP})$. Let $d_0=\cos d_0$ in $(0,\pi/2)$, $\tau=\sin d_0$ and $L=e^{-\tau}\mathbf k$. For $P=e^{\tau+d_0\mathbf k}$ one has $L\bar P=\tau+d_0\mathbf k$ and $-LP=\tau-d_0\mathbf k$, so $(P,\bar P)$ is fixed. Conjugation by $P/|P|$ sends $\mathbf i$ to
$J=c\mathbf i+s\mathbf j$, where $c=\cos(2d_0)$ and $s=\sin(2d_0)>0$.

Start at zero in the basis $(\mathbf i,J,\mathbf k)$. In order of increasing $u$, move the first coordinate to $x$, then take the single step
\[
                        (\Delta f)J+(\Delta f_+)\mathbf k.
\]
Return the first coordinate to zero and then the other two together. Multiply $1+wV$ in traversal order over these steps $V$, with $w$ central and $w^3=0$. Write $(q_{\mathbf i},q_{\mathbf j},q_{\mathbf k})$ for the imaginary coordinates of the coefficient of $w^2$ in the usual orthonormal basis. Then
\[
 I_{A,C}(f)-Q_{A,C}(f)=\frac{q_{\mathbf k}}{2s},\qquad
 I_{A,C}(f_+)-Q_{A,C}(f_+)=\frac{-s q_{\mathbf j}-c q_{\mathbf i}}{2s}.
\]
Indeed the imaginary vector is the sum of the cross products of each starting position with its step. For either ordinate $y$, closure gives $\sum(x\Delta y-y\Delta x)=2\sum x\Delta y$ since $\Delta x\,\Delta y=0$. The closing steps add nothing to $\sum x\Delta y$. These two sums enter along $\mathbf i\times J=s\mathbf k$ and $\mathbf i\times\mathbf k=-\mathbf j$. The remaining term is parallel to $J\times\mathbf k=s\mathbf i-c\mathbf j$ and drops out of both projections.

\paragraph{Opposite corrections on $[256,625]$.}
For $K=23$ the contributing primes are $271$, $307$, $317$, $347$, $449$, $463$, $593$, $599$ and $607$. The $23$ interior bends and seven interior roots give
\[
 -.0095<I_4(f)-Q_4(f)<-.0094,\qquad
 .0187<I_4(f_+)-Q_4(f_+)<.0188 .
\]
The endpoint rule overestimates the signed integral and underestimates the positive area. To reproduce both examples, test primes $23<p<10C^2/9$ for three roots of $x^3-x-1$ modulo $p$. Keep those with $rp<C^2$ and $p/r>A^2$. Insert a root between opposite signs by linear interpolation and sum $Q_{u,v}$. I rounded outwards to multiples of $10^{-44}$, using integer square roots and Taylor sums of degrees $30$ and $31$ for $r$. Reduce logarithms by powers of two to $1\le y\le2$. For $z=(y-1)/(y+1)$ use $2\sum_{k=0}^{47}z^{2k+1}/(2k+1)$ with remainder at most $2z^{97}/(97(1-z^2))$.

\clearpage
\subsubsection{An upper estimate without locating the zeros of the prime sum}\label{sss:crossings}

The bends of $f$ are known as soon as the primes are given. Its zeros depend on the sum of all the tents. I retain the bends and allow any of the zeros to be omitted. On $[j^4,(j+1)^4]$ write $X_i$ for the retained points in increasing order, including the endpoints, and put $f_i=f(X_i)$.

\begin{prop}[Omission of sign changes]\label{pr:crossings}
Form the product of Section~\ref{sss:tenterrors} on these points. Put
\[
 \widehat P_j=-\frac{s q_{\mathbf j}+c q_{\mathbf i}}{2s},\quad
 P_j=I_j(f_+)-Q_j(f_+),\quad
 D_j=\sum_i(-f_i f_{i+1})_+ .
\]
For $j\ge2$,
\[
 0\le\widehat P_j-P_j\le R_j:=\frac{4\sqrt{D_j}}{(j+1)^4-j^4},
 \qquad \sum_{j=M}^{2M-1} R_j\ll 1\quad(M\ge2).
\]
The local constant is sharp for piecewise affine functions.
\end{prop}
\begin{proof}
The product integrates the chord of $f_+$ on each piece. This chord majorizes $f_+$ by convexity. On $[a^2,b^2]$ a crossing at $u^2$ of slope $g$ contributes
\[
 \frac{4|g|(b-u)(u-a)}{a+b}
 \le B(a,b)\sqrt{-f(a^2)f(b^2)},\qquad
 B(a,b)=\frac4{a+b}\frac{\sqrt b-\sqrt a}{\sqrt b+\sqrt a}.
\]
The left side is the hinge error in Section~\ref{sss:fourthtent}. On squaring and cancelling, the inequality reduces to $2(a+b)(u-\sqrt{ab})^2\ge0$. Pieces without a strict crossing contribute zero.

Put $A=j^2$, $C=(j+1)^2$. For $A\le a<b\le C$ and $t=\sqrt{b/a}$,
\[
 \frac{B(a,b)^2}{1/a-1/b}
 =\frac{16}a\frac{t^2(t-1)}{(1+t^2)^2(t+1)^3}.
\]
The last fraction increases for $1<t\le3/2$. Indeed $1/(t-1)-3/(t+1)\ge4/5$ and $4t/(1+t^2)-2/t\le2/3$. Comparison with $(A,C)$ and telescoping give $\sum B(a,b)^2\le B(A,C)^2$. Cauchy's inequality proves the first bound. The function $X-AC$ on the undivided interval attains it.

Let $\sigma_i=1$ if $f_i\ge0$ and $-1$ otherwise. Form $H$ as in Section~\ref{sss:fourthtent} for the whole block. Extend the finite sums of hinges past both endpoints. At every $X_i$, including shared endpoints, take for $\lambda_i$ the right derivative of $f+H$ if $f_i\ge0$, and of $H$ otherwise. For a piece of slope $g$,
\[
 4\sqrt{(-f_i f_{i+1})_+}\le (X_{i+1}-X_i)g(\sigma_{i+1}-\sigma_i),
 \qquad g(\sigma_{i+1}-\sigma_i)\le2(\lambda_{i+1}-\lambda_i).
\]
The first inequality is the arithmetic--geometric mean inequality. For the second compare both supporting slopes with the respective secants. Their secant slopes differ by $g$. Divide by the full gap length and sum, using $\sqrt{\sum x_i^2}\le\sum |x_i|$. The slopes telescope and are bounded by the prime weight estimate in Section~\ref{sss:fourthtent}.
\end{proof}

One can also obtain $D_j$ from the real part of the same coefficient. Write $p_i=(f_i)_+$ and $n_i=(-f_i)_+$. Closure gives twice the real part as the sum of squared step lengths. Subtract the squared lengths of all horizontal steps and of the final closing step, then subtract $\sum_i(2(\Delta p_i)^2+(\Delta n_i)^2)$. The remainder is $-2\sum_i\Delta p_i\Delta n_i=2D_j$. Thus crossings of opposite orientation cannot cancel in this test.
\clearpage
\subsection{Seventeen determinant signs from the zeros in a disk}\label{ss:disk}

The zero count for three completed factors gives the sign in Theorem~\ref{th:prime3} for a finite range of indices without any assumption on \eqref{eq:unit}.

\begin{prop}[The disk of radius 33]\label{pr:disk}
All nontrivial zeros of $\zeta_W(1/2+z)$ in $|z|\le33$ lie on the imaginary axis. There are $71$ with $\Im z>0$, counted with multiplicity. For $1\le n\le17$ one has $\sigma_n<-1/4352$. Throughout this range $\Delta_n(T)>0$ for all sufficiently large $T$, and every integer in $[M,64M]$ is good for all sufficiently large $M$. The argument does not give a numerical lower threshold for $T$ or $M$.
\end{prop}
\begin{proof}
Write $\Theta_i(z)=\mathcal Bk_i(z)$, $i=0,1,2$, using Section~\ref{sec:two}. The product $\Theta_0\Theta_1\Theta_2^2$ has exactly the nontrivial zeros in the shifted variable. Each factor is real on the imaginary axis by evenness. Put
\[
 R=33,\quad N=224,\quad V=7,\quad A=10^{120},\quad E=10^{20}.
\]
For each $i$ I construct $P$ with
\begin{equation}\label{eq:disktol}
      |A\Theta_i(z)-P((z/R)^2)|<E\qquad(|z|\le R).
\end{equation}

\paragraph{The mesh and its error.}
Apply Poisson summation to $k_i(v)e^{-zv}$ on the mesh $1/N$. For real $x\ge0$, $|y|\le1/2$, the $m$th summand of $k_i(x+iy)$ has modulus at most
\[
             100m^4 e^{5x}\exp(-m e^x/16).
\]
Indeed $\cos(2y)\ge1/2$ and $3/46>1/16$. The series are locally uniformly convergent on $|\Im v|<\pi/4$. For $x<0$ use evenness before applying the estimate. After multiplication by $e^{-zv}$, integration on either horizontal line $y=\pm1/2$ costs at most
\[
 B=2\cdot10^{11}\cdot 3^{17}\cdot 32^{38}\cdot37!
\]
by $me^x/16\ge(m+e^x)/32$ and the substitution $u=e^x/32$. Indeed $\sum_{m\ge1}m^4e^{-m/32}\le24(1-e^{-1/32})^{-5}\le24\cdot33^5<10^9$. For frequency $lN\ne0$ shift by $-i\operatorname{sgn}(l)/2$ in the convention $e^{-2\pi ilNv}$. The mesh error is at most $2B/(e^{\pi N}-1)<10^{-101}$.

For real $x\ge7$ replace $e^x/16$ by $e^x$ in the summand bound. Summation over $m$ costs at most $300e^{-e^x}$ for the factor $m^4\exp(-me^x)$, since $\sum m^4 2^{1-m}=300$. The discarded mesh beyond $|v|=7$ thus costs at most $2\cdot10^5\exp(266-1090)<10^{-101}$ by integration of the decreasing bound, using $e^7>1090$.

\paragraph{Integer coefficients.}
Take nonnegative rational samples $u_l$ of $k_i(l/N)$, $0\le l\le NV$, with error below $10^{-240}$ as specified below. This costs at most $15\cdot3^{231}\cdot10^{-240}<10^{-101}$ on the disk. Expanding the even mesh sum for $j\ge0$ gives
\[
 a_j=\left\lfloor\frac{A}{N(2j)!}\sum_{l=0}^{NV}(2-\ind_{l=0})u_l(Rl/N)^{2j}\right\rfloor,
 \qquad P(X)=\sum_j a_j X^j ,
\]
with the zeroth power equal to one. Stop before the first zero coefficient with $(2j+1)(2j+2)\ge2(RV)^2$. The first omitted unrounded coefficient is below one and each later one is at most half its predecessor. Drop trailing zeros. In all three calculations the stopping index is below $1000$, so the floors and the omitted tail cost less than $1002$ in the scale of \eqref{eq:disktol}. This proves the error bound.

\paragraph{Rounding rules for the samples.}
Round interval operations outwards in units of $1/S$, $S=10^{300}$. Enclose $\sqrt{23}$ by integer square root. For $\pi=16\arctan(1/5)-4\arctan(1/239)$ take $250$ terms per series. The next term is positive and below $1/S$. Raise each upper endpoint by one unit before combining. For $0\le x\le1$ compute $e^x$ from $b=1$ by $b\gets1+xb/j$ for $j=200,\ldots,1$ and raise the upper endpoint by one unit. The omitted tail is bounded by $2/201!<1/S$.

Start $w=1$ and multiply successively by the enclosure of $e^{1/(2N)}$. At each node $w$ encloses $e^{v/2}$. Put $u=w^2$ and form $x=\pi u^2,(\pi/23)u^2,(2\pi/\sqrt{23})u$ respectively, using multiplication by the reciprocal for the last division. For $e^{-x}$ use ten squarings of $e^{x/1024}$ followed by reciprocation, or $[0,1/S]$ when the lower endpoint of $x$ is at least $800$.

Use $1\le m<M_i$, $(M_0,M_1,M_2)=(20,100,1000)$. Generate $e^{-m^2x}$ from $p=r=e^{-x}$ by storing $r_2=r^2$, then $r\gets rr_2$, $p\gets pr$ after each term. For $i=2$ keep $r$ fixed. In the first kernel use $(m^2x)(4m^2x-6)p$. In the other kernels use $2m\chi(m)p$ and $C_3(m)p$, enumerating over $[-45,45]^2$ since both forms dominate $(x^2+y^2)/2$. Apply the respective prefactor $w,wu,w$ last.

Stop before a term if $\sup p\le4/S$. The computed intervals for the truncated sums have width at most $10^{58}/S$. Round their midpoints down to the mesh $1/S$ to obtain $u_l$. Early stopping costs at most $4\cdot100\cdot3^{35}\cdot1000^5/S<10^{-265}$. At $m=M_i+j$ the exponential is at most $10^{-400}2^{-j}$ since $e^{5/2}>10$. The infinite tail costs at most $100\cdot3^{35}\cdot1000^4\cdot300\cdot10^{-400}<10^{-366}$. Thus $|u_l-k_i(l/N)|\le(10^{58}+1)/S+10^{-265}+10^{-366}<10^{-240}$.

\paragraph{Boundary counts and real signs.}
For $P=\sum_{j=0}^d a_jX^j$ put $c=a_0$, $h=a_d$, $M=\max(|h|,|c|)$ and $m=\min(|h|,|c|)$. Each step reduces the array length from $d+1$ to $d$ by
\[
 \begin{cases}
 \lfloor(ha_j-ca_{d-j})/M\rfloor,\quad 1\le j\le d,& |h|>|c|,\\
 \lfloor(ca_j-ha_{d-j})/M\rfloor,\quad 0\le j<d,& |h|<|c|.
 \end{cases}
\]
Starting with the modulus of the final constant, go backwards with $b\gets\lfloor(b-d)M/(M+m)\rfloor$. I checked $M>m$ at every reduction and $b>d$ before each update. The floors cost at most $d$ on $|X|=1$ and $|X^dP(1/X)|=|P(X)|$. Thus $b$ bounds $|P|$ below there. Rounding preserves the count by Rouch\'e's theorem. The dominant term has the count of $P$. Going backwards adds one in the first case, from the removed factor $X$, and zero in the second.

Evaluate $P(-j^2/4096^2)$ for $0\le j\le4096$ by Horner's rule starting at $v=a_d$, replacing $v$ by $a_l-\lfloor v j^2/4096^2\rfloor$ in descending order. Each rounding costs at most one. Keep signs only at modulus exceeding $E+\deg P+1$.
\[
\begin{array}{c|r|r|r|r|r}
i&\deg P& b\ \text{at least}&\text{disk count for }P&
 \text{sign changes}&\text{first left index}\\\hline
0&145&10^{93}&5&5&1754\\
1&222&10^{65}&20&20&356\\
2&269&10^{34}&23&23&634
\end{array}
\]
By \eqref{eq:disktol} and Rouch\'e's theorem, $\Theta_i$ has twice the indicated polynomial count in the disk. Each sign change gives a zero on the imaginary axis between the corresponding mesh points, and a second by reflection. These exhaust the counts. The product gives $5+20+2\cdot23=71$ positive ordinates, all above $33\cdot356/4096$.

For a nontrivial zero with $z=a+i\gamma$ outside the disk, $a^2-\gamma^2<1/2-33^2$. Hence for $n\le17$ the rate is below $1/2-(33^2-1/2)/2176=-1/4352$. Inside, $|\gamma|>2$ gives a stronger bound. Lemma~\ref{le:gauss} and Corollary~\ref{cor:gaussruns} give the assertions.
\end{proof}

A fixed radius covers only finitely many of the indices required in Theorem~\ref{th:prime3}.

\clearpage
\part{Coprime factors in the \texorpdfstring{$abc$}{abc} argument}
\section{The optimal loss at a prime power}\label{sec:abc}

\subsection{Reduction to one valuation}

For a prime $p$ dividing $x$ write $v=\nu_p(x)$. If $p$ occurs in a component $u_e$, write $s=\nu_p(u_e)$ and $h=\nu_p(w)$. The condition $(u_e,u_f)=1$ for $e\ne f$ gives $v=es+h$. The case in which the whole power divides $w$ corresponds to $s=0$.

\begin{lemma}\label{le:local}
For $x=p^v$ the minimum of $(\log x-\log\rad(x)-F_r)/(v\log p)$ is
\[
 \lambda_r(v)=\min_{\substack{1\le e\le r\\0\le s\le v/e}}
             \frac{v-es+s-1}{v}
 =\frac{v-1-\max_{1\le e\le r}(e-1)\lfloor v/e\rfloor}{v},
 \qquad e,s\in\Z.
\]
In particular $\ell_r=\sup_{v\ge1}\lambda_r(v)$.
\end{lemma}
\begin{proof}
The coefficient of $\log p$ in $\log x-\log\rad(x)-F_r$ is
$v-1-(e-1)s=h+s-1$. For fixed $e$ it is minimized by $s=\lfloor v/e\rfloor$. At different primes the minimizing choices can be made independently. Multiplication of the resulting powers gives \eqref{eq:fac}. Conversely, each $x=p^v$ requires the stated loss.
\end{proof}

\subsection{Two choices for the exponent in a component}

\begin{proof}[Proof of Theorem~\ref{th:abc}]
The cases $r=1,2$ follow from Lemma~\ref{le:local} by taking the supremum of $(v-1)/v$ and $(v-1-\lfloor v/2\rfloor)/v$, respectively. Suppose $r\ge3$. Write
$v=rm+t$ with $0\le t<r$. I choose
\[
 (s,e)=
 \begin{cases}
 (m,r),&t\le m,\\
 (m+1,\lfloor v/(m+1)\rfloor),&t>m .
 \end{cases}
\]
In the first case $h=t$. In the second, division by $m+1$ gives $h\le m$. The second choice is Liu's when $t>0$. The first permits me to leave $t$ copies in $w$ even when $v/r$ is not an integer. Thus
\[
 \lambda_r(rm+t)\le
 \begin{cases}
 (m+t-1)/(rm+t),&t\le m,\\
 2m/(rm+t),&t>m .
 \end{cases}
\]
If $m=0$ the loss is zero. For $1\le m\le r-2$, the first fraction increases with $t$ and the second decreases. At the two adjacent endpoints one has
\[
 \frac{2m-1}{(r+1)m}\le\frac{2m}{(r+1)m+1}.
\]
The right side increases up to $m=r-2$, where it equals $2(r-2)/(r^2-r-1)$. For $m\ge r-1$ only the first range occurs. The maximum of this upper bound occurs at $t=r-1$ and equals $(m+r-2)/(rm+r-1)$. This fraction decreases with $m$, so its value at $m=r-2$ bounds the entire range. For $r=3$, Lemma~\ref{le:local} at $v=5$ gives equality $2/5$.

For $r\ge4$ take the least odd $v\ge r+2$. With $s=1$ one has $h\ge2$, and with $s=2$ parity gives $h\ge1$. For $s\ge3$ one has $s-1\ge2$. The choice $s=0$ costs $v-1$. Consequently $\lambda_r(v)\ge2/v\ge2/(r+3)$. On the other hand division by $r$ alone gives
\[
 \lambda_r(v)\le \frac1r+\frac{r-2}{v}\le\frac{2}{r+3}
 \quad\text{if}\quad v\ge\frac{r(r+3)(r-2)}{r-3}.
\]
The supremum is therefore the finite maximum in \eqref{eq:best}. The strict comparison with $2/(r+1)$ follows from $(r+1)(r-2)<r^2-r-1$.
\end{proof}

\section{The first system of inequalities for \texorpdfstring{$a+b=c$}{a+b=c}}\label{sec:margin}

I retain the notation and hypotheses of Liu~\cite[\S\S4.1--4.3, pp.~15--17]{L3}. Let $a,b,c$ be relatively prime positive integers with $a+b=c$, $a\le b$. Write
\[
 H=\log c,\quad J=4H,\quad S=\log a+\log b+H,\quad R=\rad(abc).
\]
Take $j\ge2$, $r=600j$, $\log R\le(1-1/j)H$, $H\ge2$. The only relation between Liu's positive parameters $D,d,N$ needed for the margin is his Lemma~4.1,
\begin{equation}\label{eq:sep}
        N-2D+12d^2+1\le D/j-6D/r.
\end{equation}
For $x_0=a,x_1=b,x_2=c$ take \eqref{eq:fac} with a common cap $r'$ and put
\[
 g_{0,ve}=\big((e-1)D-4d^2 e\big)_+,\quad
 J\gamma_0=D(\log a+\log b)+(N-2D)H,\quad
 \mathfrak m_0=J^{-1}\sum_{v,e}g_{0,ve}\log u_{ve}-\gamma_0 .
\]
Here $u_{ve}$ is the component of $x_v$ of exponent $e$, $0\le v\le2$, $1\le e\le r'$.

\begin{proof}[Proof of Corollary~\ref{cor:margin}]
The prime supports of the three integers are disjoint, so their radicals multiply. Also $\sum_{v,e} e\log u_{ve}\le S$. If $\lambda$ is any available loss in \eqref{eq:loss} for $r'$, the calculation of \cite[Lemma 4.3, \LP{2612.03616v1}{17}]{L3} gives
\begin{align*}
 \sum_{v,e}g_{0,ve}\log u_{ve}
 &\ge D\{(1-\lambda)S-\log R\}-4d^2S\\
 &\ge D(\log a+\log b)+(D/j-3D\lambda-12d^2)H .
\end{align*}
The last step uses $S\le3H$. Subtract $J\gamma_0$, divide by $4H$ and apply \eqref{eq:sep}. This yields
\begin{equation}\label{eq:margin}
 \mathfrak m_0\ge \frac14+\frac{3D}{4}\left(\frac2r-\lambda\right).
\end{equation}
For $r'=r$ use $\lambda=L_r$ and $2/r-L_r=2(r-1)/(r(r^2-r-1))$. This gives the stated increase. One can use \eqref{eq:best} for the best coefficient allowed by this substitution.

For $r'=r-1$, Theorem~\ref{th:abc} gives $\ell_{r-1}<2/r$. Hence the same separation \eqref{eq:sep} still suffices. In Liu's equations
\[
 l_v-W_v\prod_{e=1}^{r'} U_{ve}^{\,e}=0,\qquad
 (l_0,l_1,l_2)=(X,Y,X+Y),
\]
the coordinates are $X,Y$, three $W_v$ and $3r'$ components $U_{ve}$. Their number drops by three and the degree of each equation drops from $1+r(r+1)/2$ to $1+r(r-1)/2$. The weight bound $g_{0,ve}\le rD$ continues to hold.

Liu's second family uses $b,c$ with common weight $3\kappa+2$ and $\gamma_1=(2\kappa+1)/2$. The bound $b\ge\sqrt c$ still gives
\[
 \frac{(3\kappa+2)(\log b+H)}{4H}-\frac{2\kappa+1}{2}
 \ \ge\ \frac{\kappa+2}{8}.
\]
\end{proof}

The gain in \eqref{eq:margin} concerns a lower bound in the first system. Using $r-1$ in every subsequent parameter estimate would require a further argument. One can also retain Liu's original ambient space by putting the three unused components equal to one.

\part{Artin orders, progressions and character moments}

\section{Orders of Artin functions and one-sided bounds}\label{sec:other}

The preceding results address \cite{L8,L2,L3}. I now examine a specified step in each of the other fourteen available papers in the same collection. The comparisons concern the indicated editions and passages. They do not verify all the proofs in those papers.

\subsection{Artin holomorphy and the sign of a residue}\label{ss:art}

In \emph{On a complete written proof of Artin's holomorphy conjecture and the extended Riemann hypothesis}, the issue in \S4.1, (4.3), is the sign of an order at one ordinate \cite[\LP{2612.04370v1}{19}]{L1}.
The criterion (4.5) on \LP{2612.04370v1}{20} tests every irreducible projection. Section~6.2 on \LP{2612.04370v1}{24} assigns different roles to (49.1) and (6.1). The first supplies the zero location in (4.1). The second, stated in Theorem~6.1 on \LP{2612.04370v1}{23}, enters the positivity proof in \S8.1 on \LP{2612.04370v1}{30}. I give the calculation distinguishing those steps in the present field.

Write $\varepsilon$ and $\sigma$ for the sign and standard characters, and label the classes by $e,\tau,\upsilon$ with $\tau$ a transposition and $\upsilon$ a three-cycle. The sizes are $1,3,2$. In the next display a row gives the value at one element of the indicated class. The last three columns give the contribution after squaring that element.
\[
\begin{array}{c|rrr|rrr}
 \psi& e&\tau&\upsilon&e^2&\tau^2&\upsilon^2\\ \hline
 1&1&1&1&1&1&1\\
 \varepsilon&1&-1&1&1&1&1\\
 \sigma&2&0&-1&2&2&-1
\end{array}
\]
The average of each row in the last three columns, with class sizes, is one. For $w_0=1/2+i\gamma$ put $n_\psi=\ord_{w_0} L(w,\psi)$, positive for a zero. For the full logarithmic derivative $-L'/L$ the residue is $-n_\psi$. For the first powers alone it is
\begin{equation}\label{eq:central}
 \operatorname*{Res}_{w=w_0}
 \sum_{p\ne23}\frac{\psi(g_p)\log p}{p^w}
 =-n_\psi-\tfrac12\ind_{\gamma=0}.
\end{equation}
Indeed the powers $j\ge3$ converge absolutely near this line. Expand the class function $\psi(g^2)$ in characters. Its trivial coefficient is one. In the logarithmic derivatives at $2w$ the higher powers are regular there, and only the trivial character has a pole on $\Re(2w)=1$, with residue $1/2$ in $w$. This proves \eqref{eq:central}. The omitted local factors are regular. In particular the change for $\ind_{g=e}=(1+\varepsilon+2\sigma)/6$ is $-1/3$ at zero and zero elsewhere. This is exactly the contribution in \eqref{eq:exp} after multiplication by the kernel.

Equations (13)--(14) of \cite[\LP{2612.02665v2}{28}]{L8} use all powers. Division by $-D_\beta(i\gamma)$ there recovers $n_\psi$. With first powers one must also subtract $1/2$ at zero after division. For the three characters, the eigenvalues in (4.5) are $n_1,n_\varepsilon,n_\sigma/2$, by character orthogonality. The factorization of the field zeta function gives only the single order $n_1+n_\varepsilon+2n_\sigma$. Knowing this sum alone cannot establish the signs of the three terms. The holomorphy of the individual factors in \eqref{eq:Fc} is essential for the bounded alternative of Theorem~12.2.

\subsection{An averaged hypothesis for the Laplace argument}\label{ss:lap}

In \emph{An alternative proof of the extended Riemann hypothesis via Frobenius correlations}, Theorem~2.1 and Lemma~3.1 \cite[pp.~3--5]{L7} pass from a pointwise upper bound for each class to absolute convergence in the separation variable. For $W$ one may average first and use just the identity, with the following sign. For $0<\beta\le1/10$ put
\[
 q(t)=\sum_{\substack{p>K,\ j\ge1\\g_p^j=e}}
   \frac{\log p}{p^{j/2}}H_\beta(t-j\log p)-c_\beta e^{t/2},
 \qquad B_h(t)=\frac1h\int_0^h q(t+u)\,du .
\]
Thus $q(t)-E_\beta(t)$ is bounded for $t>\beta$ by \eqref{eq:allpowers}.

\begin{prop}\label{pr:averaged}
For any fixed $h>0$ and $0\le a<1/2$, one has $\alpha\le a$ if and only if
\[
           \int_0^\infty e^{-\xi t}(B_h(t))_-\,dt<\infty
                      \qquad\text{for every }\xi>a,
 \qquad y_-=\max(-y,0).
\]
\end{prop}
\begin{proof}
If $\alpha\le a$, equation~\eqref{eq:full} gives $q(t)=O(e^{at})$. Conversely write $w=1/2+z$. For $\Re z>1/2$ the Laplace transform of $6q$ is
\[
 D_\beta(z)\left(-\frac{\zeta_W'}{\zeta_W}(w)
       -\sum_{p\le K,\ j\ge1}\frac{\Lambda_W(p^j)}{p^{jw}}\right)
       -\frac{6c_\beta}{z-1/2}.
\]
The pole at $z=1/2$ cancels. Averaging multiplies this by $(e^{hz}-1)/(hz)$ up to an entire integral over a bounded interval. Neither multiplier vanishes for $0<\Re z<1/2$. At a positive real pole the residue would be strictly negative. Add the transform of $6(B_h)_-$, holomorphic in $\Re z>a$, to get a continuation of the transform of $6(B_h)_+$. At a real abscissa of convergence greater than $a$ this last transform must be singular by the Taylor series argument of Section~\ref{sec:input}. A pole with negative residue is impossible for a nonnegative integrand approached from the right. Thus the integral converges absolutely for $\Re z>a$. Every zero strictly to the right of $1/2+a$ would give a pole there.
\end{proof}

The negative part is taken \emph{after} averaging. For a general field an upper estimate for just the identity requires care at real zeros. In this field the positive kernels of Section~\ref{sec:two} exclude them. The passage from one class to a subgroup still uses the factor $|G|/|H|$ in \cite[Lemma~4.1 and (2), \LP{2612.02752v1}{6}]{L7}. Formula~\eqref{eq:subgroup} explains this factor at first powers.

\subsection{The exterior term in the trace comparison}\label{ss:trace}

In \emph{Masullo's trace comparison and the extended Riemann hypothesis for finite-order Hecke characters}, the introduction and \S28.3 \cite[\LP{2612.03173v1}{3} and (98), \LP{2612.03173v1}{173}]{L6} give the correction for Dirichlet characters. The definition preceding Theorem~31.1 on \LP{2612.03173v1}{180} makes it explicit for finite-order characters. With $m_f(z)=\int f(u)e^{zu}\,du$, it is
\[
 \Delta_{a,L}(f)=\sum_{|\Re(\rho-1/2)|>a}
                    \ord_\rho L\ m_f(\rho-1/2)
\]
over nontrivial zeros. A trace restricted to the interior cannot supply the omitted terms.

For $L=\zeta_W$ one can test this point with translates of a single smooth function supported in $(0,\infty)$. If a zero $\rho_*$ is outside the strip, choose a nonnegative bump $f$ sufficiently narrow that $m_f(\rho_*-1/2)\ne0$. The values for $f(\cdot-t)$, $t\ge0$, form an absolutely convergent exponential series on each compact interval. Its Laplace transform initially on $\Re z>1/2$ is
\[
 \sum_{|\Re(\rho-1/2)|>a}
 \frac{\ord_\rho\zeta_W\,m_f(\rho-1/2)}{z-(\rho-1/2)}.
\]
Rapid vertical decay gives local uniform convergence away from the poles. The residue at $\rho_*-1/2$ cannot cancel. Thus vanishing for all these translates would exclude that zero. Equality at a single test does not give this argument. The calculation identifies exactly where an estimate controlling the omitted sum is needed.

\section{Dilation, descent and the field of definition}\label{sec:descent}

\subsection{Exceptional dilations and finite-order descent}\label{ss:ex}

In \emph{An alternative proof of the extended Riemann hypothesis for Dedekind zeta functions}, \S21.1 and Proposition~21.1 \cite[\LP{2612.01899v3}{166}]{L10} use a logarithmic translation $r$. Since $Y=\log X$,
\[
 \log p-Y-r\in E\quad\Longleftrightarrow\quad
        sp/X\in\exp E,\qquad s=e^{-r}.
\]
The sign of $r$ matters. A translate of an interval moves its left and right endpoints together. The monotonicity argument following \eqref{eq:subgroup} therefore gives no common endpoint here.

For clarity, if $B_c$ is the exceptional set of $r$ for class $c$ in a fixed interval $I$, then the logarithmic measure of acceptable $s$ is at least $|I|-\sum_c|B_c|$, since $|ds|/s=|dr|$. In our field, for class-invariant tests, three exceptional measures each strictly below $|I|/3$ suffice. This is a sufficient condition for simultaneous choice. The estimate of each exceptional set in the local comparison is a separate issue.

In \S21.8, Corollary~21.9 \cite[\LP{2612.01899v3}{182}]{L10}, the descent concerns a finite-order Hecke character of a number field $B$. Let $E/B$ be the cyclic extension it defines. In the open strip the abelian factorization of $\zeta_E$ is a product of functions holomorphic there, including that character's function. A zero of one factor therefore gives a zero of $\zeta_E$. Removing finitely many Euler factors adds no zero in the open strip. For the class characters in \eqref{eq:Fc}, $E=W$ and $B=F_0$ give precisely this descent. A varying character need not have $E=W$.

\subsection{The totally real and CM restriction}\label{ss:cm}

In \emph{The Riemann Hypothesis for Dedekind Zeta Functions of Totally Real and CM Fields}, Theorems~1.1 and 1.2(a)--(b) \cite[\LP{2611.01371v3}{4}]{L11} impose the field restriction on the extension in the Artin assertion. Here $F_0$ is imaginary quadratic. The cubic has a single real root, so complex conjugation in $W$ is a transposition. In a Galois CM field conjugation is central, since it is the unique nonidentity automorphism over the maximal totally real subfield, which every automorphism preserves. The center of $S_3$ is trivial. Thus the criterion applies to $F_0$ and excludes $W$ from its stated scope.

The same conclusion follows at the level of characters. Conjugation sends an ideal class of $F_0$ to its inverse. It interchanges the two nontrivial cubic characters. Neither is fixed, although their Dirichlet series agree. This explains why replacing these two factors by the square $D_3^2$ in \eqref{eq:Fc} does not put them within the CM descent in Theorem~1.2(b).

\subsection{The auxiliary quadratic extension in the real-zero estimate}\label{ss:real}

Lemma~5.3 of \emph{Landau--Siegel zeros over varying number fields} \cite[(31)--(33), \LP{2611.00080v2}{17}]{L17} takes $E=K'(\sqrt a)$ with $\sqrt a\notin K'$. In the normal closure let $H$ fix $K'$ and let $\eta_a$ be the sign of the action on $\sqrt a$. For an unramified $p$ the weight of the omitted embedding is
\[
 1-\delta_p=\sum_{\substack{g\in H\\\eta_a(g)=-1}}a_g(p)
    =\ind_{\eta_a(g_p)=-1}\frac{r_{K'}(p)}{[K':\Q]},
\]
where $r_{K'}(p)$ counts primes of degree one. The first equality fixes $K'$ pointwise and reverses $\sqrt a$. The second uses the fixed-coset count in Section~\ref{sec:orders}, since the sign is constant on a conjugacy class. It proves (31) and (32) directly. The selected subset has $|H|/2$ elements, giving density $1/(2[K':\Q])$ under the uniform measure on the group. A prime estimate for the subset obtained by adding individual bounds would also add their error constants. The fixed-field error in \eqref{eq:pit} gives no control of their dependence on the discriminant in (33).

\section{The subtraction in the two progression estimates}\label{sec:prog}

\subsection{The rational prime sum}\label{ss:rh}

In \emph{On a complete written proof of the Riemann Hypothesis}, \S2.1 \cite[\LP{2611.01134v1}{13}]{L13} fixes $q_0=18480$ and a prime $d\equiv9239\bmod q_0$. For $q=1$ or $q_0$, put
\[
 b_n=\ind_{n\equiv1\bmod q}\Lambda(n)(1-\chi_d(n)),\qquad
 \chi_d(n)=(n/d),\qquad \lambda=1/\varphi(q).
\]
The prime number theorem in the fixed progressions modulo $qd$ gives $\sum_{n\le x}b_n=\lambda x+o(x)$. In this case $b_{p^2}=0$ for every $p\ne d$, since $\chi_d(p)^2=1$. This is why the correction $-1/3$ in Section~\ref{sec:other} would give a wrong answer for this sum.

\subsection{A character modulo a varying modulus}\label{ss:dir}

In \emph{On a complete written proof of the Generalized Riemann Hypothesis for Dirichlet L-Functions}, \S2.1 \cite[\LP{2611.01218v1}{13}]{L12} replaces $q_0$ by $18480Q$, where $Q$ is the original modulus, and requires $d\equiv q_0/2-1\bmod q_0$. Thus $(d,q_0)=1$ and again $\lambda=1/\varphi(q)$ for each fixed choice. The prime $23$ of the sextic example does not meet either congruence. At primes other than $d$ the nonzero first-power weights are twice $\log p$ on the joint condition $p\equiv1\bmod q$ and $\chi_d(p)=-1$.

The following implication identifies the precise error estimate and the constant required for both papers. Use $T_r$ from \eqref{eq:tent} with $r=e^{-\beta}$, and write
\[
 S(x)=\sum_n b_n(1/n-1/x)_+,\qquad
 U(x)=\sum_n b_n T_r(x/n).
\]

\begin{prop}\label{pr:progressions}
For either choice of $q_0$ and each fixed admissible pair $(q,d)$, the two estimates
\begin{align*}
 \sum_p b_p T_r(x/p)&=\lambda\beta(1-r)x+O(\sqrt x),\\
 S(x)&=\lambda\log x+\frac{D_q(1)-1}{\varphi(q)}+O(x^{-1/2})
\end{align*}
are equivalent. Here $D_q$ is the sum of logarithmic derivatives with the principal pole removed in the cited definitions.
\end{prop}
\begin{proof}
The exceptional square contributes at most $\log d$ and the powers of degree at least three contribute $O_\beta(x^{1/3})$ by Chebyshev. I can therefore use $U$ in the first estimate. The three linear pieces of the tent give exactly
\[
 \frac{U(x)}x=S(x/r)-(1+r)S(x)+rS(rx).
\]
Write $R(t)=S(e^t)-\lambda t$ and $D(t)=R(t)-R(t-\beta)$. The first estimate gives $D(t+\beta)-rD(t)=O(e^{-t/2})$. Iterating from a bounded initial interval gives $D(t)=O(e^{-t/2})$, since $re^{\beta/2}<1$. Summing forward gives a limit on each residue class modulo $\beta$ with that error. The limits agree because $R$ is locally absolutely continuous with $R'(t)=e^{-t}\sum_{n\le e^t}b_n-\lambda=o(1)$ almost everywhere.

For $z>0$ integrate first for each $n$ and use character orthogonality. With $F_\xi(s)=L(s,\xi)$ for nonprincipal $\xi$ and $F_\xi(s)=(s-1)L(s,\xi)$ for principal $\xi$, the result is
\begin{align*}
 D_q(s)&=\sum_{\xi\bmod q}\left(\frac{F'_{\xi\chi_d}}{F_{\xi\chi_d}}-
                                      \frac{F'_\xi}{F_\xi}\right)(s),\\
 \int_0^\infty S(e^t)e^{-zt}\,dt
 &=\frac{\sum_n b_n n^{-1-z}}{z(1+z)}
   =\frac{1/z+D_q(1+z)}{\varphi(q)z(1+z)}.
\end{align*}
The coefficient of $1/z$ is the stated constant. Conversely the difference identity cancels this constant and gives the first estimate.
\end{proof}

This argument preserves the exponent $1/2$ for each fixed twist. It neither chooses a twist for a prescribed region of zeros nor bounds the error uniformly as $d$ and $Q$ vary.

\section{Finite-order inputs and the moment estimates}\label{sec:mom}

\subsection{Norm powers and the finite-order hypothesis}\label{ss:norm}

In \emph{A zero-free half-plane for unitary Hecke and Weil $L$-functions, and the quasi-Riemann hypothesis}, the paragraph before Theorem~A \cite[\LP{2612.03527v1}{2}]{L5} identifies the finite-order assumption over $K(\zeta_{12})$. Theorems B and C use the corresponding assumption over $E(\zeta_{12})$. In the normalization of Theorem~A we have $L_K(w,\xi N^{it})=L_K(w-it,\xi)$. For $\xi$ of finite order, the descent in Section~\ref{sec:descent} therefore gives the same real parts under its field hypothesis. For $\xi=1$ the pole moves to $1+it$, with order $-1$ in the convention of (1.1) of that paper. For a general unitary character there need not be a $t$ leaving a finite-order quotient. The translation proves no boundary $13/15$ for that remaining case.

\subsection{The sixth-root character}\label{ss:six}

In \emph{A zero-free half-plane for unitary Hecke and Weil $L$-functions via cubic and sextic metaplectic covers}, Theorem~1.1 \cite[\LP{2612.04021v1}{5}]{L4} asserts a strict improvement beyond $b_*=(2786-935\sqrt3)/1352$. At the end of \S2.1 and in \S2.2 on \LP{2612.04021v1}{7}, the finite-order input can be specified extension by extension. Over the indicated field containing the roots of unity let $v^6=u$. For an unramified exterior prime $\mathfrak p$ of norm $q$ away from the support, arithmetic Frobenius gives
\[
        \frac{\operatorname{Frob}_{\mathfrak p}(v)}{v}
                 \equiv v^{q-1}=u^{(q-1)/6}\pmod{\mathfrak P}.
\]
The quotient is a sixth root of unity. Consequently a line theorem for $K(v)$ supplies the needed zero exclusion for this character by abelian factorization. The powers of the symbol must still vanish at nonunits in the imprimitive sum. The calculation identifies the finite-order factor. It supplies neither the metaplectic transformation nor the strict saving in Theorem~1.1.

\subsection{The equal-product subtraction}\label{ss:mix}

Theorem~4.1, (2)--(3), of \emph{Mixed character moments and a zero-free half-plane for unitary Hecke $L$-functions} \cite[\LP{2611.00741v1}{4}]{L14} compares two pairs of lengths with $X_1X_2=Y_1Y_2=T$. At the double pole $(1,1)$ the length factor in the difference of residues is $X_1X_2-Y_1Y_2=0$. This cancellation can fail at $(w,1)$, where the factor is $T(X_1^{w-1}-Y_1^{w-1})$.
Liu assumes zero exclusion for the cube of the other character when one character is principal. If the required cube is finite order and satisfies the preceding field hypothesis, substituting $B=1/2$ in (2) allows every saving $\delta'<1-B/3=5/6$. This is an application of his centered estimate under that hypothesis. When both characters are nonprincipal he already gives $\delta'<4/3$. The substitution yields no improvement in that case.

\subsection{Joint marked moments and the mixed coefficient}\label{ss:joint}

The estimates before \S1.3 in \emph{Joint marked moments and optimized zero-free half-planes for unitary Hecke $L$-functions} \cite[\LP{2611.00421v2}{4}]{L15} share the prime-length restriction. The ordinary estimate excludes certain inducing characters. A joint fit must use the intersection of the families and account for the excluded terms separately.

Absorb the square roots of the common weights into the two complex values $u_\xi,v_\xi$. Write $A=\sum|u_\xi|^2$, $B=\sum|v_\xi|^2>0$ and $C=\sum u_\xi\overline{v_\xi}$. Then
\[
 \min_{z\in\mathbb C}\sum_\xi|u_\xi-zv_\xi|^2
    = A-\frac{|C|^2}{B}
    =\frac1B\sum_{\xi<\eta}|u_\xi v_\eta-u_\eta v_\xi|^2.
\]
Complete the square at $z=C/B$ and expand the minors in any order. The quaternion $u_\xi+v_\xi\mathbf j$ keeps the two values paired, using $\mathbb C=\R+\R\mathbf i$. The projections $(q-\mathbf i q\mathbf i)/2$ and $(q+\mathbf i q\mathbf i)/2$ recover them separately as $u_\xi$ and $v_\xi\mathbf j$. The saving is $|C|^2/B$. To use it in Theorem~8.21 one would need a lower bound for $|C|$ on the retained family. The two upper estimates allow $C=0$.

\subsection{The factor two in the length restriction}\label{ss:sel}

Theorem~4.9, (4.77), of \emph{Selected character moments, zero-free half-planes for Hecke $L$-functions over number fields, and Quasi-Riemann Hypothesis} \cite[pp.~35--36]{L16} requires $n_1+n_2+2z\le M$ with $z=\sum_i z_i$. Splitting a product into shorter products preserves $z$. Adding a factor of exponent $h$ costs $2h$ of the allowance for $n_1+n_2$. Varying $s$ in $m^s$ changes only the sample locations and supplies no additional length in (4.77).

\subsection{The infimum in the comparison of zero-free regions}\label{ss:comp}

Theorem~26.1 of \emph{An improved zero-free half-plane for Hecke $L$-functions over number fields and Quasi-Riemann Hypothesis} \cite[\LP{2610.00655v3}{124}]{L18} modifies the prime-product length in Theorem~16.1. In Liu's notation
\[
 W_o(m)=\frac{1-1/p}{5-\rho}(1-2m),\qquad
 \partial_\rho W_o(m)=\frac{(1-1/p)(1-2m)}{(5-\rho)^2}.
\]
For $p>1$ and $m<1/2$ the largest allowed $\rho$ maximizes this length. At $m=1/2$ the length vanishes. Equation (26.1) expresses the critical value as a convex combination of three constraints. Their maximum is at least that value, so a smaller bound requires a change to the constraints.

\section{Conclusions for the cited theorems}\label{sec:conclusions}

\subsection{The interval coefficient and the determinant}

\paragraph{Theorem 2.1, formula (12) and Corollary 9.1 of \cite{L8}.}
In the converse Liu bounds the signed correlation for a fixed width under Artin holomorphy and the critical-line hypothesis. Theorem~\ref{th:deficit} gives the difference between his proposed diagonal and the correlation as a sum of nonnegative terms under these same hypotheses. Evaluating the local terms in the proof of (12) gives $C_L(b_i)$ for each interval. Widths may differ and endpoints may touch. The real place gives a further subtraction for totally real fields (Corollary~\ref{cor:strict}). For $W$ complex conjugation is a transposition. A finite verification of the zeros requires the full diagonal in the error term of Proposition~\ref{pr:height}.

\paragraph{Theorem 12.2 of \cite{L8}.}
For the splitting field $W$, Theorem~\ref{th:prime3} reduces $C(T)=o(T)$ to a sign test on the primes at which the cubic splits. The determinant of four moments is twice the signed area of a triangle. If the area is nonnegative at arbitrarily large $T$ for each of infinitely many fixed $n$, the interval supremum is bounded. A leading conjugate pair off the line would give the opposite orientation for every sufficiently large fixed $n$. Corollary~\ref{cor:detexp} recovers the full exponent from the negative areas. Corollary~\ref{cor:fielddet} adds one square for a general fixed field, where real zeros may occur.

Corollary~\ref{cor:gaussruns} explains why long runs near the expected value of one moment do not suffice. Such runs occur without the line hypothesis. Their length, or the count of all integers satisfying the same inequality, gives the exponent $1-\alpha$. When $\sigma_n\ge0$, the endpoints of complete runs determine the leading zero (Proposition~\ref{pr:complete}). Theorem~\ref{th:frequency} and Corollary~\ref{cor:twoGauss} give criteria using one or two nonnegative weights.

Theorem~\ref{th:quadrature} and Proposition~\ref{pr:transfer} give two routes to the moments. The second requires only \eqref{eq:unit} for a single fixed width. Theorem~\ref{th:trim} permits the omission of $\lfloor M^{1/3}\rfloor$ intervals per dyadic block. With the endpoints and all bends retained, Proposition~\ref{pr:crossings} permits the omission of every interior sign change at a bounded total cost per block. The weighted count at fourth powers in Theorem~\ref{th:bits} remains to be bounded. Proposition~\ref{pr:disk} proves the sign for a finite range of indices without this estimate.

\subsection{The interval supremum and prime powers}

\paragraph{Theorems 12.1--12.2 and Corollary 12.4 of \cite{L8}.}
Liu permits the relative group label and the separation to vary. For $W$ I fix the identity label. Theorem~\ref{th:sign} and Corollary~\ref{cor:restricted} give the exponent for prescribed lists. With the fixed gaps of Theorem~\ref{th:fixed} the planimeter of \cite[Lemma~5.5]{S1} computes the full signed numerator, including the prime powers, by \eqref{eq:fullarea}. Corollary~\ref{cor:integer} expresses its sign by an integer comparison at square scales. Proposition~\ref{pr:heights} improves the certified margin per unit of energy by varying only the heights.

If $\alpha>0$, Corollary~\ref{cor:signruns} gives runs of each sign on every sufficiently late block. Hence even the smaller of the two volumes in \eqref{eq:paintvol} retains Liu's exponent (Theorem~\ref{th:smaller}), uniformly over the allowed heights and sample points. The maximizing list at a prescribed $T$ remains undetermined.

For the signed correlation, Corollary~\ref{cor:chord} gives the intervening values to within $o(1)$ from the values at consecutive fourth powers. This interpolation is uniform in the allowed heights and requires no hypothesis on the zeros.

\paragraph{Grama, Theorem~2.5(iii), and Liu, Theorem~12.2.}
Grama's exact convergent error gives the coefficient of the last difference in \eqref{eq:forced}. The sharper upper bound \eqref{eq:grama} controls the effect of uncertainty in that difference. Moving the first vertex of the triangle leaves the exponent unchanged even if its position is chosen anew on each block. In \eqref{eq:lastterm} the boundary has a known sign. Thus two ordinates using only powers below $X$ give the estimate \eqref{eq:below} at Liu's original cutoff. Neither conclusion requires the all-moduli hypothesis of Grama's ERH workbook.

\paragraph{Thorner, Theorem~1.1, and Liu, Corollary~9.1(2).}
For transpositions the quadratic projection replaces $2/15$ by $2/5$ in the condition on $\delta+3\vartheta$. Liu's lift count \cite[\S4, (6)]{L8} gives the finite comparison \eqref{eq:lift}. For $A_3$ the quadratic identity reading becomes $F_e+2F_c$ in one admissible list. This saves a factor of three over bounding each term by $C(T)$. Theorem~\ref{th:twoerrors} controls the interpolation of that same combination in progressions. For the identity alone, \eqref{eq:errormark} displays the signed term that the projection removes. Proposition~\ref{pr:chord} uses Cossaboom's result for that class at modulus one. Corollary~\ref{cor:errorarea} bounds the sum of the absolute triangle areas for the pair of errors. At modulus one this applies from $X^{17/30+\varepsilon}$ using only the quadratic field.

\paragraph{Liu, Theorem~12.3.}
Theorem~\ref{th:fit} replaces the fourth-power increment of Theorem~12.3 by a least-squares error on any fixed power grid. It retains the same exponent. On the line the coefficient in \eqref{eq:limit} includes $4D(0)^2/(9s)$ from the omitted squares even after the slope is fitted. Corollary~\ref{cor:past} gives an alternative using primes strictly below the current scale. In Theorem~\ref{th:rotate} the squared norm of the sum over $m\le e^T$ has growth exponent $\alpha^2$.

\paragraph{Equations (13)--(14) of \cite{L8} and (4.3)--(4.5) of \cite{L1}.}
The mark in \eqref{eq:marks} selects each power before I sum. At $37$ the first power is absent and the square appears with the precise coefficient computed in Example~\ref{ex:square}. The signed order is recovered by dividing the full-power residue by the negative kernel value. Equation~\eqref{eq:central} supplies the missing correction when only first powers are used. A split-prime sum determines a weighted sum of orders. The signs of the individual orders here follow from the factorization in \eqref{eq:Fc}. I make no deduction of Artin holomorphy for other groups.

\subsection{The finite prime estimate and the remaining upper bound}

\paragraph{Arithmetic Input 1.1 and the comparison in \S1.7 of \cite{L2}.}
Theorem~\ref{th:liu} reduces the simultaneous estimate for $W$ to a scalar upper estimate. In the printed input the common lower endpoint suffices by monotonicity. Section~\ref{sec:orders} verifies the subgroup residue and the finite conversion with its stated hypothesis. The matrix conclusion alone supplies no estimate for the prime sum.

\paragraph{The direct upper bound.}
Theorem~\ref{th:composite} gives an equivalent upper bound for the sum over composite integers. The unique weight that cancels the logarithmic drift at the prime squares is $1/2$ (Corollary~\ref{cor:half}). Theorem~\ref{th:runs} gives long runs near the constant term but does not bound the supremum. For Theorem~\ref{th:smaller} it would suffice to choose one row of heights on each of arbitrarily late blocks and bound the smaller signed mean there. A direct proof of this estimate remains open.

\subsection{Factorization and progression estimates}

\paragraph{Lemmas 4.2 and 4.3 of \cite{L3}.}
For $x=p^{r+1}$ with $r$ even, both choices leave $w=p$. Replacing $u_{r/2}=p^2$ by $u_r=p$ saves $\log p$. More generally, maximizing the contribution of each prime gives the optimal loss by the finite formula in Theorem~\ref{th:abc}. For Liu's family indexed by $s=0$ this choice either increases the margin or retains $1/4$ with three fewer variables (Corollary~\ref{cor:margin}). The later degree and height estimates give the same final $abc$ threshold.

\paragraph{Lemma 3.1 of \cite{L7} and the two progression remainders of \cite{L12,L13}.}
Proposition~\ref{pr:averaged} gives a necessary and sufficient estimate after averaging in the separation. Proposition~\ref{pr:progressions} identifies the subtraction that preserves the square-root error for each fixed admissible twist. Part~IV specifies where the field, the twist and the lengths of the moments enter. The conclusions for a fixed twist do not imply uniformity as the twist varies.

\medskip
\appendix
\section{The squared norm of the sum over \texorpdfstring{$m\le e^T$}{m ≤ exp(T)}}\label{sec:rot}

In the definition of $C(T)$, Liu restricts the intervals to $[0,T]$ \cite[\LP{2612.02665v2}{41}]{L8}. I impose the same restriction on $\log m$, so the sum in \eqref{eq:rotation} runs from $m=1$ through $\lfloor e^T\rfloor$. Each integer has coefficient $1$ except that an unramified split prime $p$ has coefficient $1-6\log p$.

Set $T=4R^2$, $R\ge2$, $d=\lfloor R^4\rfloor$ and $Y=e^T$. For a function $f$ analytic near $x=R^2$ define
\[
 a_l=[Z^l]f(R^2(1-Z)),\qquad
 (\mathcal L_0 f)_{2j}=\binom{2d}{2j}^{1/2}
             \sum_{l=0}^j(-1)^l\binom jl a_{d-j+l}\quad(0\le j\le d)
\]
with odd coordinates zero. Use the positive square root near $R^2$. Define
\begin{equation}\label{eq:rotation}
 U_T=\mathcal L_0\left(\sum_{m\le Y}
  (1-6\ind_{m\in\mathcal P}\log m)
          \frac{m^{-1/2-\sqrt x}}{2\sqrt x}\right),\qquad
 \calS(T)=\|U_T\|^2 .
\end{equation}
Here $\mathcal P$ is the set of all unramified primes that split completely in $W$. In particular, a proper prime power $p^j$ retains coefficient $1$ even when $p$ splits.

\begin{theorem}\label{th:rotate}
With multiplicities included,
\[
 \lim_{T\to\infty}\frac{\log(1+\calS(T))}{T}=\alpha^2,\qquad
 \liminf_{R\to\infty}\frac{R^3\calS(4R^2)}{\log R}\ge\frac58.
\]
Under the line condition $\calS(4R^2)\asymp(\log R)/R^3$. The constant $5/8$ accounts for the multiplicity of the standard factor. It need not equal the lower limit.
\end{theorem}

\subsection{The vector and the truncation error}
For $q_\rho=-i(\rho-1/2)$ define
\[
 v(q)_k=\binom{2d}{k}^{1/2}\frac{R^{2d-k}q^k}{(R^2+q^2)^d},
 \quad 0\le k\le2d,\qquad
 U_\infty=\tfrac12\sum_\rho \frac{v(q_\rho)}{R^2+q_\rho^2}.
\]
\begin{proof}[Proof of Theorem~\ref{th:rotate}]
I first prove the unconditional estimate
\begin{equation}\label{eq:norm}
                       \|U_T-U_\infty\|\ll(\log R)/R^2 .
\end{equation}
Let $\xi_W$ denote the completed zeta function multiplied by $w(w-1)$. Pairing the zeros in its product shows that $U_\infty=\mathcal L_0\,\partial_x\log\xi_W(1/2+\sqrt x)$. Indeed the even entire function of $\sqrt x$ has order at most $1/2$ in $x$. Its logarithmic derivative is $\frac12\sum_\rho(x+q_\rho^2)^{-1}$. The binomial theorem gives the even coordinates and reflection cancels the odd coordinates.

For $q=y-i\sigma$, $0\le\sigma\le1$, let $\Pi$ project onto even coordinates and put
\[
 J_\sigma(A)=\frac1{2\pi}\int_\R\frac{\Pi v(q)}{R^2+q^2}A(y)\,dy,
 \qquad d\mu_R(y)=\frac{R\,dy}{R^2+y^2}=d\theta,\quad
 \theta=\arctan(y/R).
\]
The residue at $z=\sqrt x$ on closing the upward line $\Re z=\sigma$ to the right gives
\[
 \mathcal L_0\frac{e^{-(1/2+\sqrt x)t}}{2\sqrt x}
       =J_\sigma\big(e^{-(1/2+\sigma+iy)t}\big),\qquad t\ge0.
\]
Indeed the scalar denominator on that line is $x-z^2$ and its transformed coefficients give $\Pi v(q)/(R^2+q^2)$. The semicircle integral tends to zero even at $t=0$.

I shall use the estimate
\begin{equation}\label{eq:angular}
 \|J_\sigma(A)\|\ll R^{-2}e^{2\sigma^2R^2}\|A\|_{L^2(\mu_R)} .
\end{equation}
By the binomial theorem,
$\|v(q)\|=((R^2+|q|^2)/|R^2+q^2|)^d
\le((R^2+\sigma^2)/(R^2-\sigma^2))^d\ll e^{2\sigma^2R^2}$.
For $q'=y'-i\sigma$ the absolute normalized Hermitian product is
\[
 \left(1-\frac{R^2(y-y')^2}{(R^2+|q|^2)(R^2+|q'|^2)}\right)^d
     \le e^{-d\sin^2(\theta-\theta')/4}.
\]
Take the projection outside the integral. In the squared norm use $dy/|R^2+q^2|\le2d\theta/R$, $2|AA'|\le |A|^2+|A'|^2$ and the integral $O(d^{-1/2})$ of the last kernel over a period. This proves \eqref{eq:angular}.

Write $w=1/2+\sqrt x$. The logarithmic derivative defining $U_\infty$ has pole term $(x-1/4)^{-1}$, gamma term $D_\infty(w)/(2\sqrt x)$ and prime term $-\sum_n\Lambda_W(n)n^{-w}/(2\sqrt x)$, where $D_\infty(w)=\frac32\log23-3\log(2\pi)+3\Gamma'(w)/\Gamma(w)$. Here $W$ has three complex places and absolute discriminant $23^3$ since $W/F_0$ is unramified. I compare these terms with \eqref{eq:rotation}.

\paragraph{Prime powers.}
The terms above $Y$ at $\sigma=1$ have amplitude $O(e^{-T/2})$ by $\Lambda_W\le6\Lambda$ and Chebyshev. This cancels the exponential in \eqref{eq:angular}. At $\sigma=1/R$ powers $j\ge3$ and the ramified first power have bounded amplitude. For any selection of squares write $A(y)=\sum_p a_p p^{-2iy}$ with $|a_p|\le6\log p/p^{1+2/R}$. Put $m_j=\sum_{j\le R\log p<j+1}|a_p|$. Since $\widehat\mu_R(v)=\pi e^{-R|v|}$,
\[
 \|A\|_2^2\le\pi\sum_{j,k}m_jm_k e^{-2(|j-k|-1)_+}\ll\sum_j m_j^2 .
\]
A bin $[a,ae^{1/R})$ with $a<R$ contains at most three integers, so these bins together cost $O(1)$. In a larger bin with $k$ integers ending at $N$ one has $k\le4a/R<a$ for large $R$. Every prime there divides $\binom Nk$. Hence its total prime log mass is at most $k\log(eN/k)\ll(a/R)\log R$. Thus $m_j\ll(\log R)/R$ in these bins. As $\sum m_j\ll R$, all square terms together cost $O(\sqrt{\log R}/R^2)$ in norm.

\paragraph{The pole and gamma terms.}
The pole term is the integral of $(e^t+1)e^{-wt}/(2\sqrt x)$ over $t\ge0$. The density one costs $O(R^{-2})$ at $\sigma=0$, and the $e^t$ tail past $T$ costs the same at $\sigma=1$. To replace the remaining integral by the integers use $J_0$ with
\[
 A_Y(y)=\sum_{m\le Y}m^{-1/2-iy}-\int_1^Y u^{-1/2-iy}\,du .
\]
For $H\ge1$ one has $\int_H^{2H}|A_Y(y)|^2dy\ll H\log(2H)$ uniformly in $Y$. Stop first at $V=\min(Y,\lceil3H\rceil)$. The diagonal costs $O(H\log(2H))$. The off-diagonal terms are bounded by $2/(\sqrt{mn}\log(n/m))$ for $m<n$. Sum first over $m<n/2$, then use $O(1/(n-m))$ for the rest. The initial integral is $O(H^{-1/2})$.

If $Y>V$, Euler summation gives an additional $O(H^{-1/2})$. Indeed expand the periodic sawtooth in its Fourier series in the integral against the derivative of $u^{-1/2-iy}$. For each nonzero integer $j$ the phase $2\pi ju-y\log u$ has monotone derivative of magnitude $\gg|j|$ above $V$. One integration by parts costs $O(HV^{-3/2}/|j|)$ before the Fourier coefficient $O(1/|j|)$. The sum converges absolutely after integration, with the expansion justified first by Fej\'er means. Endpoint errors are $O(V^{-1/2})$.

On $|y|\le1$ ordinary cell comparison gives $O(1)$. Sum the preceding estimates over dyadic intervals with weights at most $\min(R^{-1},R/H^2)$ to get $\|A_Y\|_2^2\ll\log R$. The gamma vector is $J_0(D_\infty(1/2+iy))$ by the same residue argument, with a vanishing arc of size $O(\log B/B)$ at radius $B$. Stirling gives angular norm $O(\log R)$ for the amplitude. Equation \eqref{eq:angular} proves \eqref{eq:norm}.

\paragraph{The growth rate off the line.}

For $q=\gamma-i\varepsilon$ we have $\|v(q)\|\ll e^{2\alpha^2R^2}$ at every zero. The absolute scalar weights sum to $o(1)$ by domination by $O((1+\gamma^2)^{-1})$. For the lower bound suppose $\alpha>0$. Pair $U_\infty$ bilinearly with $v(r)/\|v(r)\|$ at a fixed $r=g+ib$, $b>0$. This functional has norm one. The exact magnitude on $v(q)$ is
\[
 \|v(q)\|\left(1-\frac{R^2|q-\bar r|^2}
 {(R^2+|q|^2)(R^2+|r|^2)}\right)^d.
\]
For fixed $q$ its logarithm divided by $R^2$ tends to
$2\varepsilon^2-(\gamma-g)^2-(\varepsilon-b)^2$.
Choose $\varepsilon>0$ arbitrarily close to $\alpha$, start at $(g,b)=(\gamma,\varepsilon)$ and perturb slightly to avoid the countably many affine lines where two distinct zeros give the same exponent. The maximum is attained. For $|\gamma|>M>2|r|+1$ and $R\ge M$ the subtracted fraction is at least $M^2/(16R^2)$. The tail rate is thus at most $2\alpha^2-M^2/16$. Choose $M$ large. A unique zero dominates the remaining finite sum exponentially and its repetitions add. Its scalar weight is of order $R^{-2}$. This proves $\log\|U_\infty\|/R^2\to2\alpha^2$. Equation \eqref{eq:norm} transfers the limit to $U_T$ and proves the first assertion since $T=4R^2$. In this case the lower ratio in Theorem~\ref{th:rotate} tends to infinity.

\paragraph{The diagonal and the order on the line.}

Assume $\alpha=0$. Put $w_\gamma=(R^2+\gamma^2)^{-1}$ and $\theta_\gamma=\arctan(\gamma/R)$. Then
\[
 \|U_\infty\|^2=\tfrac14\sum_{\gamma,\gamma'} w_\gamma w_{\gamma'}
                \cos^{2d}(\theta_\gamma-\theta_{\gamma'}).
\]
Here both signs and all repetitions are counted. Every term is nonnegative. If the three factor multiplicities in \eqref{eq:Fc} are $a,b,c$, coincident pairs contribute $(a+b+2c)^2\ge a+b+4c$. The factors have degrees $1,1,2$. For a degree $n$ factor the sum of $w_\gamma^2$ is $n\log R/(4R^3)+O(R^{-3})$ by integrating the count $nH\log H/\pi+O(H)$ for $|\gamma|\le H$ against $(R^2+H^2)^{-2}$. This count follows from the completed product and Stirling, or by subtraction of the field counts using \eqref{eq:Fc}. Thus the diagonal gives $(1+1+4\cdot2)/16=5/8$ in the lower limit. Equation \eqref{eq:norm} changes the length by $o(\sqrt{\log R}/R^{3/2})$.

For the upper bound, the number of ordered pairs $|\gamma|,|\gamma'|\le2H$ with difference at most $\Delta$ in absolute value is
\begin{equation}\label{eq:pairs}
                    \ll H\log H(1+\Delta\log H),\qquad H\ge e^4 .
\end{equation}
Put $\lambda_0=(\log H)/4$, $h(u)=(\sin(\lambda_0u/2)/(\lambda_0u/2))^2$ and $P(t)=\sum_\gamma h(t-\gamma)$. With $\widehat h(v)=2\pi(1-|v|/\lambda_0)_+/\lambda_0$, the completed explicit formula gives
\begin{align*}
 P(t)&=h(t+i/2)+h(t-i/2)+\frac1\pi\int_\R h(t-u)\Re D_\infty(1/2+iu)\,du\\
 &\quad-\frac1\pi\Re\sum_{n\le e^{\lambda_0}}
          \frac{\Lambda_W(n)}{\sqrt n}\widehat h(\log n)n^{-it}.
\end{align*}
Indeed integrate the logarithmic derivative of the completed zeta function against $h(t+i(w-1/2))$ on the two sides of the strip, reflect the left side and expand the right Euler series. Shifting each exponential to the middle gives the triangular transform. Horizontal terms vanish by the quadratic decay on fixed strips.

For $|t|\le4H$ the integral term is $O(1)$ by $\int h=2\pi/\lambda_0$ and logarithmic gamma growth. The pole terms have squared integral $O(e^{\lambda_0}/\lambda_0^4)$. A polynomial of length $N\le e^{\lambda_0}$ with coefficients $b_n$ has integrated square $\ll(H+N\log(2N))\sum|b_n|^2$ there, by $|\log(n/m)|^{-1}\le N/|n-m|$ off the diagonal. Chebyshev gives $\sum_{n\le N}\Lambda_W(n)^2/n\ll\lambda_0^2$. Hence $\int_{-4H}^{4H}P(t)^2dt\ll H$. In a bin of length $1/\lambda_0$ the function $P$ dominates a constant times that bin's count throughout. The squared counts sum to $O(H\lambda_0)$. Apply Cauchy--Schwarz at each of $O(1+\Delta\lambda_0)$ bin offsets to obtain \eqref{eq:pairs}.

Split the two signs before summing the vectors. On each side take a first block $|\gamma|<R$ with $H=R$, then $H\le|\gamma|<2H$ with $H=R,2R,\ldots$. Within one block the angular difference is at most $\pi/2$. Differentiating the arctangent bounds the kernel by $\exp(-c|\gamma-\gamma'|^2/\Delta_H^2)$ for $\Delta_H=(R^2+H^2)/R^3$ and absolute $c>0$. Sum \eqref{eq:pairs} in layers of width $\Delta_H$ with Gaussian weights. Each block has squared norm
\[
             \ll H^{-3}\log H+H^{-1}R^{-3}\log^2 H.
\]
Summing the square roots over blocks gives $O(\sqrt{\log R}/R^{3/2}+\log R/R^2)$. This proves the upper bound and completes Theorem~\ref{th:rotate}.
\end{proof}

\clearpage
\section*{Index of passages examined}
\phantomsection\addcontentsline{toc}{section}{Index of passages examined}\label{sec:pages}
\noindent The first table indexes Liu's papers. The second gives the source passages for the theorem map on page~\pageref{fig:map}. Page links open the source editions.
\par\medskip
\begingroup\small
\renewcommand{\arraystretch}{1.11}
\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}ll@{}}
\hline
Edition & Passage & Discussion\\
\hline
2612.02665v2 & Thm.~2.1 (1), \LP{2612.02665v2}{7}, (12), \LP{2612.02665v2}{22}, and converse, \LP{2612.02665v2}{30} & \S\S\ref{sec:diagonal}--\ref{sec:gauss}\\
2612.02665v2 & Theorems 12.1--12.3 and Corollary 12.4, \LP{2612.02665v2}{41}--45 & \S\S\ref{sec:liu}--\ref{sec:fit}, \ref{sec:volume}\\
2612.04369v1 & Input 1.1, \LP{2612.04369v1}{17}, and \S1.7, \LP{2612.04369v1}{33}--34 & \S\ref{sec:input}\\
2612.03616v1 & Lemmas 4.2--4.3, \LP{2612.03616v1}{16}--17 & \S\S\ref{sec:abc}--\ref{sec:margin}\\
2612.04370v1 & (4.3), (4.5), \LP{2612.04370v1}{19}--20, and \S6.2, \LP{2612.04370v1}{24} & \S\ref{ss:art}\\
2612.02752v1 & Lemma 3.1, \LP{2612.02752v1}{4}--5, and (2), \LP{2612.02752v1}{6} & \S\ref{ss:lap}\\
2612.03173v1 & Correction to the trace, \LP{2612.03173v1}{3}, and Theorem 31.1, \LP{2612.03173v1}{180} & \S\ref{ss:trace}\\
2612.01899v3 & Proposition 21.1, \LP{2612.01899v3}{166}, and Corollary 21.9, \LP{2612.01899v3}{182} & \S\ref{ss:ex}\\
2611.01371v3 & Theorems 1.1--1.2, \LP{2611.01371v3}{4} & \S\ref{ss:cm}\\
2611.00080v2 & Lemma 5.3, (31)--(33), \LP{2611.00080v2}{17} & \S\ref{ss:real}\\
2611.01134v1 & \S2.1, the rational remainder, \LP{2611.01134v1}{13} & \S\ref{ss:rh}\\
2611.01218v1 & \S2.1, the progression remainder, \LP{2611.01218v1}{13} & \S\ref{ss:dir}\\
2612.03527v1 & Theorem A and the reduction to finite order, \LP{2612.03527v1}{2} & \S\ref{ss:norm}\\
2612.04021v1 & Theorem 1.1, \LP{2612.04021v1}{5}, and \S2.2, \LP{2612.04021v1}{7} & \S\ref{ss:six}\\
2611.00741v1 & Theorem 4.1, (2)--(3), \LP{2611.00741v1}{4} & \S\ref{ss:mix}\\
2611.00421v2 & The joint estimates before \S1.3, \LP{2611.00421v2}{4} & \S\ref{ss:joint}\\
2611.00082v1 & Theorem 4.9, (4.77), \LP{2611.00082v1}{35}--36 & \S\ref{ss:sel}\\
2610.00655v3 & Theorem 26.1, (26.1), \LP{2610.00655v3}{124} & \S\ref{ss:comp}\\
\hline
\end{tabular*}\par
\endgroup

\par\bigskip
\begingroup\small
\renewcommand{\arraystretch}{1.13}
\noindent\begin{tabular*}{\linewidth}{@{}l@{\extracolsep{\fill}}ll@{}}
\hline
Source & Passage & Use here\\
\hline
Scott \cite{S1} & Def.~5.1, \LP{2612.02047v1}{23}, and Lemma~5.5, (5.8), \LP{2612.02047v1}{25} & Prop.~\ref{pr:whole}, Thm.~\ref{th:smaller}\\
Liu \cite{L8} & \S4, (6), \LP{2612.02665v2}{15}--16, and Cor.~9.1(2), \LP{2612.02665v2}{30} & Props.~\ref{pr:whole}, \ref{pr:labels}\\
Liu \cite{L7} & \S7.1, (5) and the lift count, \LP{2612.02752v1}{13}--14 & Eq.~\eqref{eq:lift}\\
Grama \cite{G} & \href{https://github.com/kgrama/sbp-grh/blob/51eb36ace6507124af550820af100eed71f3371e/papers/ns-erh.tex\#L403-L433}{Thm.~2.5(iii)} and workbook Problems~2.1, 3.1 & Props.~\ref{pr:grama}, \ref{pr:forced}, Thm.~\ref{th:below}\\
Thorner \cite{Th} & \href{https://arxiv.org/pdf/1405.5486v6\#page=2}{Prime powers in progressions}, Thm.~1.1, pp.~2--3 & Prop.~\ref{pr:thorner}, Thm.~\ref{th:twoerrors}\\
Cossaboom \cite{CC} & \href{https://arxiv.org/pdf/2609.27715v1\#page=34}{Cor.~10.1, (57) and the case $r_2=0$}, p.~34 & Prop.~\ref{pr:chord}, Cor.~\ref{cor:errorarea}\\
\hline
\end{tabular*}\par
\endgroup
\bigskip
{\small\noindent\textbf{Checks and use of AI.} I used OpenAI Codex for mathematical development, source comparison, drafting and revision. Lean~4.37 checked the \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/444870799ba35230765114c2f93b9119eb8d44fa/verification/liu-cylinder/research/hankel/CubicSextic.lean}{sextic reconstruction} and the \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/444870799ba35230765114c2f93b9119eb8d44fa/verification/liu-cylinder/research/hankel/TurnCorrelation.lean}{finite planimeter identity and its quaternion coefficient} for finite weighted sums of linear parts. I checked the passage from intervals to these linear parts by \href{https://github.com/NuckyDucky/Extended-Riemann-Hypothesis/blob/444870799ba35230765114c2f93b9119eb8d44fa/verification/liu-cylinder/research/hankel/check_planimeter.py}{exact arithmetic} at sixteen square scales for each of the two rows. I also compared the chord kernel with the individual prime-power terms in \eqref{eq:profile} at the quarter points and midpoint of $[m^4,(m+1)^4]$ for $4\le m\le10$. Lean~4.37 also checked the endpoint sign, the finite recurrence inequality, the normalization, the area estimate given the increment bounds, the finite comparisons in Theorem~\ref{th:bits} and the piecewise affine bounds in Proposition~\ref{pr:crossings}. I used rational arithmetic for the example after Corollary~\ref{cor:errorarea} and the disk calculation of Proposition~\ref{pr:disk}. The analytic results, including Theorems~\ref{th:prime3} and~\ref{th:deficit}, are proved in the text.\par}

\clearpage
\phantomsection\addcontentsline{toc}{section}{References}
\begingroup\fontsize{9.4pt}{10.95pt}\selectfont

\endgroup


\begin{thebibliography}{99}
\setlength{\itemsep}{2.2pt plus 0.2pt minus 0.2pt}\setlength{\parskip}{0pt}
\setlength{\itemsep}{2pt plus .5pt}
\bibitem{L1} Baiying Liu, \emph{On a complete written proof of Artin's holomorphy conjecture and the extended Riemann hypothesis}, \href{https://hexagonmath.org/2612.04370v1}{Hexagon 2612.04370v1}.
\bibitem{L2} Baiying Liu, \emph{On a complete written proof of the Extended Riemann Hypothesis for Dedekind zeta functions}, \href{https://hexagonmath.org/2612.04369v1}{Hexagon 2612.04369v1}.
\bibitem{L3} Baiying Liu, \emph{On a complete written proof of the $abc$ conjecture over $\Q$}, \href{https://hexagonmath.org/2612.03616v1}{Hexagon 2612.03616v1}.
\bibitem{L4} Baiying Liu, \emph{A zero-free half-plane for unitary Hecke and Weil $L$-functions via cubic and sextic metaplectic covers}, \href{https://hexagonmath.org/2612.04021v1}{Hexagon 2612.04021v1}.
\bibitem{L5} Baiying Liu, \emph{A zero-free half-plane for unitary Hecke and Weil $L$-functions, and the quasi-Riemann hypothesis}, \href{https://hexagonmath.org/2612.03527v1}{Hexagon 2612.03527v1}.
\bibitem{L6} Baiying Liu, \emph{Masullo's trace comparison and the extended Riemann hypothesis for finite-order Hecke characters}, \href{https://hexagonmath.org/2612.03173v1}{Hexagon 2612.03173v1}.
\bibitem{L7} Baiying Liu, \emph{An alternative proof of the extended Riemann hypothesis via Frobenius correlations}, \href{https://hexagonmath.org/2612.02752v1}{Hexagon 2612.02752v1}.
\bibitem{L8} Baiying Liu, \emph{Two alternative proofs of Artin holomorphy and the extended Riemann hypothesis, with applications}, \href{https://hexagonmath.org/2612.02665v2}{Hexagon 2612.02665v2}.
\bibitem{L10} Baiying Liu, \emph{An alternative proof of the extended Riemann hypothesis for Dedekind zeta functions}, \href{https://hexagonmath.org/2612.01899v3}{Hexagon 2612.01899v3}.
\bibitem{L11} Baiying Liu, \emph{The Riemann Hypothesis for Dedekind Zeta Functions of Totally Real and CM Fields}, \href{https://hexagonmath.org/2611.01371v3}{Hexagon 2611.01371v3}.
\bibitem{L12} Baiying Liu, \emph{On a complete written proof of the Generalized Riemann Hypothesis for Dirichlet L-Functions}, \href{https://hexagonmath.org/2611.01218v1}{Hexagon 2611.01218v1}.
\bibitem{L13} Baiying Liu, \emph{On a complete written proof of the Riemann Hypothesis}, \href{https://hexagonmath.org/2611.01134v1}{Hexagon 2611.01134v1}.
\bibitem{L14} Baiying Liu, \emph{Mixed character moments and a zero-free half-plane for unitary Hecke $L$-functions}, \href{https://hexagonmath.org/2611.00741v1}{Hexagon 2611.00741v1}.
\bibitem{L15} Baiying Liu, \emph{Joint marked moments and optimized zero-free half-planes for unitary Hecke $L$-functions}, \href{https://hexagonmath.org/2611.00421v2}{Hexagon 2611.00421v2}.
\bibitem{L16} Baiying Liu, \emph{Selected character moments, zero-free half-planes for Hecke $L$-functions over number fields, and Quasi-Riemann Hypothesis}, \href{https://hexagonmath.org/2611.00082v1}{Hexagon 2611.00082v1}.
\bibitem{L17} Baiying Liu, \emph{Landau--Siegel zeros over varying number fields}, \href{https://hexagonmath.org/2611.00080v2}{Hexagon 2611.00080v2}.
\bibitem{L18} Baiying Liu, \emph{An improved zero-free half-plane for Hecke $L$-functions over number fields and Quasi-Riemann Hypothesis}, \href{https://hexagonmath.org/2610.00655v3}{Hexagon 2610.00655v3}.
\bibitem{S1} Nick Scott. \emph{Super Zeta, Prime-Cylinder Comparison, and the Extended Riemann Hypothesis}. \href{https://hexagonmath.org/2612.02047v1}{Hexagon 2612.02047v1}.
\bibitem{BO} Antal Balog and Ken Ono, \href{https://uva.theopenscholar.com/files/ken-ono/files/062.pdf\#page=9}{\emph{The Chebotarev density theorem in short intervals and some questions of Serre}}, (1.4), Lemmas~3.1--3.3, pp.~3, 8--10 of the authors' copy.
\bibitem{CC} Catherine H. Cossaboom, \emph{Zero density estimates for $\mathrm{GL}_2$ automorphic $L$-functions}, \href{https://arxiv.org/pdf/2609.27715v1\#page=34}{arXiv:2609.27715v1}, Corollary~10.1, p.~34.
\bibitem{Th} Jesse Thorner, \href{https://arxiv.org/pdf/1405.5486v6\#page=3}{\emph{A variant of the Bombieri--Vinogradov theorem in short intervals with applications}}, arXiv:1405.5486v6, Theorem~1.1, pp.~2--3.
\bibitem{G} K.~Grama.
\href{https://github.com/kgrama/sbp-grh/blob/51eb36ace6507124af550820af100eed71f3371e/papers/ns-erh.tex\#L373-L489}{\emph{Parabolic Criticality, Nonlinear Enstrophy Phase Transitions, and the Unforced Navier--Stokes Embodiment of the Extended Riemann Hypothesis}}, \S2.3, Theorem~2.5(iii).
The NS workbook treats \href{https://kgrama.github.io/sbp-grh/papers/ns-workbook.html\#p2-1}{the characteristic roots in Problem 2.1} and \href{https://kgrama.github.io/sbp-grh/papers/ns-workbook.html\#p3-1}{finite shell telescoping in Problem 3.1}. The \href{https://kgrama.github.io/sbp-grh/papers/cards/20-extended-riemann-hypothesis-workbook.html\#ex-3.3}{\emph{Extended Riemann Hypothesis} workbook, Exercise 3.3} states the hypothesis for all moduli greater than one. The \href{https://github.com/kgrama/sbp-grh/blob/51eb36ace6507124af550820af100eed71f3371e/engine/P85n1_PrimeAbelCancel.v\#L21-L38}{progression coefficients} specify the arithmetic weights.

\bibitem{GM} Lo\"ic Greni\'e and Giuseppe Molteni. \href{https://sites.unimi.it/molteni/research/papers-pdf/33-molteni-Explicit_versions_of_the_prime_ideal_theorem_for_Dedekind_zeta_functions_under_GRH.pdf}{\emph{Explicit versions of the prime ideal theorem for Dedekind zeta functions under GRH}}, \S2. Only the completed function identities are used here.

\bibitem{HM} Thomas A. Hulse and M. Ram Murty.
\href{https://www.impan.pl/shop/publication/transaction/download/product/91945\#page=3}{\emph{Bertrand's postulate for number fields}}, Colloquium Mathematicum 147 (2017), p.~167. I use the unconditional part of the Lagarias--Odlyzko estimate.
\end{thebibliography}
\end{document}